\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,mathtools,amssymb,amsthm,booktabs}
\usepackage[top=27mm,bottom=28mm,left=28mm,right=28mm,headheight=14pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{17,62,94}
\definecolor{link}{RGB}{11,83,103}
\usepackage[colorlinks,linkcolor=ink,citecolor=link,urlcolor=link,
            bookmarksnumbered=true,bookmarksopen=false,pdfdisplaydoctitle=true]{hyperref}
\usepackage{bookmark}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Alb}{Alb}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}

\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\AGL}{AGL}

\newcommand{\shorttitle}{Definable Zarankiewicz exponents}
\hypersetup{pdftitle={Zarankiewicz exponents for graphs definable over finite fields},
  pdfauthor={Bernardo Quintero},pdfsubject={Extremal graph theory over finite fields},
  pdfkeywords={Zarankiewicz problem, definable graphs, finite fields, monodromy, bicliques}}
\title{\bfseries Zarankiewicz exponents for graphs\\ definable over finite fields}
\author{\href{https://orcid.org/0009-0001-4667-150X}{Bernardo Quintero}}
\date{28 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We determine how many edges a graph defined by fixed first-order formulas
over a finite field can have if it contains no copy of a given complete
bipartite graph. With $n=q^s$ vertices in each part over $\F_q$, the
sharp exponent for excluding $K_{s,s}$ is $2-2/s$ for every $s\ge4$.
The same exponent holds for $K_{s,t}$ throughout an explicit range of
$t$ reaching $\lfloor s/2\rfloor(s-2)$ for $s\ge14$.
At the usual Zarankiewicz scale we find many edge-disjoint copies.
To force many geometric common neighbours, we compare two bounds
on the arithmetic genus of a curve cut out by the incidence equations.
Monodromy then gives rational neighbours with compatible witnesses
for the defining formula.
\end{abstract}

\newcommand{\guidepart}[1]{%
  \addtocontents{toc}{\protect\guideheading{#1}}}
\newcommand{\guideheading}[1]{%
  \par\addvspace{.8em}\noindent\textcolor{ink}{\bfseries #1}\par\nobreak
  \vspace{.25em}\nobreak}
\guidepart{The problem}
\section{Introduction}\label{sec:intro}

Can a graph on two copies of $\F_q^4$ have about $q^7$ edges and
contain no $K_{4,4}$? A single polynomial equation suggests the right
edge count. The difficulty is to prevent four rows from having four
common neighbours. One might try to arrange that the simultaneous
equations have many solutions over the algebraic closure but very
few over $\F_q$. One might even impose additional arithmetic tests,
such as the absence of a root of an auxiliary polynomial.

We show that every fixed first-order construction of this kind fails.
For $K_{4,4}$ the largest possible order of magnitude is $q^6$.
The loss of a whole power of $q$ persists in higher dimensions and
for a range of unbalanced complete bipartite graphs. The field size
in this assertion is part of the hypothesis.

\subsection{Results}

Fix $s\ge4$. A \emph{definable family} is given by three fixed
first-order formulas in the language of rings, defining the two
vertex sets and the edge relation over $\F_q$. The variables are
tuples of fixed lengths, which can exceed $s$. The formulas may use
a fixed number of field parameters with arbitrary values for each
$q$. Quantifiers range over $\F_q$. We impose the budget $Cq^s$ on
each vertex set for a fixed $C>0$. All constants may depend on these
data and the fixed graph parameters. They are uniform in the field,
its characteristic and the parameter values.

A copy of $K_{s,t}$ may have its $s$ vertices on either side.
Thus a $K_{s,t}$-free bipartite graph excludes both orientations.
All graphs are simple and copies need not be induced.

\begin{theorem}[Definable Zarankiewicz exponent]\label{thm:exponent}
Let $s\le t\le L_s-2$, with $L_s$ given by~\eqref{eq:Ls} below.
Every $K_{s,t}$-free member of a definable family has
$O(q^{2s-2})$ edges. For each $s$ a single family has, for every
prime power $q$, a $K_{s,s}$-free member with $n=q^s$ vertices per
part and $\Omega(q^{2s-2})$ edges. Thus the sharp exponent in $n$ is $2-2/s$.
\end{theorem}

The general bound of K\H ov\'ari, S\'os and Tur\'an~\cite{KST}
is $O(n^{2-1/s})$, or $O(q^{2s-1})$ at this scale. Our main result
gives a packing at that density.

\begin{theorem}[Packing]\label{thm:main}
Fix $s\le t\le L_s-2$ and $c>0$. For all sufficiently large $q$,
every member of a definable family with at least $cq^{2s-1}$ edges
contains $\gg q^{2s-1}$ pairwise edge-disjoint copies of $K_{s,t}$.
\end{theorem}

Both results also hold for ordinary graphs on at most $Cq^s$ vertices
with a fixed first-order definition. We prove this and give the
examples in Section~\ref{sec:examples}.

\paragraph{The range of $t$.}
Set $k=\lfloor s/2\rfloor$ and put
\begin{equation}\label{eq:Ls}
       L_s=\max\bigl\{2s-2,\ \min\{2^k,k(s-2)+2\}\bigr\}.
\end{equation}
The term $2s-2$ comes from a linear series on a curve.
For the two larger bounds we distinguish how the normal
directions of incident rows vary at a column. If they trace a
curve, local intersection multiplicities give $2^k$. If their
image has higher dimension, the genus of the common row curve
gives the quadratic term in the case of varying divisor classes.
The upper endpoint equals $k(s-2)$ at $s=12$ and for all $s\ge14$.
Here are some values.
\begin{center}
\small
\begin{tabular}{@{}l*{14}{r}@{}}
\toprule
$s$ &4&5&6&7&8&9&10&11&12&13&16&20&50&100\\
\midrule
$L_s-2$ &4&6&8&10&14&14&30&30&60&62&112&180&1200&4900\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Comparison with other settings}

The size of the field matters even when the defining formulas contain
no quantifiers. Milojevi\'c, Sudakov and Tomon~\cite[Theorem~1.3]{MST}
study Boolean combinations of polynomial zero tests on arbitrary
point sets over a field. In equal ambient dimensions $s$, with
$q^s$ points in each part, their upper bound for $K_{s,s}$ is
$O(q^{2s-1})$. Their matching construction applies when the forbidden
balanced part size is at least the sum of the dimensions. Here the
forbidden balanced part size equals one dimension. We prescribe the
field order and require the vertex sets themselves to be definable,
while allowing quantifiers throughout. For example, a fixed-degree
field extension written in a basis is allowed. Arbitrary subsets of
its points need not be definable.

Other forms of the incidence problem exploit real semialgebraic
structure~\cite{FPS}, distality~\cite{CS} or semilinearity~\cite{BCSTT}.
Le~\cite{Le} treats planar algebraic graphs in the prime-field setting.
Blagojevi\'c, Bukh and Karasev~\cite[Corollary~3 and Theorem~4]{BBK}
give a real topological obstruction and algebraic constructions over
the complex numbers. Over a finite field, even an isolated geometric
grid need not be rational.

For sufficiently large second parameter there are constructions
at the larger exponent. Norm graphs~\cite{KRS,ARS} and random
algebraic constructions~\cite{Bukh15,Bukh,CLYY,Quintero} give
different ways to bound common neighbourhoods. The arithmetic of
a particular norm system is especially relevant here. For projective
norm graphs, see the work of Bayer, M\'esz\'aros, R\'onyai and
Szab\'o~\cite{BMR} and Kravatskiy's monodromy argument for
common-neighbour counts~\cite{Krav}. Our input is a bound on the
number of common neighbours in a graph whose equations we do not
know. We use this bound to constrain the possible monodromy groups
themselves.

We make no assertion about the unrestricted extremal exponent, or
about forbidding only one prescribed orientation when $t>s$.
The result gives an obstruction to a proposed construction at a
specified field scale. A bound on the number of symbols in a formula
is meaningful here only if it is fixed as $q$ varies.

\subsection{How the proof works}

Suppose the packing fails. Once the edges of a maximal packing
are deleted, every $s$ vertices in one part have at most $t-1$
common neighbours in the other. We use the surviving graph to
control the geometry, even though the deletions can destroy
definability. We retain the original relation to recover rational
solutions at the end.

\paragraph{From a formula to two degrees.}
The formula is replaced by an incidence between two varieties of
dimension $s$. The replacement involves finite covers. For example,
different representatives of a point may satisfy the same geometric
equation but give different answers to a root-existence test.
We keep track of the representatives by labels. The number $D_X$
of common columns of $s$ general rows is now finite, with the
solutions counted over the algebraic closure. There is a second
degree $D_P$ after interchanging rows and columns.

\paragraph{Why the degrees must grow.}
Cut the row space by $s-1$ general columns. We obtain an integral
curve. An additional column cuts out $D_P$ points on it. Specialise
the additional column to one of the original $s-1$. Its section
vanishes identically on the curve, so its first derivatives are
sections of a \emph{single} line bundle even when the original
divisor classes vary. The opposite common-neighbour cover detects
their independence. This leads to $D_P,D_X\ge2s-2$.

To reach the quadratic range we move all $s-1$ cuts. Their
first derivatives contribute to a single determinant on the curve.
A map to an abelian variety limits how much of this degree can
be lost when the curve moves, and forces a lower bound for its
arithmetic genus. A projective model gives an upper bound.
One must compare the same genus on both sides, even when
completing the curve introduces points that are regular but
not smooth over the parameter field. When the divisor classes
are constant, a count of equal sums on a hyperplane gives the
needed rank directly.

\paragraph{Why enough solutions are rational.}
For $s\ge7$ the geometric monodromy on the $D$ solutions in either
orientation contains $A_D$. One could then arrange that Frobenius
fixes $D-2$ solutions by changing its representative by an even
permutation. There is a further difficulty. Each fixed column has
to admit one label shared by \emph{all} its incidences with the
chosen rows. We prove a simultaneous correction result in a wreath
product to meet this requirement. In small dimensions the argument
also treats exceptional affine and Mathieu actions. For example, for
$K_{4,4}$ the smallest possible degree is bounded below by six.
In the alternating case of degree six, precisely the four positions
left by a transposition may be needed.

\paragraph{A small example of the label problem.}
Over a field of odd order, suppose a column $x$ represents all pairs
$(x,b)$ with $b^2=x$. Let a row $p$ accept a pair when $b=p$.
After forgetting $b$, the rows $1$ and $-1$ have the common column
$x=1$. Both edges have rational witnesses, but their witnesses
are incompatible. In the proof a \emph{mark} on a solution records
a single representative of that column together with witnesses for
all its incident edges. Frobenius must fix such a mark for every
column used in the rectangle.

\paragraph{Organisation.}
Section~\ref{sec:examples} reduces the problem to the packing
theorem. Sections~\ref{src:DEFINABILITY}--\ref{src:TRANSFER} build
the two covers, and Section~\ref{sec:cuts} studies their general
intersections. Sections~\ref{sec:linear}--\ref{src:DERIVATIVES}
give the two linear degree bounds.
Sections~\ref{src:MODULI}--\ref{src:SUPERLINEAR} establish the
quadratic range and can be skipped for $t\le2s-4$.
Sections~\ref{src:DEPENDENCE}--\ref{src:GROUPS} determine the
possible permutation groups. Sections~\ref{src:LIFTS}--\ref{src:EXCEPTIONS}
prove the finite group correction theorem.
Sections~\ref{src:LABELS-3}--\ref{src:MARKS-4} use it on the
labelled covers and finish the proof. Section~\ref{sec:end} asks
how far the range can extend and which hypotheses can be relaxed.

\clearpage
\pdfbookmark[1]{Contents}{contents}
\begingroup
\makeatletter
\renewcommand*{\l@section}{\@dottedtocline{1}{0pt}{2.3em}}
\makeatother
\tableofcontents
\endgroup
\clearpage
\section{The exponent and the packing problem}\label{sec:examples}

\subsection{Integral dimension and sharpness}

The jump in the exponent is a consequence of the counting theorem of
Chatzidakis, van den Dries and Macintyre~\cite{CDM}. For a fixed formula
the size of a nonempty set is comparable to $q^j$ for some nonnegative
integer $j$ in a fixed finite list, with uniform comparison constants.
We will also see this directly from the finite covers in
Section~\ref{src:DEFINABILITY}.

\begin{proof}[Proof of Theorem~\ref{thm:exponent} assuming Theorem~\ref{thm:main}]
Apply the counting theorem to the edge formula, including the conditions
defining its endpoints. If $j\ge 2s-1$ occurs for arbitrarily large $q$
in a $K_{s,t}$-free graph, the uniform lower constant gives a contradiction
to Theorem~\ref{thm:main}. All smaller dimensions give the stated
bound. The finitely many remaining field sizes only change the
constant.

For sharpness choose two independent uniform polynomials in the $2s$
coordinates of $(x,y)\in\F_q^s\times\F_q^s$, of total degree at most
$2s-2$. Join $x$ to $y$ if both polynomials vanish. The coefficients
are parameters of one fixed formula. On any $s$ distinct rows, the
indicator of each individual row can be interpolated by a product of
$s-1$ affine linear forms, one to exclude each other row. Do this also
on the columns. Products of the two kinds of indicators interpolate
all functions on the grid. The expected number of complete grids is
therefore
\[
                    \binom{q^s}{s}^{\!2}q^{-2s^2}
                                  \le\frac{1}{(s!)^2}.
\]
Two distinct pairs already have independent evaluations by linear
interpolation. The number of edges has mean $q^{2s-2}$ and variance
at most its mean. The probability of falling below half the mean
is at most $4q^{-(2s-2)}\le1/16$. Adding the probability of a
complete grid still gives less than one. Thus the two requirements
can be met for every $q$.
This elementary application of random algebraic interpolation needs
no edge deletions.
\end{proof}

\subsection{Ordinary graphs}

The bipartite double cover of a loopless graph is definable by the same
formulas on two copies of the vertex set. Both parts of a biclique
project injectively, and the two images are disjoint because loops are
absent. Every original edge has only two lifts. Consequently each
projected member of an edge-disjoint packing shares an edge with at
most $st$ other members. A greedy choice retains at least a fraction
$1/(st+1)$ of the packing. This proves the ordinary packing and upper
bounds from the bipartite ones.

For sharpness on precisely $q^s$ vertices, choose two independent
uniform polynomials $h_1,h_2$ of total degree at most $4s-2$.
Join distinct $x,y\in\F_q^s$ when
\[
              h_i(x,y)+h_i(y,x)=0\qquad (i=1,2).
\]
For two disjoint $s$-sets we can interpolate on the square of their
union by the preceding construction with $2s$ in place of $s$.
The sums on distinct unordered pairs in this union are therefore
independent and uniform, also in characteristic two. The expected number of
unordered pairs of parts giving a forbidden grid is at most
$1/(2(s!)^2)$. The number of edges concentrates about
$\binom{q^s}{2}q^{-2}$ by the same variance bound. For this step
only pairwise independence is needed. The mean is at least $30$,
so the preceding half-mean argument again works for every $q$.

\subsection{The first possible dimension}

For $s=2$, the incidence graph of points and nonvertical affine lines
in the plane is $K_{2,2}$-free with $q^3$ edges.
For $s=3$, take the projective norm graph on
$\F_{q^2}\times\F_q^\times$, with distinct vertices $(a,u)$ and
$(b,v)$ adjacent when $N(a+b)=uv$. The norm is quadratic in a basis
over $\F_q$. Each vertex has $q^2-1$ neighbours up to the omission of
one loop. This graph is $K_{3,3}$-free~\cite[Theorem~1]{ARS}.
Its double cover has order $q^5$ edges. These examples explain the
restriction $s\ge4$.

The analogous norm graph over a cubic extension is
$K_{4,7}$-free~\cite[Theorem~5]{ARS} and has order $q^7$ edges.
Theorems~\ref{thm:exponent} and~\ref{thm:main} leave a gap at
$K_{4,5}$ and $K_{4,6}$ in the definable setting.

\subsection{A hypothetical failure of packing}\label{sec:contradiction}

Assume that Theorem~\ref{thm:main} fails. On a sequence of fields
of growing order there are graphs as in its hypotheses for which
a largest edge-disjoint packing has size $o(q^{2s-1})$. Delete
all the edges of such a packing. By maximality, the surviving graph
is $K_{s,t}$-free and hence has at most
\[
                               B_0=t-1
\]
common neighbours of any $s$ distinct vertices in either part.
The K\H ov\'ari--S\'os--Tur\'an bound on this graph shows that the
original graph also has $O(q^{2s-1})$ edges. We therefore have two
graphs of order $q^{2s-1}$ in edges. The full graph is definable.
The surviving graph has the two common-neighbour bounds but may
have no definable description. This distinction will be used
throughout the proof.

\guidepart{The incidence model}
\section{From a definable graph to an incidence variety}
\label{src:DEFINABILITY}

The geometric arguments require reduced divisors with distinguishable parameters. A formula defining edges need not initially give either of these. It may also impose arithmetic conditions on a representative of a divisor. We therefore carry the representatives as labels throughout the reduction. The surviving edges determine the geometry, while the full labelled relation supplies the certificates used at the end of the proof.

We work along a sequence of finite fields whose orders tend to infinity. All formulas are fixed, with parameters allowed to vary. Suppose that each vertex class has $O(q^s)$ elements and the full relation has $\asymp q^{2s-1}$ edges. A surviving subgraph has $\gg q^{2s-1}$ edges and satisfies the following two bounds. Any $s$ distinct rows have at most $B_0$ common columns, and any $s$ distinct columns have at most $B_0$ common rows. The integer $B_0$ is fixed. Initially the surviving graph is obtained by deleting $o(q^{2s-1})$ edges. Several intermediate constructions require only its positive density at the incidence scale.

\subsection{Fields, opens, and rational certificates}
\label{red:fields}

Fix a nonprincipal ultrafilter and let $F$ be the corresponding ultraproduct. This field is perfect. In positive characteristic this follows from surjectivity of Frobenius in every factor. In characteristic zero it is automatic. For every positive integer $n$, the ultraproduct of the degree-$n$ extensions is the unique degree-$n$ extension $F_n$ of $F$. Uniqueness follows by applying the finite-field assertion about irreducible polynomials of degree $n$. The extensions can be chosen compatibly under divisibility. Their union is an algebraic closure $\overline F$, and the field-size powers give a compatible generator $\sigma$ of
\[
                  \Gal(\overline F/F)\simeq\widehat{\mathbb Z}.
\]
Every nonempty geometrically integral variety over $F$ has an $F$-point. Indeed a finite presentation spreads to the factors, where the Lang--Weil estimate supplies points for all sufficiently large field orders. We use the same argument for nonempty opens.

Every subsequent variety, map, or open restriction has a finite presentation over $F$. After choosing representatives for its finitely many coefficients, it spreads to the finite fields on a set in the ultrafilter. Geometric fibre dimensions, geometric integrality, smoothness, and the degrees of finite \'etale maps can be checked after stratifying a finite type parameter space. Generic assertions are expressed by a dimension drop for the exceptional set. Consequently these assertions hold in the factors on a set in the ultrafilter. No uniform effective bound for our sequence of choices is needed. There are only finitely many choices in the completed construction.

For a fixed $d$-dimensional geometrically integral variety on a suitable open, the Lang--Weil estimate \cite{LangWeil1954} gives $(1+o(1))q^d$ rational points. A variety of dimension at most $d-1$ has $O(q^{d-1})$ points. We use these estimates uniformly in fibres of each fixed family. Nilpotents do not affect rational points. If the geometric generic fibre is only topologically irreducible, its reduction becomes defined after a finite purely inseparable base change. This change has bounded degree and is bijective on points over perfect fields, so the same dimension estimates apply. The spreading facts for geometric irreducibility and reducedness are recorded in \cite[Tags 0559 and 0578]{Stacks}.

We need a form of elimination that keeps actual witnesses for the edge formula. The construction below is the rational-point form of Galois stratification. Background on that method is given in \cite[Section 6]{FriedHaranJarden1994}.

\begin{lemma}[Finite certificates for a formula]
\label{red:certificates}
Every definable subset of $F^a$ is a finite union of images $\pi(Y(F))$, where $W\subset\A^a_F$ is smooth, geometrically integral, and locally closed, and $\pi:Y\to W$ is a finite \'etale surjection with geometrically integral source. Additional parameters from $F$ are permitted.
\end{lemma}

\begin{proof}
We first explain how to take Boolean combinations of images of finite type morphisms $V_i\to W$. Stratify the reduced base equivariantly over $\overline F$ into disjoint smooth geometrically integral pieces. This can be done by taking smooth opens of the maximal components away from their intersections and continuing on the complement. A piece moved by $\sigma$ contains no rational point, since the pieces are disjoint. Stable pieces descend to $F$. Induction on dimension therefore reduces the problem to a dense open of a smooth geometrically integral base $W$.

Put $K=F(W)$. Partition each geometric generic fibre of the $V_i$ into disjoint geometrically integral strata in the same equivariant manner. The finitely many strata are defined over a finite normal extension $L/K$. Let $E/K$ be its maximal separable subextension and put $\Gamma=\Gal(E/K)$. The extension $L/E$ is purely inseparable, and each element of $\Gamma$ extends uniquely to $L$. After shrinking $W$, normalisation in $E$ is a finite \'etale Galois cover, and normalisation in $L$ is a finite radicial surjection over it. For the latter assertion, in characteristic $p$ a single power $p^m$ sends all the finitely many integral generators into the normal ring below. Here the exponent is merely an auxiliary integer and can be increased as necessary. In characteristic zero this step is absent.

The strata spread over this normalisation, with nonempty geometrically integral fibres. The partition identities and their permutation rules persist after shrinking. At a rational point $w$ of the remaining base, Frobenius acts on a geometric lift by a deck transformation, determined up to conjugacy. Its action on the fibre strata is the same permutation. A rational point of $(V_i)_w$ lies in a stable stratum. Conversely a stable stratum descends to a nonempty geometrically integral variety over $F$ and has an $F$-point. Thus every Boolean combination of membership in the images of the $V_i$ depends only on this finite permutation.

To realise the accepted permutations by geometrically integral covers, write $F_c=E\cap\overline F$ and $G=\Gal(E/F_c(W))$. Fix an element $\gamma\in\Gamma$ whose restriction to $F_c$ is $\sigma$. If $n$ is its order, then $F_c\subset F_n$. On $EF_n$ the automorphism acting by $\gamma$ on $E$ and by $\sigma$ on $F_n$ is well defined and has order $n$. Its fixed field $T$ has constants $F$. Indeed $E$ is regular over $F_c$, so the constants of $EF_n$ are exactly $F_n$. Moreover
\[
             TF_n=EF_n,\qquad [T:K]=|G|.
\]
The first equality follows because the cyclic action is faithful on $F_n$. The cover defined by $T$ is therefore geometrically integral and becomes finite \'etale on an open.

A rational point on this twist is a lift of $w$ for which Frobenius agrees with $\gamma$. Every geometric lift in the chosen constant-field component determines one such $\gamma$. Changing that lift conjugates $\gamma$ by $G$. Taking the twists for the accepted elements gives exactly the desired Boolean combination on the open. Induction handles its complement.

Finally constructible sets are finite unions of images of varieties, projections compose morphisms, and complements have just been handled. Induction on the formation of a formula proves the lemma. All equalities obtained are first-order equalities with parameters, so they transfer simultaneously for every point of a finite factor.
\end{proof}

A certificate cover of dimension $d$ has $\asymp q^d$ points in its rational image, because its fibres have bounded size. It follows that a definable relation with $O(q^{2s-1})$ edges has no certificate piece of larger dimension. At least one piece of dimension $2s-1$ carries $\gg q^{2s-1}$ surviving edges. We denote its support by $W$.

The closures of both projections of $W$ have dimension $s$. To see first that their dimensions are at most $s$, use the certificate cover. If a projection had dimension $d>s$, a general fibre would have $O(q^{2s-1-d})$ rational points, whereas the cover has $\gg q^{2s-1}$ points away from the exceptional fibres. It would yield $\gg q^d$ distinct vertices. For the reverse inequality, if one side had $O(q^{s-1})$ vertices, the two-sided common-neighbour bound and the elementary star estimate would give only $O(q^{2s-2}+q^s)$ edges. This is too small when $s\ge4$.

For completeness, the star estimate used here says that a bipartite graph with parts of sizes $m,n$ and at most $B_0$ common vertices in the second part for each $s$-set in the first has
\[
                    E\ll_s B_0^{1/s}m n^{1-1/s}+n.
\]
Indeed $\sum_y\binom{d(y)}s\le B_0\binom ms$, and convexity gives the displayed bound. We choose the orientation placing the smaller vertex set in the first part. The same argument with $m,n=O(q^s)$ bounds the surviving graph by $O(q^{2s-1})$ edges.

\subsection{The model required by the geometric argument}
\label{src:REDUCTION}

We now state the output of the reduction. A label remembers an original vertex, together with the finite information introduced in changing the geometry. An edge on labels is legitimate precisely when it comes from the original formula and satisfies the matching conditions imposed during the construction.

\begin{theorem}[A bilateral incidence model]
\label{thm:model}
Under the hypotheses at the start of this section, there are smooth geometrically integral $s$-folds $P,X$ over $F$ and a smooth geometrically integral locally closed hypersurface $I\subset P\times X$ with the following properties. Both projections are smooth with geometrically integral nonempty fibres of dimension $s-1$. Any two distinct geometric points of $P$ have distinct neighbourhood closures, and the same holds on $X$. The two common-neighbour maps for $s$ ordered vertices are dominant and generically finite separable, of degrees $D_X,D_P$. The common-neighbour variety of two general vertices is geometrically integral in either orientation. Whenever the corresponding degree is at least two, its geometric monodromy group is doubly transitive.

There are finite label maps $L_P\to P$ and $L_X\to X$ on opens and a full definable relation $\Gamma$ on these labels supported above $I$. Its surviving subgraph has $\gg q^{2s-1}$ edges and both common-neighbour bounds $B_0$. At a fixed label in the full relation $\Gamma$, distinct neighbouring labels have distinct original projections. Original projection maps have bounded fibres. Selecting one label above each underlying vertex gives, for a suitable selection, an unlabelled subgraph $H\subset I(\F_q)$ with $\gg q^{2s-1}$ edges and the same two bounds.

The full labelled relation also supplies a geometrically integral finite \'etale row cover $T\to P$ and a geometrically integral certificate variety $Y$ with a dominant generically finite map to an edge open $U\subset I_T=T\times_P I$ and a compatible map to $L_X$. Every rational point of $Y$ certifies a legitimate labelled edge. The row label over $T$ is recovered uniquely across a finite radicial map. The open condition that several rows have distinct original projections is dense. These certificate data are available in either orientation.
\end{theorem}

The statement about $Y$ permits a purely inseparable part in $Y\to U$. Taking separable parts produces finite \'etale edge certificates on an open. The original labels are then recovered uniquely over perfect fields. Keeping the original $Y$ until this operation makes the map to the column labels an actual morphism. No selection of one column label is made in the full relation $\Gamma$.

\subsection{Separating the vertex fields}
\label{red:initial}

Write $P_0,X_0$ for the projection closures of $W$. Inside $F(W)$ let $A_1,C_1$ be the relative algebraic closures of $F(P_0),F(X_0)$. These extensions are finite. Since
\[
                F(W)=F(P_0)F(X_0)=A_1C_1,
\]
they give finite vertex maps on opens and a birational edge lift into their product. The geometric generic fibres of both edge projections are topologically irreducible. Removing the relative algebraic constants removes the separable component field, while purely inseparable extensions do not split the underlying topological space.

Restrict to smooth opens of the individual varieties. The edge map is an isomorphism onto an open of $W$. Thus an old edge has a unique lifted edge. Two neighbours of a specified lifted vertex cannot have the same original projection, since that would give two lifts of one edge. This proves both common-neighbour bounds upstairs. It also proves injectivity on each side of any complete rectangle upstairs. Smoothness of the two projections is not asserted yet.

The reduced geometric divisor associated with a general column is defined after a finite purely inseparable extension of its parameter field. Make that radicial change on the column space and reduce the incidence. Over a perfect field the change is bijective on rational points. Its inverse on those points is definable by the equations of the finite radicial map. Topological irreducibility of the other generic fibres is preserved. All these changes have bounded multiplicities and preserve $\gg q^{2s-1}$ surviving edges.

\subsection{Divisor parameters and the separability test}
\label{src:LABELS}

Fix an affine chart of the row space. Include its equations when considering polynomials in the ambient coordinates. Choose an integer $a$ large enough that the ideal of the generic reduced column divisor is generated by polynomials of degree at most $a$. Associate to a column the full vector space of polynomials of degree at most $a$ vanishing on that divisor. On an open this defines a map into a Grassmannian. Let $Z$ be the closure of its image.

The universal subspace cuts out the correct geometrically integral divisor on an open of $Z$. This follows first at the generic point from the ideal generators. Generic flatness then spreads the family, and geometric integrality persists after shrinking. Equality with the full degree-$a$ vanishing space is a rank condition. Consequently the original incidence is dense in the pullback of this universal divisor family.

We must prove that $Z$ has dimension $s$ without assuming that nearly every incidence survives. Full degrees are $O(q^{s-1})$, so $\gg q^s$ labels have surviving degree $\gg q^{s-1}$. Suppose that $b$ such labels give one divisor parameter. All their neighbours lie among $O(q^{s-1})$ row labels. Counting $s$-sets in their surviving neighbourhoods gives
\[
              b\,\Omega(q^{s(s-1)})
                     \le B_0 O(q^{s(s-1)}).
\]
Hence $b=O(1)$. The image contains $\gg q^s$ parameters, which forces $\dim Z=s$. The map to $Z$ is therefore finite on opens. We keep its source as a column-label space rather than discard all but one representative.

Here is the characteristic-free differential test. At a general parameter $z$, the tangent map from $T_zZ$ to normal variations of its divisor is injective. Choose a Grassmannian chart and write a basis of the universal subspace in reduced row form. A tangent vector with zero normal variation has every derivative polynomial vanishing on the divisor. These derivatives still have degree at most $a$, so they belong to its full degree-$a$ vanishing subspace. Their pivot coefficients are zero. Reduced row form therefore forces each derivative polynomial to vanish identically. The tangent vector in the Grassmannian, and hence in $Z$, is zero.

Normal evaluations at incident row points consequently span $T_z^*Z$. Choose $s$ independent evaluations at general points of the divisor. The incidence of these $s$ rows with their common column is smooth of dimension $s^2$ near that point, because the divisor family is smooth over $Z$ on the chosen open. Its projection to the row product has injective differential between spaces of the same dimension. It is therefore dominant and generically finite separable. A single nonzero normal evaluation also proves generic smoothness of the incidence projection to the row space. The other projection is already smooth along the generic reduced divisor. We now have geometrically integral generic fibres in both directions.

Apply the same construction to the row divisors. Its image again has dimension $s$, by the identical labelled star count. Keep the old rows as labels. Column separation persists under this second quotient. Indeed the old incidence is, on an open, the reduced pullback of the new divisor family. Equal new column neighbourhood closures would therefore give equal old closures. To make this valid for all retained lifts, take the finite image of the complement of the good pullback open and remove it from the incidence. Remove also the proper vertex locus where the complement fills a fibre. Both operations remove only lower-dimensional edge sets.

Why does the first separability test survive a possibly inseparable row quotient $\psi$? Fix a general column $z$. Evaluations on any dense open of its integral divisor still span $T_z^*Z$, since a polynomial vanishing there vanishes on the whole divisor. Choose the $s$ rows on the good pullback open with $z$ smooth on their row divisors. For each fixed row $p$ the old and new equations of the same reduced divisor in $Z$ satisfy
\[
                h(p,z')=u(z')\widetilde h(\psi(p),z')
\]
locally at $z$, with $u$ a unit. Differentiating only in the column variable multiplies the new normal at $z$ by $u(z)$. The resulting $s$ by $s$ Jacobian block is invertible. The new star variety is therefore smooth of dimension $s^2$ at this point and its projection to the row product is \'etale there. Both common-neighbour maps are now dominant and generically finite separable.

Restrict the incidence to the smooth loci of both projections. On dense vertex opens their fibres are nonempty and geometrically integral. Imposing the two vertex restrictions simultaneously could still empty a fibre, but then its irreducible closure must be an entire divisorial component of the opposite boundary. By separation this happens to at most one vertex per such component. Deleting these finitely many vertices on both sides cannot empty any further fibre, since $s-1>0$.

Perfection here concerns the ground field. Function fields of varieties of positive dimension over $F$ need not be perfect. A radicial parameter change is made only where required to define a reduced divisor or recover a label. Its invariance on rational points uses perfection of $F$ and of the finite factors. Separability of the common-neighbour maps instead follows from the normal-evaluation test. It is not inferred from perfection of the ground field.

\begin{remark}[Checks on inseparability]
The family $y^p=a$ over a field of characteristic $p$ has one rational point in each fibre over a perfect field, but its geometric generic fibre is nonreduced. Thus rational uniqueness does not justify a separable common-neighbour cover. After the radicial change $a=b^p$, reduction gives $y=b$, whose two projections are separable. This is the elementary local test for the divisor reduction above.

Likewise the map $b\mapsto b^p$ is bijective on rational points over a perfect field and has zero differential. One must parametrise the full vanishing subspace of the reduced divisor before applying the normal-evaluation test. The test is made on the image in the Grassmannian, not on a possibly inseparable old parameter space. In characteristic two, separable quadratic information is still retained. It is represented by an Artin--Schreier extension, rather than discarded as a radicial change.
\end{remark}

\section{Removing pair information simultaneously}
\label{src:BILATERAL}

The preceding incidence may have reducible intersections of two general neighbourhoods. A finite cover can record the component choice. The useful cover changes both vertex spaces at once, so that each lift of one endpoint determines a unique lift of the other. The degrees of both common-neighbour maps then decrease, ensuring that the process stops.

Work first over $\overline F$, and write $N_X,N_P$ for the current degrees. Let $p_1,\ldots,p_s$ be independent generic rows. In a common algebraic closure of $\overline F(P^s)$ let $A_i$ be the algebraic closure of $\overline F(p_i)$ and $A_{ij}$ the algebraic closure of $\overline F(p_i,p_j)$. These are closures inside the chosen common field.

\begin{lemma}[Independence of pair extensions]
\label{red:specialization}
A monic irreducible polynomial over $A_iA_j$ remains irreducible after adjoining all the singleton fields and all pair fields $A_{uv}$ with $\{u,v\}\ne\{i,j\}$.
\end{lemma}

\begin{proof}
Suppose that there is a proper monic factorisation. Only finitely many auxiliary algebraic elements occur in its coefficients. Put $L=A_iA_j$ and choose independent transcendence bases for the other row fields. Over a localisation of the polynomial ring over $L$ in these variables, all auxiliary elements and the inverses of all factorisation denominators can be made integral.

For each auxiliary element retain a monic equation involving only the indices from which it came. An element with indices $i,u$ has coefficients in $A_i$ and the variables of index $u$. An element with indices disjoint from $i,j$ has coefficients in $\overline F$ and its own two sets of variables. The corresponding statement holds for index $j$. Invert the finitely many coefficient denominators as well.

Specialise every extra transcendence variable to an element of $\overline F$ while avoiding all the inverted polynomials. Such a choice exists even though their coefficients lie in $L$. A nonzero polynomial over an extension of an infinite field cannot vanish on every tuple over that field, as follows by induction on the number of variables. Lying over extends the specialisation to the finite integral algebra of the auxiliary elements. Their individual equations show that their values belong respectively to $A_i$, $A_j$, or $\overline F$. Thus every value belongs to $L$. A denominator and its adjoined inverse still multiply to one, so denominators remain nonzero. The specialised monic factors retain their degrees and give a proper factorisation over $L$, a contradiction.
\end{proof}

Let $J_2$ denote the incidence of two rows and a common column. It is irreducible, since it is a fibre product over $X$ of morphisms with geometrically integral fibres. Its projection to $P^2$ is dominant and generically separable. Indeed the differential of the separable $s$-row common-neighbour map projects surjectively to the first two row coordinates and factors through $J_2$. Let $E_{12}$ be the relative separable algebraic closure of $\overline F(p_1,p_2)$ in $\overline F(p_1,p_2,x)$ at its generic point. Its embeddings index the geometric components of the generic two-row intersection.

\subsection{A cover that records singleton information}
\label{red:matched}

Suppose that
\[
 E_{12}\cap A_1A_2\ne\overline F(p_1,p_2).
\]
The intersection is separable over the pair field. It therefore belongs to the compositum of the two singleton separable closures. Choose one finite Galois extension of $\overline F(P)$, used on both indices, whose two copies contain this intersection. It gives a finite \'etale cover $P'\to P$ on an open.

The incidence $I'=P'\times_P I$ is irreducible. Its geometric generic fibre over $X$ is not integral. Otherwise $I'\times_X I'$ would be irreducible, whereas its generic algebra over $J_2$ splits because the two field extensions share the indicated nontrivial separable subfield. All resulting components dominate $J_2$ and $X$, which gives the contradiction.

Let $X'\to X$ be the cover defined by the relative algebraic closure of $\overline F(X)$ in $\overline F(I')$. It is generically \'etale, of degree $r\ge2$. The remaining extension is regular, and $I'\to X'$ has geometrically integral generic fibre. These rational maps extend on the required incidence open. In fact an element integral over the base pulls back to an element integral over the local rings of the smooth incidence, and these rings are normal.

Set $J=I\times_X X'$. Over a geometric generic row, its degree-$r$ cover of the old row divisor splits into $r$ sections. To see this, each row lift in $P'$ supplies a section. The map $I'\to J$ is dominant and finite \'etale on an open, so these sections cover the fibre. Two sections of a finite \'etale cover of a connected variety are equal or disjoint.

Let $P''$ be the relative algebraic constant cover for $J\to P$. It has degree $r$, is generically \'etale, and is dominated by $P'$. Regularity of $\overline F(I)$ over $\overline F(P)$ shows that $\overline F(P'')\overline F(I)$ has degree $r$ over $\overline F(I)$ and equals $\overline F(J)$. Both finite \'etale models are normalisations in this same field. Consequently, after a common restriction,
\begin{equation}
\label{red:match}
                   X'\times_X I\simeq P''\times_P I.
\end{equation}
The resulting incidence embeds in $P''\times X'$. Over each old geometric edge its two sets of vertex lifts are matched bijectively. A prescribed lift at either end determines exactly one lift at the other.

The new vertex fibres of the incidence are isomorphic to the old ones. Twins over different old vertices are excluded by projection. Different lifts of one vertex have disjoint neighbourhoods by the matching property. Thus both vertex spaces remain separated. The new $s$-row star variety has degree $r$ over the old star variety, whereas its row base has degree $r^s$ over the old row base. Both are irreducible, so the new degree is
\begin{equation}
\label{red:degree-drop}
                         N'_X=N_X/r^{s-1}.
\end{equation}
The same argument gives $N'_P=N_P/r^{s-1}$. All changes are \'etale, so separability is preserved.

\subsection{Descent and the choice of twists}
\label{src:LABELS-2}

We now make the construction over $F$ and keep rational surviving edges. A finite geometric Galois cover can be enlarged to one descending geometrically integrally to $F$. The required geometric extension is finite separable. A separable defining polynomial descends to $F_0(P)$ for some finite extension $F_0/F$. Since $F$ is perfect, we can take the Galois closure over $F(P)$, obtaining a finite Galois extension $M/F(P)$ whose compositum with $\overline F$ contains the required extension. Let $F_c=M\cap\overline F$. Lift $\sigma|_{F_c}$ to an automorphism $\gamma$ of $M/F(P)$. If $n$ is its order, combine it with $\sigma$ on $F_n$ and take the invariant field in $MF_n$. The constant-field calculation in Lemma~\ref{red:certificates} gives constants $F$ and recovers $MF_n$ after adjoining $F_n$. Its geometric field is $M\overline F$. Relative algebraic constant fields then define $X'$ and $P''$ over $F$. The construction commutes with extension to $\overline F$ because the remaining extensions are regular.

A rational old vertex need not have a rational lift in the chosen descent. We choose a twist of the whole matched diagram to preserve density. Let $A$ be the geometric deck group of the auxiliary Galois cover $P'\to P$. It acts on $I'$, hence on its relative constant cover $X'$, and subsequently on $J$ and $P''$. On the $r$ lifts of each geometric edge this action is transitive. Replace the descent action $\sigma$ by $a\sigma$ for $a\in A$, simultaneously on every space of the diagram. All these twists exist over $F$. One can choose a common finite cyclic field of definition whose degree is a multiple of the orders of the finitely many modified descent actions and descend there. Intersecting finitely many conjugate opens makes every restriction compatible.

For any old rational labelled edge, let $S$ be its set of matched geometric lifts. Then
\begin{equation}
\label{red:twist-average}
                     \frac1{|A|}\sum_{a\in A}|\operatorname{Fix}_S(a\sigma)|=1.
\end{equation}
For a specified $u\in S$, transitivity gives exactly $|A|/|S|$ elements $a$ with $a\sigma(u)=u$. Summing first over $u$ proves the identity. Summing it over the surviving edges shows that some twist retains at least a constant fraction of their number. There are finitely many twists, so one choice works on a set in the ultrafilter.

Pull back the label spaces along $P''\to P$ and $X'\to X$, retaining only matched lifts of legitimate edges. At a fixed new label an old neighbour label has at most one matched lift. Thus distinct neighbours still have distinct original projections, and both bounds $B_0$ persist. A deleted labelled edge has at most $r$ new lifts. Lower-order deletion losses remain lower order.

Repeat while the pair intersection field is nontrivial. Equation~\eqref{red:degree-drop} makes both positive integer degrees decrease at every step, so the process terminates. If the successive matching degrees have product $b$, then the terminal degrees satisfy
\[
                       N_X=b^{s-1}D_X,
             \qquad    N_P=b^{s-1}D_P.
\]
All restrictions made in this process remove proper edge loci. Their rational points number $O(q^{2s-2})$.

\subsection{Independent component choices at termination}
\label{red:terminal}

Use the current notation at termination and put $K=\overline F(P^s)$. We have
\[
              E_{12}\cap A_1A_2=\overline F(p_1,p_2).
\]
The separable singleton compositum is Galois over the pair field. The usual disjointness criterion for a Galois extension, followed by invariance under purely inseparable base change, implies that the degree of $E_{12}$ is unchanged after adjoining $A_1A_2$. Let this degree be $c$.

For each unordered pair $\{i,j\}$ let $\mathcal D_{ij}$ be the $c$ geometric components of the common columns of $p_i,p_j$. Every assignment of one component to each pair is realised by some common column of all $s$ rows. To prove this, begin with a generic solution $x_0$. Its projection to each two-row incidence is generic and determines one embedding of $E_{ij}$ in $K(x_0)$. Over the compositum of all $A_i$, Lemma~\ref{red:specialization} shows successively that the joint degree of these pair fields is
\[
                               c^{\binom s2}.
\]
Thus every choice of their embeddings occurs simultaneously. Extend such an embedding to an automorphism of the algebraic closure fixing the singleton fields and apply it to $x_0$. This realises the chosen components. In particular $D_X\ge c^{\binom s2}$. Two component assignments can be realised separately by two solutions.

\subsection{The four-edge test}
\label{red:squares}

Consider the variety of one row and two distinct incident columns. It is irreducible of dimension $3s-2$. It dominates $X^2$. Indeed its columns are individually generic, their neighbourhood closures are distinct, and the common row space has dimension at most $s-2$. The image consequently has dimension at least $2s$. The generic two-column intersection is pure of dimension $s-2$, since it is the intersection of two distinct integral divisors in a smooth $s$-fold.

A square consists of two distinct rows and two distinct columns with all four incidences. Every component dominating $X^2$ has dimension $4s-4$. Each of its rows is individually generic. If the row pair were nongeneric, separation of neighbourhood closures would bound the dimension by
\[
                         (2s-1)+2(s-2)<4s-4.
\]
Thus the component also dominates $P^2$. The same argument in the reverse orientation proves the converse. In particular the dominating square components can be studied from either side.

At a generic square define $R(p,q;x,y)$ to mean that $p,q$ belong to the same geometric component of $I^x\cap I^y$. The rows lie away from overlaps of those components. Equality of component labels is invariant under simultaneous conjugation, so it is constant on each generic square component.

Fix a generic row pair $p_i,p_j$. For any $U,V\in\mathcal D_{ij}$ the off-diagonal part of $U\times V$ is nonempty and irreducible, since $s-2>0$. Its generic point gives a well-defined Boolean entry $R_{ij}(U,V)$. If the general two-column intersection is reducible, this table has both truth values. Products of equal row components and products of different row components supply the two values, and every corresponding square component dominates the row-pair base.

The test applies to every pair of distinct common solutions of a generic $s$-tuple, not just to a further unspecified general pair. Let $x,y$ be such solutions. They are individually generic and algebraic over $K$, so
\[
 s^2\le \trdeg_{\overline F}\overline F(x,y)+s(s-2)\le s^2.
\]
The first inequality uses the bound on the dimension of their common rows. Equality forces $x,y$ to be jointly generic and the rows to be jointly generic in a product of components over $\overline{F(x,y)}$. For each pair of row indices this gives
\[
             \trdeg_{\overline F}\overline F(p_i,p_j,x,y)=4s-4.
\]
Thus $x,y$ are generic in the product of their chosen components over the algebraic closure of the row-pair field. The table entry is exactly their component-equality test.

Suppose now that the two-column intersection is reducible. Every table has both values, so $c\ge2$. Choose an off-diagonal entry in the table for pair $12$. Whatever its value, choose entries for pairs $13$ and $23$ so that exactly two of the three entries are true. Fill the remaining tables arbitrarily. The independent component choices give a solution $x$ realising all first coordinates and a solution $y$ realising all second coordinates. They are distinct because the entry at pair $12$ was off-diagonal. The three truth values now express equality of the component labels of $p_1,p_2,p_3$ in one fixed two-column intersection. Equality cannot hold on exactly two edges of a triangle. This contradiction proves geometric irreducibility of the two-column intersection.

There is consequently only one square component dominating $X^2$, and hence only one dominating $P^2$. If a generic two-row intersection were reducible, the equal-component and unequal-component products would give two such components. It too is geometrically irreducible. Both intersections are geometrically reduced. They are pure codimension-two local complete intersections in smooth varieties, so have no embedded components. The separability of the $s$-star map gives generic smoothness for the pair map as above. A generically reduced local complete intersection with no embedded components is reduced, also after algebraic closure. This proves geometric integrality in both orientations.

Finally consider ordered pairs of distinct solutions over a general $s$-tuple of rows. Every dominating component has dimension $s^2$. The preceding transcendence-degree bound forces it to dominate $X^2$. Over a general column pair the row fibre is a product of $s$ geometrically integral two-column intersections, so there is at most one such component. If $D_X\ge2$, it is nonempty and unique. Components of an ordered-pair cover are the orbits of geometric monodromy on ordered distinct pairs. The group is therefore doubly transitive. Interchanging the sides proves the assertion for $D_P$.

\section{The labelled and unlabelled outputs}
\label{src:TRANSFER}

The geometric construction is complete. We now specify how its rational data are used. Keep the full definable relation $\Gamma$ on the terminal labels. Every choice of support, finite cover, twist, and open has a fixed finite presentation, even when its choice was guided by the arbitrary surviving graph. Definability is asserted only for $\Gamma$, never for its deletions.

Independently select one label over each underlying vertex having a label, uniformly among the available labels. All fibre sizes are bounded by a fixed constant. Each surviving labelled edge has probability bounded below of being selected, so the expected number of selected edges is $\gg q^{2s-1}$. Some selection gives an unlabelled subgraph $H$ of that order. It inherits both bounds $B_0$. There is no assertion that $H$ contains almost every rational point of $I$.

To obtain the certificate data in Theorem~\ref{thm:model}, choose a geometrically integral row-label component carrying $\gg q^{2s-1}$ legitimate edges. Such a component exists by equivariant stratification. A lower-dimensional row-label locus contributes only $O(q^{2s-2})$ edges, because full degrees and label multiplicities are bounded. The separable part of its finite map to $P$ gives a geometrically integral finite \'etale cover $T\to P$ on opens. The remaining map is finite radicial. It recovers the original row label uniquely on rational points, and this recovery is expressible in the field formula.

Write $L_P^\circ$ for this row-label component. Its original projection to $P_0$ has bounded fibres, so it dominates $P_0$. In particular $L_P^\circ\times_{P_0}L_P^\circ$ has dimension $s<2s$. In every finite power of $L_P^\circ$, avoiding these pairwise coincidences is a dense open condition. The same holds on the corresponding power of $T$ because the finite radicial surjection on our opens is a universal homeomorphism.

The variety $I_T=T\times_P I$ is geometrically integral by the geometrically integral row fibres. Apply Lemma~\ref{red:certificates} to legitimate edges above it, keeping the column label as a coordinate. A certificate piece of dimension $2s-1$ has geometrically integral source $Y$. Forgetting the column label gives a dominant generically finite map $Y\to I_T$, since the label map is finite and $I_T$ is integral of the same dimension. Its image contains an edge open $U$. Keep the map to $L_X$. The reduced closure of its image is a single geometrically integral component of dimension $s$, since $Y$ is geometrically integral, $Y\to X$ is dominant and $L_X\to X$ is finite. Restrict to the inverse image of $U$ and to any other fixed dense opens needed later.

This establishes all claims in Theorem~\ref{thm:model}. The later marked-tuple argument must keep one column label for all edges incident with that column. Separate edge certificates with unrelated column labels would not certify a rectangle in the original graph.

\begin{proposition}[Thinner surviving graphs]\label{red:thinner}
Fix $s\ge4$, the formulas of the full graph, the budget $Cq^s$
on each vertex class and the common-neighbour bound $B_0$.
Suppose the full graph has $O(q^{2s-1})$ edges. Let an arbitrary
subgraph satisfy the two common-neighbour bounds and have
$\gg\alpha q^{2s-1}$ edges, where
\[
                   0<\alpha=\alpha(q)\le1,\qquad
                   \alpha^{s+1}q\longrightarrow\infty .
\]
All conclusions of Theorem~\ref{thm:model} hold with the
surviving edge counts on the labels and in $H$ replaced by
$\gg\alpha q^{2s-1}$. In particular both bounds $B_0$ persist.
The full terminal labelled relation $\Gamma$ has order $q^{2s-1}$
in edges. Any fixed-formula subrelation of this $\Gamma$ of that
order admits the certificate data $T,Y$ of the theorem, with its
own row cover and certificates. The comparison constants are
independent of $q$ and $\alpha$.
\end{proposition}

\begin{proof}
We indicate each use of density in the construction. Since
$\alpha q\to\infty$, the lower-dimensional certificate pieces
together have $O(q^{2s-2})=o(\alpha q^{2s-1})$ edges. Some support
$W$ of dimension $2s-1$ carries $\gg\alpha q^{2s-1}$ surviving
edges. Both vertex projections have dimension $s$ as before,
since the star estimate for a smaller projection gives only
$O(q^{2s-2}+q^s)$ edges. The same comparison pays for discarding
proper edge loci at every later step.

At each of the two divisor maps, the full degree bound
$O(q^{s-1})$ gives $\gg\alpha q^s$ useful labels with surviving
degree $\gg\alpha q^{s-1}$. This degree tends to infinity. For
$b$ useful labels giving one parameter, the star count gives
\[
                  b(\alpha q^{s-1})^s\ll q^{s(s-1)} .
\]
Hence there are $\gg\alpha^{s+1}q^s$ distinct parameters, more
than can lie in a set of bounded degree and dimension $s-1$.
The separability and degree calculations are geometric. Averaging
twists in~\eqref{red:twist-average} and selecting one label per
vertex each cost only a constant factor.

Finally the definable relation $\Gamma$ contains too many surviving
edges to have dimension less than $2s-1$. The reverse inequality
follows from the full degree bound. For a subrelation as in the
statement, lower-dimensional row-label pieces cost $O(q^{2s-2})$
edges. Choose a top-dimensional component carrying a positive
fraction and repeat the certificate construction above.
\end{proof}

Proposition~\ref{red:thinner} concerns the model only. The counting
arguments from Section~\ref{sec:cuts} onwards use a surviving
density bounded below by a constant. No assertion about the number
of rectangles in a thinner graph follows from this proposition.

\section{General intersections and independent solutions}
\label{src:ORBITS}\label{sec:cuts}

The model of Theorem~\ref{thm:model} separates two questions. Which
configurations of common neighbours can occur over an algebraic closure?
Which of those configurations can be realised over the finite field
with the right labels? Until we return to the labels we use only the
geometry of $I$ and the retained, unlabelled graph $H$. In particular,
$H$ need only contain a positive proportion of the incidences.

Write $I_p$ for the columns incident with a row $p$ and $I^x$ for
the rows incident with a column $x$. Work in either orientation and put
$r=s-1$. A general ordered tuple of $s$ rows has $D_X$ common columns.
Over the open of the finite \'etale cover, write $\Omega$ for the set of
these solutions at the geometric generic point. The geometric monodromy
group $G$ acts on $\Omega$, with degree $D=D_X$. In the opposite
orientation the corresponding degree is $D_P$.

\subsection{Counting with retained incidences}\label{src:DEPENDENCE-1}

Trim $H$ by successively removing vertices of current degree below
$\delta q^{s-1}$. This costs $O(\delta q^{2s-1})$ edges in all, so for
a sufficiently small fixed $\delta>0$ the remaining graph still has
$\gg q^{2s-1}$ edges. We keep the notation $H$ for it. All its
nonisolated vertices have degree $\asymp q^{s-1}$, by the uniform
upper bound in the model.

Any $h$ distinct columns, $1\le h\le s$, have at most
\begin{equation}\label{eq:partial-codegree}
                           O(q^{s-h})
\end{equation}
common rows in $H$. At each common row there are
$\gg q^{(s-h)(s-1)}$ ways of extending the columns to $s$ distinct
neighbours. Each of $O(q^{s(s-h)})$ possible extensions has at most
$B_0$ common rows. The same estimate holds with rows and columns
interchanged.

Two consequences will be useful. The first detects general positions
using several rows. For $h<s$ there are $\gg q^{s^2}$ ordered
$K_{s,h}$ in $H$ with $s$ rows. Indeed, the $\gg q^s$ nonisolated
rows give $\gg q^{s+h(s-1)}$ ordered stars of $h$ columns. The mean
number of common rows of an ordered column tuple is thus
$\gg q^{s-h}$, which tends to infinity. Convexity of the binomial
coefficient on the nonnegative integers gives
$\gg q^{hs}(q^{s-h})^s$ choices of the rectangle. A fixed proper
closed subset of $X^h$ accounts for at most $O(q^{s^2-1})$ choices
by~\eqref{eq:partial-codegree}. One in $P^s$ costs just as little,
since $s$ distinct rows have at most $B_0$ common columns. We may
therefore impose any fixed dense opens in the two products.

The second consequence detects an algebraic dependence using only one
row. This also works when $h=s$, where the preceding convexity
argument breaks down.

\begin{lemma}\label{lem:reject}
For $1\le h\le s$, let $\mathcal B$ be a family of
$O(q^{(h-1)s})$ ordered tuples of $h$ distinct columns. The number
of stars in $H$ consisting of a row and a tuple in $\mathcal B$
is $O(q^{h(s-1)})$. In particular, this holds for the rational
tuples in any fixed algebraic family of dimension at most $(h-1)s$.
\end{lemma}
\begin{proof}
Multiply the size bound by~\eqref{eq:partial-codegree}.
For the last assertion use the dimension estimate, taking the union
of conjugate loci if necessary.
\end{proof}

In particular, a construction producing
$\gg q^{s+(h-1)(s-1)}$ such stars would exceed this bound by a
factor of order $q$.

\subsection{Proper cuts}\label{src:ORBITS-2}

The reduction gave geometric integrality for the intersection of two
general neighbourhoods. A pair of test points propagates it to every
positive-dimensional cut.

\begin{theorem}\label{thm:cuts}
For $1\le h<s$ the common row variety of $h$ general columns is
geometrically integral of dimension $s-h$. Two general points on it
are jointly general in $P^2$ as the columns vary. Both conclusions
hold with the two sides exchanged.
\end{theorem}
\begin{proof}
Work over $\overline F$. The variety of one row and $h$ incident
columns is smooth and integral of dimension $s+h(s-1)$, by projection
to the row. Its map to $X^h$ is dominant and generically smooth.
Indeed, one can forget the last $s-h$ columns in the corresponding
map to $X^s$, whose differential is generically invertible.
Every component of the geometric generic fibre has dimension $s-h$.
On the smooth ambient $P$ this fibre is cut out locally by $h$
equations, so it is a local complete intersection and has no embedded
components. The nonsmooth locus of the map has smaller dimension in
the total space, hence smaller dimension on the generic fibre. Thus
the geometric generic fibre is reduced.

Now take the fibre square over $X^h$. Each component dominating $X^h$
has dimension
\[
                hs+2(s-h)=2s+h(s-2).
\]
At its generic point each of the two rows is individually generic
in $P$. Indeed, each projection to the one-row incidence has generic
fibre of dimension at most $s-h$ over the generic column tuple.
The two rows are distinct, since the diagonal has smaller dimension.
By separation their neighbourhood closures are distinct, so every
common column has at most $s-2$ parameters over the pair of rows.
If that pair were not jointly generic, the total dimension would be at
most $2s-1+h(s-2)$.

Thus all these components dominate $P^2$. Over a general pair of
rows, the $h$ columns vary in a product of geometrically integral
varieties by Theorem~\ref{thm:model}. Consequently there is only
one such component. If the geometric generic common row variety had
several components, pairs on the same component and pairs on different
components would give two nonempty Galois-invariant collections of
components of the fibre square. They would give distinct components
over the generic column tuple, a contradiction.
\end{proof}

\subsection{Independence and closure}
\label{src:ORBITS-3}

Take the input rows $p_1,\ldots,p_s$ jointly generic over $\overline F$.
All solution coordinates lie in an algebraic closure of their function
field. For a tuple $A$ of solutions we write $\overline F(A)$ for
the field generated by its column coordinates.

\begin{definition}\label{def:independent}
An ordered $h$-tuple $A$ of solutions is \emph{independent} if
$\trdeg_{\overline F}\overline F(A)=hs$. Its \emph{closure}
$\operatorname{cl}(A)$ in $\Omega$ consists of the solutions
algebraic over $\overline F(A)$.
\end{definition}

Independence means that, as the input rows vary, the columns can
move freely in their full product. The following result stops one
step short of the square $s$ by $s$. This last step will require
the divisor class of the incidence.

\begin{lemma}\label{lem:orbits}
For $1\le h\le r$ independent $h$-tuples exist and form one
$G$-orbit. Given such a tuple $A$, the input rows are independent
general points of its common row variety over $\overline F(A)$.
The field obtained by adjoining them to $\overline F(A)$ is regular
over that field. Each $y\in\Omega$ either belongs to
$\operatorname{cl}(A)$ or adds exactly $s$ to the transcendence degree.
\end{lemma}
\begin{proof}
Over the finite \'etale open in $P^s$, the components parametrising
ordered lists of $h$ distinct solutions correspond to the orbits of
$G$. At least one projects dominantly to $X^h$. Otherwise the
projections would lie in a fixed proper closed subset, contrary to the
rectangle count. Over the generic point of $X^h$ the $s$ input rows
vary in an open of the $s$-fold product of the common row variety.
Theorem~\ref{thm:cuts} makes this product geometrically integral.
It gives uniqueness of the component and the asserted regularity,
including in positive characteristic.

Write $Z$ for this common row variety and let
$c=\trdeg_{\overline F(A)}\overline F(A,y)$. If the rows incident
with $y$ do not contain a dense open of $Z$ after extending scalars,
each input row has at most $s-h-1$ parameters over $A,y$. Hence
\[
                     s^2\le hs+c+s(s-h-1),
\]
which forces $c=s$. In this case $y$ is an independent extension.
In the other case suppose $c>0$. Over an algebraic closure of
$\overline F(A)$ take a new generic point of the locus of $y$,
independent from the input rows over this algebraically closed
field. Its row neighbourhood still contains a dense open of $Z$.
The input rows remain general on $Z$ over the new point. They are
therefore all incident with it, although it is transcendental over
the input rows. This contradicts finiteness of their common-column
fibre.
\end{proof}

For an independent $h$-tuple $A$, an independent $r$-tuple contains at most $h$ entries from
$\operatorname{cl}(A)$. Average its translates under the transitive
group $G$ to get
\begin{equation}\label{eq:closure}
                 |\operatorname{cl}(A)|\le hD/r.
\end{equation}
For $h<r$ the remaining entries form one orbit under the pointwise
stabiliser of $A$, since the independent $(h+1)$-tuples form one
orbit. Iterating gives
\begin{equation}\label{eq:orbit-order}
            |G|\ge D^j\prod_{i=0}^{j-1}(1-i/r)
                  \qquad(1\le j\le r).
\end{equation}
For $h=r$ the dichotomy of Lemma~\ref{lem:orbits} still holds.
We have made no assertion of transitivity on the independent
$s$-tuples.

\guidepart{Two lower bounds for the geometric degrees}
\section{Linear incidences and the rank of a family of sections}
\label{src:HYPERPLANES}\label{sec:linear}

Suppose first that on a product of affine opens the reduced incidence
divisor is the divisor of a regular function. Such a function is a
finite sum of products of a row function and a column function. Its
shortest expression puts the columns in a projective space and makes
the rows hyperplanes. How small can that space be? We give a counting
argument which also applies later, when only a subfamily of columns
can be put in a single projective space.

\subsection{A restriction on small subspaces}
\label{src:HYPERPLANES-4}

We first isolate a consequence of the bound on common neighbours.
The flexibility to count vertices with multiplicity will be useful
when the projective representation is only partial.

\begin{lemma}\label{lem:smallspace}
Consider $O(q^s)$ rows equipped with linear forms over $\F_q$ and a
set of columns equipped with nonzero vectors in the same pairing.
Repeated vectors, repeated forms and the zero form are allowed. A
column is annihilated by $O(q^{s-1})$ rows and has at least
$\alpha q^{s-1}$ retained neighbours, all among them. Every $s$
distinct columns have at most $B_0$ common retained neighbours.
If a vector subspace of dimension at most $s$ contains the vectors
of $v$ columns, counted as distinct vertices even when their
vectors agree, then
\begin{equation}\label{eq:local-space}
                \alpha vq^{s-1}\ll vq^{s-1-1/s}+q^s .
\end{equation}
In particular, $v=O(q)$ if $\alpha$ is bounded below by a positive
constant.
\end{lemma}

\begin{proof}
Restrict the forms to this subspace, and group the rows by the
resulting projective form, with a separate class for zero.
Write $m_i$ for the size of class $i$ and $a_i$ for the number of
the $v$ columns that its forms annihilate. A nonzero vector is killed
by $O(q^{s-2})$ classes. Counting first classes and then individual
rows gives
\[
          \sum_i a_i\ll v q^{s-2},\qquad
          \sum_i m_i a_i\ll v q^{s-1}.
\]
In class $i$ the sum, over its rows, of the numbers of $s$-sets of
retained neighbours among the $v$ columns is at most
$B_0\binom{a_i}{s}$. Convexity bounds the number of retained edges
there by $O(a_i m_i^{1-1/s}+m_i)$. Summing and applying H\"older gives
\[
 \alpha v q^{s-1}\ll
 \left(\sum_i m_i a_i\right)^{1-1/s}\!
 \left(\sum_i a_i\right)^{1/s}+q^s ,
\]
as required.
\end{proof}

\subsection{Equal sums on a hyperplane}
\label{src:SUMS}\label{src:RANK-2}

Keep $s\ge4$, $k=\lfloor s/2\rfloor$ and $e=s-2k$.
To make $s$ distinct columns we seek two disjoint representations of
one vector as a sum of $k$ scaled points. When $s$ is odd we use a
further point as a centre of projection. It is the same point for both
representations. We call it the \emph{pivot}.

Keeping the actual degree of each row gives a saving of a whole
power of $q$ in a moment which the elementary star count only bounds
by $O(q^{ds})$.

\begin{proposition}\label{prop:rank-moment}
Let $2\le d\le s$ and let $U$ be any set of rational points of a
nondegenerate geometrically integral projective $d$-fold
$Y\subset\PP^{R-1}$ over $\F_q$, of bounded degree in fixed ambient
dimension. Take $O(q^s)$ rows, each given by a hyperplane $H$ and a
set of $a_H$ retained neighbours in $U\cap H$. Hyperplanes may repeat,
and each occurrence is a separate row. Assume that $s$ distinct points
of $U$ have at most $B_0$ common retained rows. If $R\le kd+e$, then
\begin{equation}\label{eq:rank-moment}
                        \sum_H a_H^s\ll q^{ds-1}.
\end{equation}
In particular, H\"older gives $\sum_H a_H\ll q^{d+s-1-1/s}$.
\end{proposition}

\begin{proof}
Write $a=a_H$. Rows with $a\le A q^{d-1-1/k}$, for a sufficiently
large fixed $A$, contribute $O(q^{ds-s/k})$ in total. Consider a
remaining row. Its hyperplane section has pure dimension $d-1$
and bounded degree. Some geometrically integral component $Z$ of its
reduced geometric support contains $\gg a$ retained points. This
component is defined over $\F_q$, since otherwise its rational points
lie in the intersection with a distinct conjugate, of size $O(q^{d-2})$.

Take a standard coordinate chart containing $\gg a$ of these points. If $e=1$, use
any of them as pivot $w$ and project the vector space by its line.
Write $\pi_w$ for this projection. If $e=0$, use a single empty
choice for $w$ and take $\pi_w$ to be the identity. We use $H$ also
for the vector hyperplane. On the chart write $v_y$ for a normalised
representative of $y$. Consider the sum map
\[
                 ((y_i,\lambda_i))_{i=1}^k
                   \longmapsto z=\sum_{i=1}^k
                              \lambda_i\pi_w(v_{y_i})
\]
on the distinct points of $Z$ in the chart other than the pivot,
with all $\lambda_i\ne0$. Over the algebraic closure the source is
integral of dimension $kd$. The dimension $m$ of the image satisfies
$m\le R-1-e<kd$.

\paragraph{Why every summand moves.}
At a generic representation every individual point $y_i$ has
positive transcendence degree over the sum. Otherwise symmetry would
make all $y_i$ algebraic over the sum. If the projected directions
span a vector space of dimension $\ell$, then $k$ generic directions
have rank $\min(k,\ell)$, by successive choice outside the preceding
span until it is full. Given the points and the sum, there would be
at most $k-\min(k,\ell)$ free scalar parameters. Thus
\[
                  m\ge k(d-1)+\min(k,\ell).
\]
For $\ell\ge k$ this contradicts $m<kd$, and for $\ell<k$ it
contradicts $m\le\ell$. The argument uses the original points, even
when the projection identifies directions.

For each $i$ the map to $(z,y_i)$ therefore has image of dimension
at least $m+1$. Impose for every $i$ the constructible condition
that the fibre of the map to $(z,y_i)$ at its image has dimension
at most $kd-m-1$. The good representations so obtained contain a
dense open. There are $O(q^m)$ possible sums, at most $O(q^{kd-1})$
exceptional representations, and $O(q^{kd-m-1})$ good ones at any
prescribed sum with one prescribed point in one specified position.

\paragraph{Uniformity at every pivot.}
Here is a justification of the uniform bounds, since the choice of
component and pivot can depend on the retained points. A projective
variety of dimension $b$ and degree $\Delta$ is cut out set-theoretically
by forms of degree at most $\Delta$ when it is integral. Indeed over
the algebraic closure take a point outside the variety and a general
linear space of codimension $b+1$ through that point. It misses the
variety by a dimension count. In codimension one the variety is already a hypersurface.
Otherwise project to $\PP^{b+1}$ from a hyperplane of this linear
space avoiding the point, so the centre misses the variety. The projection on the variety is finite, since each fibre is
projective and contained in an affine space. Its image is a hypersurface
of degree at most $\Delta$. Indeed, a general line meets the image
in as many distinct points as its degree. The linear preimage meets
the variety in a finite set by finiteness of the projection, so this
number is at most $\Delta$ by B\'ezout. The equation of the image
separates the chosen point from the variety.
Taking bases of the spaces of vanishing forms gives a bounded list of
equations. These spaces descend when the variety does.

We can therefore use coefficient spaces of finite type over $\mathbb Z$
for the possible $Z$. On a standard pivot chart the quotient projection
is given by subtracting a multiple of the normalised pivot to kill
its chosen coordinate. All the maps above are consequently given in
finitely many families over $\mathbb Z$. Their images and the loci of
specified geometric fibre dimension are constructible
\cite[Tags 054K and 05F9]{Stacks}. Decompose the constructible
image of the sum map into finitely many locally closed reduced
subschemes. Apply fibre dimension to each projection to parameter
space and take the maximum of the dimensions. This gives a
stratification on which $m$ is fixed. Applying fibre dimension
again to the maps to $(z,y_i)$ on each stratum makes the good
and exceptional loci constructible.

For any choice of parameters, a constructible set of
dimension $b$ from these families has $O(q^b)$ rational points
uniformly. Indeed, on affine charts write it as a bounded union of
locally closed sets. The degrees of the component closures are bounded
by B\'ezout. On each positive-dimensional component one can slice by
a nonconstant coordinate at its $q$ possible rational values and
induct on dimension. This proof applies also to geometric components
and uses no separability of the sum map.

\paragraph{Disjoint representations.}
For this row and pivot let $n(z)$ count good representations using
only the retained points on the chosen chart of $Z$. There are
$\gg(qa)^k$ in all, since the error $O(q^{kd-1})$ can be absorbed by
choosing $A$ large. Discard sums with
$n(z)<\varepsilon(qa)^k q^{-m}$ for a sufficiently small fixed
$\varepsilon>0$. This leaves $\gg(qa)^k$ representations. At each
remaining sum a fixed representation overlaps in a point with at most
$O(k^2q^{kd-m-1})$ other good representations. Since
$(qa)^k\ge A^k q^{kd-1}$, we can choose $A$ so that at least half the
ordered pairs at each remaining sum have disjoint point sets.
Here the geometric constants are fixed first, then $\varepsilon$ is
chosen small, and finally $A$ large.

\paragraph{Counting a pair only a bounded number of times.}
\label{src:SUMS-2}\label{src:RANK-3}
Let $M_w(z)$ count all representations with distinct points from $U$
other than the pivot, with no row, component or goodness conditions.
For this global count fix representatives once for all points by
choosing the first nonzero coordinate to be one. A change from a
chart representative just rescales its coefficient bijectively.
In particular the two representations of a pair can be identified
independently of the row. We have
\[
 \sum_z M_w(z)\ll q^{k(d+1)},\qquad
 \sum_{z\in\pi_w H}M_w(z)\ll q^{k(d+1)-1}.
\]
For the second bound, if some point is outside $H$, its coefficient
is determined by the hyperplane condition once all the other
coefficients are fixed. The pivot lies in $H$ when present.
If all points lie in $H$, each has $O(q^{d-1})$ choices.

Give each ordered disjoint pair of sum $z$ weight $1/M_w(z)$.
By Cauchy--Schwarz over the remaining sums its total weight at this
row and pivot is at least a constant times
\[
          \frac{(qa)^{2k}}{q^{k(d+1)-1}}
                       =q^{1-k(d-1)}a^{2k}.
\]
There are $\gg a^e$ choices of pivot. Conversely the $2k$ points and
the pivot when present are $s$ distinct points of $U$, so any such
pair with its pivot is used by at most $B_0$ rows. Summing first
over rows and then over the global representations gives
\[
 q^{1-k(d-1)}\sum_{H:\,a_H>A q^{d-1-1/k}}a_H^s
       \ll B_0\sum_w\sum_z M_w(z)
       \ll q^{ed+k(d+1)} .
\]
Since $ed+k(d+1)+k(d-1)=ds$, this proves~\eqref{eq:rank-moment}.
\end{proof}

\begin{lemma}\label{lem:rank-weighted}
Use the points and incidence hypotheses of
Proposition~\ref{prop:rank-moment} without assuming $R\le kd+e$, and allow
additional rows whose form is zero. Suppose $|U|\gg q^d$, every point of $U$
is annihilated by $O(q^{s-1})$ rows and has $\gg q^{s-1}$ retained
neighbours. Then
\[
                            R\ge kd+e+1.
\]
Moreover, $\gg q^s$ distinct nonzero projective row forms occur at
rows with $\gg q^{d-1}$ retained neighbours.
\end{lemma}
\begin{proof}
There are at most $O(q^{s-1})$ zero forms. By the star count used
in Lemma~\ref{lem:smallspace}, their contribution is
\[
         O\big(q^d(q^{s-1})^{1-1/s}+q^{s-1}\big)=o(q^{d+s-1}).
\]
The other rows contribute $\gg q^{d+s-1}$, so their $s$th moment is
$\gg q^{ds}$ by convexity. This proves the rank bound.
As each nonzero form kills at most $O(q^{d-1})$ points, there are
$\gg q^s$ rows of the stated degree. For a fixed projective form,
each such row uses $\gg q^{s(d-1)}$ distinct $s$-sets from a common
pool of $O(q^{s(d-1)})$ choices, each used at most $B_0$ times.
This bounds the multiplicity of the form.
\end{proof}

\subsection{The projective model}\label{src:HYPERPLANES-1}

We return to the incidence $I$ of Theorem~\ref{thm:model}.
We say that it has a \emph{product equation} if, on a product of
dense affine opens over $F$, its reduced closure is the divisor of
one regular function, with multiplicity one. This condition will
arise from a decomposition of line bundles in the next section.

\begin{theorem}\label{thm:linear}
Suppose the incidence has a product equation. Then in each orientation
some $s$ solutions are independent. Moreover,
\[
       D_P,D_X\ \ge\ (k-1)s+e+2\ \ge\ 2s-2 .
\]
\end{theorem}

\begin{proof}
Choose a shortest expression over $F$ for the function on the product,
\[
                     f(p,x)=\sum_{i=1}^R a_i(p)b_i(x).
\]
The two lists of functions are linearly independent, also after extending
scalars to $\overline F$. Removing their common zero loci gives rational
maps $a,b$ into dual projective spaces of dimension $R-1$. Denote the
projective closures of their images by $Y_P,Y_X$. Both span their
ambient spaces.

These maps are birational onto the images. Indeed, proportional images
at general points give the same neighbourhood closures and hence the
same point, by separation. Each map is therefore generically finite
with one geometric point in its generic fibre. For separability, a
tangent vector killed by the column map at a general solution would be
killed by the differentials of the equations $f(p_i,x)=0$ for all
$s$ input rows. These are local defining equations of the common
solution fibre, since the divisor has multiplicity one and all the
pairs are on the smooth incidence open. The fibre is \'etale. Thus
the differential is injective. The same argument applies to rows.

Pass to fixed opens where both maps are isomorphisms onto their
images. For the counts, these opens are chosen over $F$ and spread
to the finite fields. The discarded vertex sets have $O(q^{s-1})$
points each, costing $O(q^{2s-2})$ retained edges. Trim once more
as in Section~\ref{sec:cuts}. The remaining columns give
$\gg q^s$ distinct points of $Y_X$ and each of them is annihilated
by $O(q^{s-1})$ rows, since $Y_P$ is nondegenerate. Thus
Lemma~\ref{lem:rank-weighted} with $d=s$ yields
\begin{equation}\label{eq:linear-rank}
                       R\ge ks+e+1\ge 2s+1 .
\end{equation}

\paragraph{Counting the last intersection.}
Cut $Y_X$ by the hyperplanes associated with $j$ general rows,
$1\le j\le s$. Each fixed projective point imposes at least one
condition on a row, since the row family spans. Hence the cut has
dimension at most $s-j$, and its intersection with any fixed boundary
of $Y_X$ has dimension at most $s-j-1$. The same upper bound holds
for the part of the cut where one incidence is missing from the open
$I$. Indeed that pair has at most $2s-2$ parameters, and each other
row contributes at most $s-1$. These dimension estimates are taken
over the varying $j$ rows.

Every component has dimension at least $s-j$ by the number of
equations. For $j<s$ the support is therefore irreducible and
generically reduced by Theorem~\ref{thm:cuts}. For $j=s$ the cut
consists exactly of the $D_X$ reduced points of the generic solution
set. Each successive hyperplane preserves degree. To see this even
in the presence of embedded components, a general member of our
base-point-free family avoids the generic points of all associated
subvarieties of the preceding cut. Multiplication by its linear form is
then injective on the structure sheaf twisted by $-1$, and the Hilbert
polynomial of the next cut is the first difference. Thus
\[
                         D_X=\deg Y_X,\qquad D_P=\deg Y_P .
\]

\paragraph{Spans of the cuts.}\label{src:HYPERPLANES-2}
Each cut spans a hyperplane of the preceding span. Normalise the
reduced projective variety of the preceding cut, starting with
$Y_X$ itself. The pullback of the next linear form $h$ has no
divisorial component over the boundary, since a general member
avoids the finitely many boundary divisors on this normalisation.
On the smooth open it vanishes simply along the generic point of
each positive-dimensional cut and at each point of the final cut.
The same boundary argument applies to the complement of this smooth
open. Thus, if a linear form $\ell$ vanishes on the support of the
new cut, the function $\ell/h$ has no divisorial poles on the
normalisation. It is regular by normality and constant by
projectivity. This proves the assertion about spans.

The $D_X$ points of the last cut consequently span a vector space
of dimension $R-s$. Moreover, any list of at most $s$ solutions
with linearly independent representatives is independent in the sense
of Lemma~\ref{lem:orbits}. To prove this by induction, take an
independent $j$-tuple $A$ with $j<s$. If a further column $y$
contributes fewer than $s$ parameters, its row divisor contains a
dense open of the common row variety of $A$, by the dimension
calculation in that lemma. Applying the span assertion with sides
exchanged, this common row variety spans the annihilator of the
vectors $b(x)$ for $x\in A$. Hence $b(y)$ lies in their span.
The induction starts because every solution is generic in $X$.
By~\eqref{eq:linear-rank} we can choose $s$ linearly independent
representatives, as required.

\paragraph{Excluding minimal degree.}\label{src:SUMS-3}
We have $D_X\ge R-s$. Equality would make $Y_X$ a variety of minimal
degree, of degree at least $s+1\ge5$. The classification
\cite[Theorem~0.1]{EGHP} leaves only a rational normal scroll over
the algebraic closure, possibly a cone. The geometric scroll
description spreads to the finite fields after a bounded extension.
The ruling descends in every characteristic. One can apply
\cite[Theorem~24(2)]{RX} using a smooth rational point supplied by
Lang--Weil, since the rank-four quadric exception does not arise.
Here is a direct argument for the weaker count we need.

The ruling is a curve of $(s-1)$-planes in the Grassmannian.
Off the vertex each point lies on a unique such plane. If Frobenius
moved the ruling, a general plane in the conjugate ruling would
dominate the first parameter curve away from the vertex. Otherwise
it would itself be a plane of the first ruling. The general fibre
has dimension $s-2$. Thus two general planes of the first ruling
cut distinct hyperplanes on the conjugate plane, each meeting it
off the vertex. These hyperplanes span that plane. Fixing the two
original planes first, their span would then contain a general plane
of the conjugate ruling, and hence the whole scroll. This contradicts
nondegeneracy in $\PP^{R-1}$, since the span has dimension at most
$2s-1<R-1$.

Thus the ruling is Frobenius-stable. Its vertex, the intersection
of the ruling planes when nonempty, descends over the perfect
ground field. The unique ruling plane through a rational point
off the vertex is rational. The parameter curve
has bounded degree and hence $O(q)$ rational points. The possible
vertex has dimension at most $s-2$. Each plane, and also the vertex, contains only $O(q)$
of the retained columns by Lemma~\ref{lem:smallspace}. This accounts
for $O(q^2)$ columns, whereas $\gg q^s$ are required. Consequently
$D_X\ge R-s+1$. Exchanging sides gives the same inequality for $D_P$.
Together with~\eqref{eq:linear-rank} this proves the claimed bounds.
The last comparison is an equality for $s=4,5$, and $k\ge3$ thereafter.
\end{proof}

\section{The mixed class of the incidence divisor}\label{src:DIVISORS}

A family of incidence divisors need not belong to one linear system.
Its obstruction to doing so is a map to a dual Albanese variety.
We first show that a general common-neighbour curve detects this obstruction.
We then use the sum of all solutions to produce an independent tuple of
solutions, without imposing any arithmetic condition on that tuple.

We use the terminal model of Theorem~\ref{thm:model} and the proper-cut
conclusions of Theorem~\ref{thm:cuts}.  All counts in this section concern
the retained unlabelled graph $H$.  Its edge count is bounded below by a
positive constant times $q^{2s-1}$, and each of its two common-neighbour
bounds is $B_0$.  No assumption about the fraction of individual incidences
retained in $H$ is needed.  Geometric arguments take place over
$\overline F$, or over an algebraically closed extension containing the
parameters under discussion.  Independence of $j$ columns means that
their tuple is generic in $X^j$ over $\overline F$, and similarly for rows.

\subsection{Rational Albanese maps and descent}\label{src:RIGIDITY}

Let $A=\Alb_{\mathrm{rat}}(X)$ and $B=\Alb_{\mathrm{rat}}(P)$ be the
Albanese varieties for rational maps.  They can be constructed from normal
projective models.  Their use does not require a smooth projective
compactification in positive characteristic.  After choosing base points,
write their maps on suitable smooth opens as
\[
 \alpha_X:X\longrightarrow A,
 \qquad \alpha_P:P\longrightarrow B.
\]
Differences of values of each map generate its target as an abelian
variety.  The product formula for the rational Albanese gives the following
useful form of rigidity.

\begin{lemma}\label{lem:div-sums}
A rational map from a product of integral varieties over an algebraically
closed field to an abelian variety is a sum of rational maps from the
factors and a constant.  For identical factors, invariance under a
transitive permutation group on the factors implies that all normalised
summands are equal.
\end{lemma}
\begin{proof}
Take normal projective models and their pointed rational Albanese maps.
The rational Albanese of the product is the product of the rational
Albanese varieties, with the product of these maps.  This is the product
formula recalled in \cite[\S3.1 and proof of Theorem 5.1]{BGS}.
A homomorphism out of a product of abelian varieties is the sum of its
restrictions to the factors, giving the first assertion.  Normalise each
summand to vanish at the chosen common base point.  Restriction to the
coordinate axes makes the normalised summands unique.  Permutation
invariance identifies summands in the same orbit, which proves the second
assertion.
\end{proof}

Close the reduced incidence as a Weil divisor on the product of normal
projective models.  The product formula for divisor classes
\cite[Remark 5.3]{BGS}, restricted to the smooth opens, gives
\begin{equation}\label{eq:div-poincare}
 \mathcal O(I)
 \simeq (\mathcal L_P\boxtimes\mathcal L_X)\otimes
              (m_P,\alpha_X)^*\mathcal P_A,
 \qquad m_P=\psi\alpha_P,
 \qquad \psi:B\longrightarrow A^\vee.
\end{equation}
Here $\mathcal L_P,\mathcal L_X$ are line bundles on the two opens,
and $\mathcal P_A$ is the normalised Poincar\'e bundle on $A^\vee\times A$.
The other mixed class map is $m_X=\psi^\vee\alpha_X:X\to B^\vee$.
Thus the mixed part vanishes in one orientation exactly when it vanishes
in the other.  Put $M=\psi(B)$, an abelian subvariety of $A^\vee$ generated
by the differences of values of $m_P$.

The pointed data may be taken over $F$.  Indeed each nonempty smooth
geometrically integral open has an $F$-point by the finite-field point
estimate and transfer.  The universal property gives unique pointed
identifications between every Galois conjugate of its rational Albanese
and itself.  Uniqueness gives the cocycle condition.  All varieties,
maps and identifications are defined over a finite extension of $F$.
Descent is effective because the varieties are projective.  Explicitly,
a tensor product of the conjugates of an ample bundle gives an invariant
ample bundle to which projective descent applies.  The group law and
universal map descend with the variety.  The mixed homomorphism is unique
in the pointed divisor-class formula, so it descends as well.

\subsection{Descending product equations}\label{src:RIGIDITY-4}

The next argument is needed even on affine opens, where geometric
triviality alone should not be used as a substitute for descent.

\begin{lemma}\label{lem:div-descent}
Let $Y,Z$ be smooth geometrically integral $F$-varieties with rational
points $y_0,z_0$.  If a line bundle $\mathcal N$ on $Y\times Z$ is an
exterior product after extension to $\overline F$, it is an exterior
product over $F$.
Consequently, if the mixed part of the reduced incidence divisor is
zero, its equation on a product of dense affine $F$-opens is a regular
function of the form
\begin{equation}\label{eq:div-product-equation}
                   \sum_{i=1}^{R}a_i(p)b_i(x),
\end{equation}
whose divisor has multiplicity one along the incidence.
\end{lemma}
\begin{proof}
Divide $\mathcal N$ by the pullbacks of its restrictions to the two axes,
correcting once by its fibre at $(y_0,z_0)$.  The resulting bundle is
geometrically trivial and has compatible specified trivialisations on
both axes over $F$.  Choose a nowhere vanishing section after extension
to $\overline F$.  In the axis trivialisations let its restrictions be
units $u(y),v(z)$, with common value $c$ at the base point.  Multiplication
by $c/(u(y)v(z))$ makes the section equal to one along both axes.
Every unit on a product is a product of units from the factors
\cite[Theorem 1.1]{ConradUnits}.  Hence a unit equal to one on both axes
is identically one, and the normalised section is unique.  Its Galois
conjugates have the same normalisation.  It therefore descends to $F$,
proving the first assertion.

When $M=0$, equation~\eqref{eq:div-poincare} supplies the required
geometric exterior product.  Trivialise the two descended factors on
dense affine opens.  The canonical section of the reduced divisor then
becomes a regular function.  The coordinate ring of the affine product
is the tensor product of the two coordinate rings, so the function has
the finite expression~\eqref{eq:div-product-equation}.  Trivialisation
preserves its divisor and all multiplicities.
\end{proof}

In particular, Theorem~\ref{thm:linear} applies when $M=0$.  It supplies
independent $s$-tuples in both orientations and gives both degree bounds
$D_P,D_X\ge 2s-2$, including $s=4$.

\subsection{Restriction to a common-neighbour curve}\label{src:DIVISORS-2}

Let $C$ be the smooth open of the common column curve of $s-1$ general
rows, and let $\overline C$ be its smooth projective completion over the
algebraic closure of the parameter field.  Theorem~\ref{thm:cuts} gives
geometric integrality.  It also gives the following dominance property
that will be used repeatedly.  Two general points of $C$, when the
cutting rows vary as well, form a generic point of $X^2$ over $\overline F$.
Let $h:\overline C\to A$ extend $\alpha_X|_C$, and let
$u:\Jac(\overline C)\to A$ be the induced homomorphism.

\begin{lemma}\label{lem:div-detection}
If the pullback of $M$ to $\Pic^0(\overline C)$ is zero, then $M=0$.
\end{lemma}
\begin{proof}
The pullback on degree-zero classes is $u^\vee$, after identifying the
dual of the Jacobian with the Jacobian by its canonical principal
polarisation, up to sign \cite[\S6]{MilneJV}.  Dualising the vanishing
of $u^\vee|_M$ gives $\beta u=0$, where
$\beta:A\to M^\vee$ is dual to the inclusion $M\hookrightarrow A^\vee$.
Thus $\beta h$ is constant.  Since $\beta$ is defined over $\overline F$,
the dominance property of pairs on $C$ makes $\beta\alpha_X$ constant on
$X$.  Differences of Albanese images generate $A$, so $\beta=0$ and
therefore $M=0$.
\end{proof}

For a further general row $p$, let $E_p$ be its intersection divisor on
$C$.  It consists of $D_X$ distinct points.  On the complete curve,
\begin{equation}\label{eq:div-difference}
 [E_p-E_{p'}]=h^*\bigl(m_P(p)-m_P(p')\bigr).
\end{equation}
Here is why completing the curve creates no extra varying term.
Extend $\mathcal L_X|_C$ to $\overline C$ and extend the Poincar\'e factor using
$h$.  At each of the finitely many boundary points the rational incidence
section has an order which is constant for general $p$.  This follows
by computing the order at the generic point of the parameter space and
then requiring its leading coefficient to be nonzero.  The boundary
divisor therefore cancels when two general parameters are subtracted.
The interior divisor is precisely $E_p$.  A missing pair in the closure
of incidence has dimension at most $2s-2$.  Adding the other $s-1$ rows
gives a locus of dimension at most
\[
                 2s-2+(s-1)^2=s^2-1,
\]
which cannot lie over a general row tuple in $P^s$.  The same fibre
dimension argument excludes the finite exceptional points removed from
the smooth curve.  Finally, the finite solution cover is \'etale on its
good open, so these zeros have multiplicity one.  These observations
prove~\eqref{eq:div-difference}.

We record a stronger genus statement for later use.

\begin{lemma}\label{lem:div-genus}
The common column curve above has genus at least $\dim A$.
The common row curve of $s-1$ general columns has genus at least $\dim B$.
In particular their genera are at least
$\dim\overline{m_P(P)}$ and $\dim\overline{m_X(X)}$, respectively.
\end{lemma}
\begin{proof}
Let $A_C$ be the image of $u$ over the algebraically closed parameter
field $K$.  It descends to an abelian subvariety of $A$ over $\overline F$.
One way to see this is to choose an abelian complement to $A_C$ in
$A_K$.  The resulting isogeny gives, after clearing its denominator, an
endomorphism of $A_K$ whose image is $A_C$.  Homomorphisms between
constant abelian varieties over algebraically closed fields do not
change upon extension of the ground field, by rigidity.  Thus this
endomorphism and its image descend.  These facts hold for inseparable
isogenies as well \cite[\S10 and Corollary 16.4]{MilneAV}.

The quotient map $A\to A/A_C$ is now defined over $\overline F$ and is
constant on $h(\overline C)$.  Dominance of pairs on $C$ makes its
composition with $\alpha_X$ constant on $X$.  Hence $A_C=A$.
The surjection $\Jac(\overline C)\to A$ gives the genus bound.
Since $m_P$ takes values in $A^\vee$, its image dimension is at most
$\dim A$.  Interchanging $P$ and $X$ proves the other assertions.
\end{proof}

\subsection{The trace of the solutions}\label{src:DIVISORS-3}

\begin{lemma}\label{lem:trace}
The solutions over a general tuple of $s$ rows contain an independent
$s$-tuple of columns.  The solutions over a general tuple of $s$ columns
contain an independent $s$-tuple of rows.
\end{lemma}
\begin{proof}
The product case follows from Lemma~\ref{lem:div-descent} and
Theorem~\ref{thm:linear}.  Suppose, for a contradiction, that the first
assertion fails. Lemma~\ref{lem:orbits} supplies an
independent $(s-1)$-tuple of solution columns.  The dependence conclusion
of the proper-cut argument implies that every remaining solution is
algebraic over the field $E$ of this tuple.

The sum of the Albanese images of all solutions is invariant under
permutations of the solutions.  Since their cover is separable, this
sum is a rational map on $P^s$.  It is symmetric in the row positions.
Lemma~\ref{lem:div-sums} therefore writes it as
\begin{equation}\label{eq:div-trace}
       \sum_{i=1}^{D_X}\alpha_X(x_i)
             =c+\sum_{j=1}^{s}b(p_j)
\end{equation}
for a rational map $b:P\dashrightarrow A$.  The left side is algebraic
over $E$.  Over the independent columns, the rows range independently
on their geometrically integral common row curve.  The resulting
function-field extension of $E$ is regular, so $E$ is relatively
algebraically closed in it.  The trace, already rational over that
extension, belongs to $A(E)$.

Fix all but one of the rows in this product of curves and vary the
remaining row.  Equation~\eqref{eq:div-trace} makes $b$ constant on the
common row curve.  In particular $b(p_1)=b(p_2)$ in the full family.
The row tuple is generic in $P^s$, so $b$ is constant on $P$.
The total trace in~\eqref{eq:div-trace} is consequently constant.

Return to the common column curve of the preceding subsection.
Put $J=\Jac(\overline C)$, and let $\lambda:J\to J^\vee$ be the
canonical principal polarisation.  Pushing
\eqref{eq:div-difference} forward by $u$ and using the constant trace
gives
\begin{equation}\label{eq:div-positive}
                     u\lambda^{-1}u^\vee(M)=0.
\end{equation}
The possible sign in the Jacobian identification does not affect this
vanishing.  To justify its consequence without a separability
assumption, factor $u=i u_0$, where $u_0:J\to A_C$ is surjective and
$i:A_C\hookrightarrow A$ is the inclusion of its image.  The map
\[
                  u_0\lambda^{-1}u_0^\vee:A_C^\vee\to A_C
\]
is an isogeny.  Indeed $u_0^\vee$ has finite kernel, and pulling an ample
bundle for the polarisation $\lambda^{-1}$ back along this finite map
onto its image gives an ample bundle on $A_C^\vee$.
Its associated polarisation is the displayed homomorphism
\cite[\S\S8--11]{MilneAV}.
Equation~\eqref{eq:div-positive} places $i^\vee(M)$ inside its finite
kernel.  An image of the reduced connected variety $M$ in a finite group
scheme is a point, necessarily zero.  Thus $u^\vee(M)=0$.
Lemma~\ref{lem:div-detection} gives $M=0$, reducing us to the product
case and the contradiction already noted.

The entire argument applies after exchanging rows and columns.  The
mixed homomorphism is replaced by its dual, and the retained graph has
the same two required common-neighbour bounds.  This proves the second
assertion.
\end{proof}

\section{Sections with a fixed divisor class}\label{src:DIVISORS-4}

Within a fibre of the mixed class map the divisors do belong to one
linear system.  We next show that its entire span survives restriction
to a general common-neighbour curve.  It is essential here to choose the
target open before selecting the fibre.

Fix a smooth affine $F$-open of $X$ on which the opposite incidence
fibres have dimension at most $s-1$, removing the locus where a column
is incident with all of $P$.  Then choose a smooth affine $F$-open of
$P$ on which every row divisor has dimension $s-1$ and every fixed row
can be completed by general other rows to a good star.  Such an open
exists by projecting the good open of $P^s$ to the fixed coordinate.
The conditions include the degree, boundary and smoothness properties
used in~\eqref{eq:div-difference}.  The relevant opens can be defined
over $F$, by using their intrinsic fibre conditions or by intersecting
finitely many Galois conjugates. These restrictions remove
$O(q^{s-1})$ vertices on each side and hence $O(q^{2s-2})$
retained edges. For the rest of this section $P$ and $X$ denote
the two opens. In selecting subfamilies of rows we keep $X$ fixed.

\begin{proposition}\label{prop:div-restriction}
Suppose $M\ne0$.  Let $S\subset P_{\overline F}$ be an integral
subfamily on which $m_P$ is constant.  Identify its row sections, on a
dense open of $S$, as sections of one line bundle $L_0$ on the fixed
$X_{\overline F}$, and let $V$ be their span.  Restriction to the common
column curve of $s-1$ general rows gives an injection
\begin{equation}\label{eq:div-injection}
          V_K\hookrightarrow H^0(\overline C,\Lambda),
                    \qquad \deg\Lambda=D_X,
\end{equation}
where $K$ is an algebraically closed extension containing the curve
parameters.  In particular $\dim V\le D_X$.
The analogous assertion for a constant $m_X$ subfamily uses a common
row curve and degree $D_P$.
\end{proposition}
\begin{proof}
The identification follows from~\eqref{eq:div-poincare} after
trivialising the factor on an affine open of $S$.  Sections on this
affine product are finite sums of functions on $S$ times sections of
$L_0$ on $X$.  Hence $V$ is finite dimensional.  A dense open of $S$
already spans $V$, since a linear relation vanishing there vanishes
identically on $S$.

First construct the target of~\eqref{eq:div-injection} without assuming
injectivity.  Extend $L_0|_C$ to $\overline C$.  At a boundary point take
the minimum of the orders of the nonzero restrictions from a basis of
$V$, allowing negative orders.  A general row section from $S$ attains
all these minima.  Otherwise one of the leading-coefficient functionals
would vanish on the entire family and thus on its span.  For a general
curve and a general point of $S$ the interior zero divisor has degree
$D_X$, by the choice of opens.  Subtracting the divisor of the minimum
boundary orders therefore gives a line bundle $\Lambda$ of degree
$D_X$ and a linear restriction map into its global sections.  This
boundary normalisation can differ from the one for the whole family
$P$.  It changes no ratio of sections on $C$.

Suppose restriction first fails to be injective at the $j$th general
cut, with $1\le j\le s-1$.  Let $Z$ be the common zero locus of the
first $j-1$ general rows, with $Z=X$ when $j=1$.
Over the field of these parameters and the next general row $p$, choose
a section $\sigma$ from $V$ which is nonzero on $Z$ and vanishes on its
cut by $p$.  Complete $Z$ to a curve using $s-j$ additional general
rows, chosen independently of $p$ and the coefficients of $\sigma$.
The resulting curve $C$ is not contained in the zeros of $\sigma$.
Indeed these curves sweep out $Z$.  For a point in $Z$, each additional
row varies in a fibre of dimension $s-1$.  Incidence over a proper
closed subset of $Z$ consequently has smaller dimension than the full
incidence, and cannot contain the generic point of its general curve.
The integral proper-cut statements identify this full incidence with
the component dominating the new row parameters.

On this curve, the restriction of $\sigma$ is nonzero and vanishes at
every point of $E_p$.  These are $D_X$ distinct points.  The target line
bundle just constructed has degree $D_X$, so its zero divisor is
exactly $E_p$.  The row $p$ is still generic over the parameters of $C$,
while $\Lambda$ depends only on $C$ and $V$.  Thus $[E_p]=[\Lambda]$
for general $p$.  Subtracting two such identities and applying
\eqref{eq:div-difference} gives $h^*(M)=0$.  This contradicts
Lemma~\ref{lem:div-detection} and proves injectivity through all cuts.

The curve has positive genus, since otherwise its degree-zero Picard
variety is zero and Lemma~\ref{lem:div-detection} again gives $M=0$.
A positive-degree line bundle of degree $D_X$ on a positive-genus curve
has at most $D_X$ sections.  To see this, subtract $D_X-1$ points.
If there were still two independent sections in degree one, their ratio
would give a degree-one map to the projective line, contradicting positive
genus.  Adding the points back gives the asserted bound.
Interchanging the two spaces proves the final assertion.
\end{proof}

\subsection{A large fibre defined over the ground field}\label{src:DIVISORS-5}

The next formulation retains more information than the special case
$D_X=s$.  It will also be used for the later degree estimates.

\begin{lemma}\label{lem:div-class-fibre}
Suppose $M\ne0$, set $\tau=\dim\overline{m_P(P)}$ and $d=s-\tau$,
and assume $d\ge2$.  There is a geometrically integral $F$-subfamily
$S$ of dimension $d$ in a fibre of $m_P$ carrying $\gg q^d$ rows of
retained degree $\gg q^{s-1}$.  On a dense affine open of $S$, its
sections belong to a single line bundle on the previously fixed $X$,
and their span $V$ is defined over $F$.  It satisfies
\begin{equation}\label{eq:div-span-bound}
                         \dim_F V\ge s+d-1.
\end{equation}
All these assertions hold with rows and columns interchanged.
\end{lemma}
\begin{proof}
Count only rows in the affine open fixed before
Proposition~\ref{prop:div-restriction}, whose complement costs
$O(q^{2s-2})$ edges. Restrict the image of $m_P$ to the dense open of exact fibre dimension
$d$, before making any fibre selection.  The removed row locus has
dimension at most $s-1$ and costs only $O(q^{2s-2})$ edges, by the full
degree bound.  The retained edge count and the full upper degree bound
then give $\gg q^s$ rows with retained degree $\gg q^{s-1}$.
The class map has $O(q^\tau)$ possible rational values.  A fibre
therefore contains $\gg q^d$ such rows.  Choose these values in the
finite fields and pass to their ultraproduct, an $F$-point of the image.

The reduced geometric fibre has finitely many components of dimension
at most $d$, with uniform complexity.  One contains $\gg q^d$ selected
rational points, so it has dimension $d$.  If a Galois conjugate were a
different component, all of its selected $F$-points would lie in the
intersection of the two components.  That intersection has dimension
at most $d-1$ and only $O(q^{d-1})$ points, a contradiction.  The
component therefore descends to a geometrically integral $F$-variety
$S$.  Every fixed proper closed subset of $S$ has too few points to
remove the order $q^d$ of selected rows.  We may pass to a smooth dense
affine open of $S$, which has an $F$-point.

The restriction of the incidence bundle to $S\times X$ is geometrically
an exterior product.  Apply Lemma~\ref{lem:div-descent}, using an
$F$-point of $S$ and the fixed $F$-point of $X$.  Trivialise only the
factor on $S$.  This gives sections of a single $F$-line bundle on
$X$, without shrinking $X$ after selecting the fibre.  Their finite
span is an $F$-space $V$.  The identification agrees geometrically with
that in Proposition~\ref{prop:div-restriction} up to a fixed change on
$X$ and nonzero scalar changes on the rows.  This follows by applying
the product-units theorem to the ratio of the two identifications.
It preserves the dimension of the span and its restriction properties.

Write $R=\dim_F V$.  Each selected row is represented by a nonzero
vector of $V$.  Evaluation at a column gives a linear form, up to a
nonzero scalar, and may give the zero form.  Its zero relation contains
all retained incidences.  The full zero set of each selected row has
$O(q^{s-1})$ columns because its row divisor has dimension $s-1$ on the
fixed target.  Lemma~\ref{lem:smallspace}, applied with multiplicities
of row vertices retained, says that a rational vector subspace of
$V$ of dimension at most $s$ contains only $O(q)$ selected vectors.
Thus $R>s$.  A uniformly chosen $s$-dimensional subspace of an
$R$-dimensional vector space over $\F_q$ contains any fixed nonzero
vector with probability
\[
                         \frac{q^s-1}{q^R-1}.
\]
Averaging its number of selected vectors yields
\[
                      q^d\frac{q^s-1}{q^R-1}=O(q).
\]
Comparison of the integer exponents gives $R\ge s+d-1$.
The construction and the count are unchanged in the opposite orientation.
\end{proof}

\section{First derivatives along a common curve}\label{src:DERIVATIVES}

A column defining a common row curve has a section that vanishes
identically on that curve.  Its first derivatives in the column direction
are nevertheless sections of one line bundle.  The independent tuples
from Lemma~\ref{lem:trace} show that these derivatives have full rank.
This supplies a degree bound even when the divisor classes vary.

\begin{lemma}\label{lem:div-derivative}
Choose $s-1$ general columns $x_1,\ldots,x_{s-1}$, and let $\overline C$
be the smooth projective completion of their common row curve over
$K=\overline{\overline F(x_1,\ldots,x_{s-1})}$.
There is a line bundle $\mathcal L_{x_1}$ of degree $D_P$ on
$\overline C$ and an injection
\begin{equation}\label{eq:div-derivative-map}
 T_{x_1}X_K\hookrightarrow H^0(\overline C,\mathcal L_{x_1}).
\end{equation}
The corresponding statement with rows and columns interchanged has
degree $D_X$.
\end{lemma}
\begin{proof}
Restrict the incidence bundle and section to $C\times X_K$.
Use the Poincar\'e decomposition to extend the bundle to
$\overline C\times X_K$, extending the curve factor and the Albanese
map from $C$ to $\overline C$.  Keep the whole chosen open of $X_K$,
including the original $x_i$.
At each boundary prime $\{z\}\times X_K$, subtract the order of the
rational section by twisting the extended line bundle.  The adjusted
section $\sigma$ is regular everywhere.  It is regular on
$C\times X_K$, and the only remaining possible divisorial poles were
exactly these boundary primes.  Normality of the product removes any
apparent obstruction in codimension at least two.  In particular no
parameter open is discarded to make a boundary leading coefficient
nonzero.

For a general additional column $x$, that leading coefficient is
nonzero at every boundary point.  The zeros of $\sigma_x$ are then
precisely the $D_P$ distinct interior solutions.  The dimension count
used for~\eqref{eq:div-difference} excludes missing incidences and
exceptional curve points.  Degree is locally constant in a family of
line bundles on a complete curve, so the extended bundle
$\mathcal L$ has degree $D_P$ at every parameter, including $x_1$.

The section $\sigma_{x_1}$ vanishes identically on $C$, hence on
$\overline C$.  Its first term in the ideal of the fibre
$\overline C\times\{x_1\}$ modulo the square of that ideal is a section
of
\[
           \mathcal L_{x_1}\otimes_K T_{x_1}^*X_K.
\]
This defines the map in~\eqref{eq:div-derivative-map}.  Changing a local
trivialisation multiplies the derivative by the value of its unit,
because the original section vanishes on the fibre.

Adjoin a further general column $x_s$.  Lemma~\ref{lem:trace} supplies
$s$ common rows $p_1,\ldots,p_s$ whose tuple is generic in $P^s$ over
$\overline F$.  All lie on $C$ after extending scalars.  Evaluate the
derivative sections at these rows.  The resulting functionals are,
up to nonzero factors, the differentials at $x_1$ of the $s$ local
incidence equations associated with the $p_j$.  Their common kernel
is the tangent space to the opposite solution fibre at $x_1$.
The proper-cut and good-star conclusions ensure that these reduced
incidence equations define that fibre scheme-theoretically and that
the fibre is \'etale for a general row tuple.  Its tangent space is
therefore zero, proving injectivity.  This uses a general opposite
star, and does not assert that any intersection involving a repeated
column is isolated.
\end{proof}

\subsection{Degree bounds in both orientations}\label{src:DERIVATIVES-2}

For completeness, the curve inequality needed below works in every
characteristic.  If $L$ is a special line bundle of nonnegative degree
$D$ on a smooth projective curve of genus $g$, with a nonzero section,
then
\begin{equation}\label{eq:div-clifford}
                           h^0(L)\le 1+\frac D2.
\end{equation}
Choose bases of $H^0(L)$ and $H^0(\omega\otimes L^{-1})$ with strictly
increasing orders at a smooth point.  If their dimensions are $a,b$,
products have at least $a+b-1$ distinct orders.  For example, take the
products of the first residual section with all $a$ sections, followed
by the products of the last of those sections with the remaining
$b-1$ residual sections.  These products are independent in
$H^0(\omega)$, so $a+b-1\le g$.  Combining this with Riemann--Roch,
$a-b=D+1-g$, proves~\eqref{eq:div-clifford}.
For a nonspecial line bundle, Riemann--Roch gives $h^0(L)=D+1-g$.

\begin{theorem}\label{thm:derivatives}
If the mixed part of the incidence divisor is nonzero and $s\ge4$, then
\[
                         D_P\ge2s-2,
                    \qquad D_X\ge2s-2.
\]
Together with the product case, these inequalities hold for every
terminal model under consideration.
\end{theorem}
\begin{proof}
We prove the bound on $D_P$.  Set
$\tau=\dim\overline{m_X(X)}$ and $d=s-\tau$.
Let $\overline C$ be the common row curve from
Lemma~\ref{lem:div-derivative}, of genus $g$.
Lemma~\ref{lem:div-genus} gives $g\ge\dim B\ge\tau$.

Suppose first that $\tau\ge s-1$.
Lemma~\ref{lem:div-derivative} supplies a degree-$D_P$ line bundle
with at least $s$ sections.  If it is special,
\eqref{eq:div-clifford} gives $s\le1+D_P/2$.
If it is nonspecial, Riemann--Roch gives
\[
                        s\le D_P+1-g\le D_P+2-s.
\]
Both inequalities imply $D_P\ge2s-2$.

If $d\ge2$, apply Lemma~\ref{lem:div-class-fibre} in the opposite
orientation.  Thus the affine target on $P$ is fixed first, then a
fibre of $m_X$ in $X$ is selected, and that target is not shrunk
thereafter.  Its section span has dimension at least $s+d-1$.
Proposition~\ref{prop:div-restriction} injects the span into a line
bundle $\Lambda$ of degree $D_P$ on the general common row curve.
If $\Lambda$ is special, then
\[
                  s+d-1\le1+D_P/2,
              \qquad D_P\ge2s+2d-4\ge2s-2.
\]
If it is nonspecial, the genus bound gives
\[
                s+d-1\le D_P+1-g\le D_P+1-s+d,
\]
which again gives $D_P\ge2s-2$.

Exchange $P$ and $X$ to obtain the bound on $D_X$.
The mixed homomorphism and its dual vanish together, so the same case
split applies in that orientation.  When both vanish,
Lemma~\ref{lem:div-descent} and Theorem~\ref{thm:linear} give the bounds.
Every step above permits $s=4$, for which both lower bounds are $6$.
\end{proof}

\guidepart{The quadratic range}
\section{How the moving cuts force genus}\label{src:MODULI}

Fix $s-1$ general columns and consider their common row curve.
Moving one column changes just one of the equations defining the
curve. We will measure this change by the degree of a map from
the curve to a projective space. All $s-1$ cuts contribute to
the determinant of the differential equations. How much of this
degree must appear in the genus of the curve?

There is a useful constraint when the row space maps to an abelian
variety. A map from a fixed complete curve to an abelian variety can
move only by translation. The larger the image of the row space,
the fewer parameters we have left to move points on the curve
independently. We exploit this by fixing the images of many points.
In positive characteristic we will precompose the map with Frobenius
to make the degrees large while keeping the source genus constant.

\subsection{The curve before extension of the constants}

Work over $\kappa=\overline F$. Put $r=s-1$, $B=X^r$,
$m=rs$ and $K=\kappa(B)$, and write $x_1,\ldots,x_r$ for the
generic columns. Let $C$ be the regular projective model over $K$
of the common row curve of Theorem~\ref{thm:cuts}.
It is geometrically integral and generically smooth. Write $E$
for the normalisation of $C_{\overline K}$ and set
\[
                  g_0=p_a(C),\qquad g=g(E).
\]
The two genera can differ. In positive characteristic, regularity
over the imperfect field $K$ does not imply smoothness, even
on the original open curve. For example, over $\kappa(t)$
in characteristic two, the projective cubic $y^2=x^3+t$ is regular.
At $x=0$ the maximal ideal is generated by $x$, with residue
field $\kappa(t^{1/2})$. After extending the constants the curve
has a cusp, and its normalisation has genus zero instead of one.
We will make both genus comparisons over $K$, using $E$ when
we need a smooth curve.

For a local equation $f(p,x)=0$ of the incidence consider the maps
\begin{equation}\label{gen:maps}
   \gamma_i:C\longrightarrow \PP(T^*_{x_i}X),\qquad
                   p\longmapsto [d_x f(p,x_i)] .
\end{equation}
Multiplying $f$ by a unit preserves these directions. The maps
are defined on the open curve by smoothness over $P$ and extend
on the regular model by properness~\cite[Tag 0BXZ]{Stacks}.
Let $L_i=\gamma_i^*\mathcal O(1)$. All these bundles have the same
degree $d$ by symmetry of the parameters. Degree is unchanged on
passing to $E$, by extension of scalars and the degree formula
for normalisation. On $E$ the maps are given by the derivative
sections of Lemma~\ref{lem:div-derivative} after removing their
base divisors. In particular they are nondegenerate and
\begin{equation}\label{gen:directiondegree}
                         s-1\le d\le D_P .
\end{equation}

\begin{proposition}\label{gen:motion}
Let $h:P\dashrightarrow A$ be a rational map to an abelian variety
over $\kappa$ and let $a=\dim\overline{h(P)}\ge2$. Then
\begin{equation}\label{gen:lower}
                          (a-1)d\le 2g_0-2 .
\end{equation}
\end{proposition}

Here $a$ is the dimension of the image, even for an inseparable map.
We prepare two facts about the boundary of the incidence model
before proving the proposition.

\subsection{A smooth target along the complete curve}

The following construction only needs $h$ to be nonconstant.
We will use it also when $a=1$. We seek a rational map $h_1$
from $P$ to an abelian variety over $\kappa$ with nonzero
differential. We may take $h_1=h$ if this works. Otherwise, in characteristic $p>0$,
the rational coordinates of $h$ are $p$th powers in $\kappa(P)$
since $\kappa$ is perfect. Taking their $p$th roots gives a map
to the inverse Frobenius twist of the target. Iteration terminates
since a nonconstant coordinate has nonzero order at a prime
divisor on a normal projective model.

By properness $h_1$ induces a morphism on $C$ over $K$.
Its differential along the curve is nonzero. Indeed, at a
general row we can choose $s$ incident columns whose row
conormals form a basis, by generic \'etaleness of the common-row map.
Omitting each column in turn gives $s$ tangent lines spanning
the row tangent space. At least one line survives the differential
of $h_1$. This is an open condition on the irreducible incidence
of a row with $r$ columns. Thus some invariant differential of
the target pairs nontrivially with the generic tangent of $C$.

\begin{lemma}\label{gen:target}
There is a smooth quasi-projective model $P'$ of $P$ over $\kappa$
on which $h,h_1$ are morphisms and to which the generic row
extends as a $\kappa$-morphism $u:C\to P'$.
\end{lemma}

\begin{proof}
Start with a normal projective model carrying both maps, obtained
by taking the normalised closure of their joint graph in a
projective compactification. Keep a common smooth open of this
model and $P$.

On the open curve above this open of $P$, every closed point has
centre of codimension at most one on $P$. Indeed the curve is the
generic fibre over $B$ of the variety of rows with $r$ incident
columns. Such a point has codimension one on this total space,
since its residue field is finite over $K$. Projection to $P$
is smooth, so the codimension of its image point is at most one.
Every further proper birational modification is an isomorphism
near these centres~\cite[Lemma 33.17.3, Tag 0BFP]{Stacks}.

Only finitely many points of $C$ remain. At each, restrict the
discrete valuation of $K(C)$ to $\kappa(P)$. A trivial restriction
has generic centre. For a nontrivial restriction the residue
field has transcendence degree $s-1$ over $\kappa$. In fact the
larger residue field has transcendence degree $m$ and the increase
is at most $\trdeg_{\kappa(P)}K(C)=m+1-s$, by lifting algebraically
independent residues. The opposite inequality follows by adjoining
an element of positive value to lifts of a transcendence basis
of the smaller residue field.

For each nontrivial restriction choose $s-1$ rational functions
on $P$ with algebraically independent residues. Over the normal
projective model constructed above, take the normalised graph
closure of all these functions together, with values in a
product of projective lines. Each of the chosen centres now
has dimension at least $s-1$ by its residues and is not generic.
It is therefore a codimension-one point. Normality and perfection
of $\kappa$ give smoothness there. The generic row map extends
to the whole of $C$ by properness, and all its points land in
the smooth locus $P'$ just constructed.
\end{proof}

\subsection{The determinant of the incidence equations}

For any regular projective geometrically integral curve $C'$ over
$K$, the sheaf of differentials over $\kappa$ is locally free of
rank $m+1$ and
\begin{equation}\label{gen:absolute}
                 \deg\det\Omega^1_{C'/\kappa}=2p_a(C')-2 .
\end{equation}
Indeed the sheaf is coherent since $C'$ is of finite type over
$K$ and $\dim_K\Omega^1_{K/\kappa}=m$. Its stalks are free since
the local rings are regular and essentially of finite type over
the perfect field $\kappa$. Embed $C'$ in $\PP^n_K$. The
immersion is regular. Its conormal sequence over $\kappa$ is
exact also on the left, by generic exactness and local freeness.
The determinant of the middle term differs from that for
$\PP^n_K$ over $K$ only by the constant line $\det\Omega^1_{K/\kappa}$.
Adjunction thus identifies the determinant on $C'$ with its
dualising line up to this constant factor
\cite[Tags 0E9Z and 0C19]{Stacks}. This argument does not
require local freeness of $\Omega^1_{C'/K}$.

Use the target of Lemma~\ref{gen:target}. Write $U_i=T^*_{x_i}X$
and identify their direct sum with $\Omega^1_{K/\kappa}$.
The row and parameter maps give
\begin{equation}\label{gen:cotangent}
 u^*\Omega^1_{P'/\kappa}\oplus
       \bigoplus_i(U_i\otimes_K\mathcal O_C)
                       \longrightarrow \Omega^1_{C/\kappa}.
\end{equation}
This map is generically surjective, with kernel $\mathcal R$
generically spanned by the $r$ differentials of $f(p,x_i)$.
The kernel and image are vector bundles on the regular curve.
Set $\ell=-\deg\mathcal R$ and $\theta=\deg u^*T_{P'}$.
The torsion cokernel has nonnegative degree, so
\begin{equation}\label{gen:det}
                      2g_0-2\ge \ell-\theta .
\end{equation}

Projection of $\mathcal R$ to the parameter summands lands in
$\bigoplus_i L_i^{-1}$, since it does so at the generic point.
It is an isomorphism there. Dualising gives an injection
\begin{equation}\label{gen:lines}
               \bigoplus_i L_i\hookrightarrow \mathcal R^\vee
                 \quad\text{with quotient of degree}\quad
                   \delta=\ell-rd\ge0 .
\end{equation}
Thus the $r$ cuts have supplied $rd$ to the determinant.
The extra term $\delta$ will cancel.

From now on pull the bundles back to $E$, retaining their names.
The injection in~\eqref{gen:lines} remains injective since its
determinant is generically nonzero, and its quotient has length
$\delta$. The inclusion of $\mathcal R$ into the source
of~\eqref{gen:cotangent} was locally split since its quotient
was locally free. The map
\[
                         u^*T_{P'}\longrightarrow\mathcal R^\vee
\]
is generically surjective by independence of the $r$ row
conormals. Its kernel $J$ is a line bundle. At the generic point
this line is the tangent to the common curve. The invariant
differential chosen above gives a nonzero map
$J\to\mathcal O_E$, so $\deg J\le0$.

\subsection{Fixing the images of many points}

\begin{proof}[Proof of Proposition~\ref{gen:motion}]
In view of~\eqref{gen:det} and~\eqref{gen:lines} it suffices to
prove
\begin{equation}\label{gen:targetcost}
                        \theta\le (s-a)d+\delta .
\end{equation}

First suppose the differential of $h$ has generic rank $a$, as
it does in characteristic zero. Use $h_1=h$. The kernel of
$u^*T_{P'}\to (h\circ u)^*T_A$ has rank $s-a$ and degree at
least $\theta$, since its quotient embeds in a trivial bundle.
This kernel injects into $\mathcal R^\vee$ since $J$ maps
nontrivially to the abelian tangent space. Intersect it with
$\bigoplus_i L_i$ in~\eqref{gen:lines}. The intersection has
degree at most $(s-a)d$, by taking its determinant, and the
quotient has length at most $\delta$. This proves~\eqref{gen:targetcost}.

Now work in characteristic $p>0$ without any rank assumption on
$h$. For $n=p^j$ let $F_n:E^{(-j)}\to E$ be the relative Frobenius
of degree $n$ from the inverse twist. Consider the morphism
\[
          \varphi=u\circ F_n:E^{(-j)}\longrightarrow P'_{\overline K}.
\]
The scheme of morphisms with this fixed source has local
dimension at $\varphi$ at least
\begin{equation}\label{gen:homlower}
        \chi(\varphi^*T_{P'})=n\theta+s(1-g)
\end{equation}
by the deformation bound for maps from a projective variety
to a smooth quasi-projective variety
\cite[Theorem~2.6, as corrected on p.~5 of the errata]{Debarre}.
Here the tangent and obstruction spaces are $H^0$ and $H^1$
of $\varphi^*T_{P'}$.
The last equality uses Riemann--Roch and the fact that a twist
has the same genus as the source.

Take $N=nd+1$ distinct general marks $z_1,\ldots,z_N$ on
$E^{(-j)}$, with sum $Z$. Let $W$ be any reduced irreducible
component through $\varphi$ in a finite-type neighbourhood.
We bound the dimension of its image under evaluation at the marks. After composition
with $h$, the maps in this family differ only by translations.
Indeed, write $v_t=h\circ\varphi_t$, with $\varphi_0=\varphi$,
and let $z_1$ be the first mark. The map
\[
              (z,t)\longmapsto
              v_t(z)-v_0(z)-v_t(z_1)+v_0(z_1)
\]
vanishes both at $t=0$ and at $z=z_1$. Rigidity on the product
of the complete curve and the reduced parameter variety
\cite[Chapter~I, Theorem~1.1]{MilneAV} makes it identically zero.

The fibre dimension theorem applied to the whole model
$h:P'\to\overline{h(P)}$ gives a dense open $V$ over which
the fibres have dimension $s-a$. This includes the contribution
of exceptional divisors. Those dominating the image have general
fibre dimension $s-1-a$, and we can avoid the images of the others.
We can take all marks above $V$, since the generic row of $C$
is general on $P$ and $F_n$ is surjective. Thus on an open
neighbourhood of $\varphi$ in $W$ the evaluation image lies in
\[
 \left\{(y_i)\in(h^{-1}V)^N:
      h(y_i)-v_0(z_i)=h(y_1)-v_0(z_1)
                        \text{ for every }i\right\}.
\]
The first coordinate determines the translation, so the
dimension of this set is at most $s+(N-1)(s-a)$.

The fibre through $\varphi$ of evaluation at the marks has
dimension at most its tangent dimension, which satisfies
\[
 h^0\bigl(E^{(-j)},F_n^*u^*T_{P'}(-Z)\bigr)
 \le h^0\bigl(E^{(-j)},F_n^*\mathcal R^\vee(-Z)\bigr)
 \le n\delta .
\]
For the first inequality, $F_n^*J(-Z)$ has negative degree.
For the second, each $F_n^*L_i(-Z)$ has degree $-1$, while
the torsion in~\eqref{gen:lines} pulls back to length $n\delta$
by finite flatness. We have pulled back the bundle maps on $E$.
Differentiating $\varphi$ instead would give zero.

By the fibre dimension inequality, $\dim W$ is at most the
dimension of the closure of its evaluation image plus the local
dimension of the evaluation fibre at $\varphi$. Taking the
maximum over $W$ and using~\eqref{gen:homlower} gives
\[
              n\theta+s(1-g)\le s+nd(s-a)+n\delta .
\]
Divide by $n$ and let $j$ tend to infinity. This proves
\eqref{gen:targetcost} and hence
$2g_0-2\ge rd+\delta-(s-a)d-\delta=(a-1)d$.
\end{proof}

\section{An upper bound for the arithmetic genus}\label{src:CASTELNUOVO}

The degree $d$ also limits the genus from above. We first recall
the curve bound that we need. Then we explain why it applies to
$C$ even if the direction map is purely inseparable. Simply
normalising over $\overline K$ would lose the contribution of
the boundary to $g_0$.

\subsection{The projective image}

For $d\ge1$ and $r\ge2$, define
\begin{equation}\label{gen:pi}
\pi(d,r)=\sum_{j\ge1}\max\{0,d-1-j(r-1)\}
=\max_{j\in\mathbb Z_{\ge0}}
\left\{j(d-1)-\frac{(r-1)j(j+1)}2\right\}.
\end{equation}

\begin{lemma}\label{gen:castelnuovo}
Let $Y\subset\PP^r$ be an integral nondegenerate curve of degree $d$ over an algebraically closed field, where $r\ge2$. Its arithmetic genus is at most $\pi(d,r)$.
\end{lemma}

\begin{proof}
A general hyperplane avoids the finite singular locus and meets the smooth locus transversely. Indeed hyperplanes containing the tangent line at a variable smooth point form an incidence of dimension at most $1+(r-2)=r-1$, smaller than the dual projective space.

Let $K_\vee$ be the function field of the dual space. Both the one-point incidence and the incidence of two distinct ordered points with a hyperplane through them are irreducible. The latter is a projective-space bundle of fibre dimension $r-2$ over the ordered-pair open. Nondegeneracy gives $d\ge r\ge2$, so these incidences dominate the dual space. Thus the coordinate algebra of the generic section is a separable field $L$ of degree $d$ over $K_\vee$. The permutation group of the generic section is therefore doubly transitive, hence primitive, and $L/K_\vee$ has no proper intermediate field.

Divide evaluations of linear forms by one fixed form nonvanishing on the generic section. The resulting space $V\subset L$ has dimension $r$. For a nonzero linear form vanishing on the section, its zero divisor on the normalisation contains that of the cutting form. Both have degree $d$, so they coincide and the ratio of the two forms is constant. Nondegeneracy says that they are proportional, giving exactly the one-dimensional kernel.

For nonzero subspaces $U,W\subset L$, we need the primitive product-space inequality
\begin{equation}\label{gen:product-space}
\dim_{K_\vee}\langle UW\rangle\ge
\min\{[L:K_\vee],\dim_{K_\vee}U+\dim_{K_\vee}W-1\}.
\end{equation}
This is the primitive case of the linear Kneser theorem \cite[Theorems 2 and 3]{BachocSerraZemor}. Here is a direct proof. Suppose the product span is proper. Whenever $c\in L^\times$ satisfies $W\cap c^{-1}U\ne0$ and $U+cW$ strictly contains $U$, replace $(U,W)$ by
\[
(U+cW,\ W\cap c^{-1}U).
\]
The dimension sum is unchanged and the new products lie in the old product span. The first space stays proper, since multiplication by a nonzero element of the second embeds it in that proper span. The process terminates. Fix $0\ne w_0\in W$ at termination. For $0\ne u\in U$, the choice $c=u/w_0$ has nonzero intersection, so $cW\subset U$. Hence $U(W/w_0)\subset U$. The stabiliser $\{b\in L:bU\subset U\}$ is a field, since every nonzero such scalar acts bijectively on $U$ and its inverse also stabilises $U$. It is proper because $U$ is nonzero and proper, so it equals $K_\vee$. Thus the final $W$ has dimension one. The final $U$ has dimension equal to the original dimension sum minus one and embeds in the original product span. This proves \eqref{gen:product-space}.

It follows inductively that $\dim_{K_\vee}\langle V^j\rangle\ge\min\{d,j(r-1)+1\}$. Extend the homogeneous coordinate ring of $Y$ to $K_\vee$. Its Hilbert function $H_Y$ is unchanged and the ring is still a domain, so multiplication by the cutting form is injective. The degree-$j$ part of the quotient by that form maps onto the evaluation space. Therefore
\[
H_Y(j)-H_Y(j-1)\ge\min\{d,j(r-1)+1\}.
\]
For large $m$ the Hilbert polynomial gives
$H_Y(m)=md+1-p_a(Y)$. Summing from $1$ to $m$ and using
$H_Y(0)=1$ gives the claimed bound.
\end{proof}

\subsection{Passing back through Frobenius}

\begin{lemma}\label{gen:radicial}
Let $K$ be finitely generated over the algebraically closed
field $\kappa$, and let $C$ be a regular projective geometrically
integral curve over $K$ of arithmetic genus $g_0$. Suppose
there is a $K$-morphism from $C$ to an abelian variety over $K$
with nonzero generic differential over $K$.
Let $\psi:C\to\PP^j_K$, $j\ge2$, be nondegenerate
and generically one-to-one on geometric points, with
$\deg\psi^*\mathcal O(1)=D$. Then $g_0\le\pi(D,j)$.
\end{lemma}

\begin{proof}
The map to the integral image $Y$ is finite and induces a purely
inseparable extension of function fields, of degree $b$ say.
The image is geometrically integral since the source is, and
$\deg Y=D/b$. Write $\widetilde Y$ for the normalisation over $K$.
By the inclusion of the structure sheaf of $Y$ into the direct
image of $\mathcal O_{\widetilde Y}$ with finite-length quotient,
\[
                  p_a(\widetilde Y)\le p_a(Y)\le\pi(D/b,j).
\]
The second inequality applies Lemma~\ref{gen:castelnuovo} after
extending scalars, which preserves the Hilbert polynomial.
This proves the lemma if $b=1$.

Write $b=p^e$ in characteristic $p>0$ and let $M_0=K(C)$.
Let $C_i$ be the regular projective model of $M_i=K M_0^{p^i}$.
We have $[M_0:M_i]=p^i$. Indeed for a separating variable $t$,
the finite separable extension $M_0/K(t)$ has the same degree
as $M_i/K(t^{p^i})$, by taking powers and then extending the
constants from $K^{p^i}$ to $K$ purely inseparably. Since the
degree-$b$ purely inseparable extension $M_0/K(Y)$ has
$M_0^b\subset K(Y)$, we get $M_e=K(Y)$ and $C_e=\widetilde Y$.
Also $C_i$ is the normalisation of the Frobenius twist $C^{(p^i)}$.
Its field is identified by $z\otimes c\mapsto z^{p^i}c$, using
geometric integrality. Twisting the abelian map and composing with
this normalisation gives an abelian map on each $C_i$ with nonzero
generic differential over $K$. This follows by flat base change
on the generic smooth open.

Consider one step $f:C_i\to C_{i+1}$. We spell out the
height-one differential sequence on our regular models over
$K$. For the sequence on smooth varieties over a perfect field,
cf.\ \cite[Section~I, Proposition~1.1(iii), p.~104]{Ekedahl}. The sheaf $L=\Omega^1_{C_i/C_{i+1}}$ is invertible and
there is an exact sequence
\begin{equation}\label{gen:heightone}
 0\longrightarrow L^{\otimes p}\longrightarrow
 f^*\Omega^1_{C_{i+1}/\kappa}\longrightarrow
 \Omega^1_{C_i/\kappa}\longrightarrow L\longrightarrow0 .
\end{equation}
In fact, at a closed point the extension of discrete valuation
rings $R\subset S$ is finite free of rank $p$ and
$S=R[z]$ with $z^p=c\in R$. Indeed a purely inseparable
extension has a unique extension of the valuation. There is
only one point above the
given point and the ramification index times the residue degree
is $p$. If the ramification index is $p$, take a uniformiser
of $S$ for $z$. Otherwise take a lift of a residue generator.
In both cases $1,z,\ldots,z^{p-1}$ give a basis modulo the
maximal ideal of $R$, hence also over $R$. Normality gives
$z^p\in R$. The generator and the basis extend over an open
neighbourhood of the point on $C_{i+1}$ by finiteness.

In this presentation $L$ has basis $dz$ and the relation in the
absolute differentials is $dc=0$. The element $dc$ in
$S\otimes_R\Omega^1_{R/\kappa}$ is nonzero since $c$ is not a
$p$th power in the fraction field of $R$ and $\kappa$ is perfect.
The injection in~\eqref{gen:heightone} sends $(dz)^{\otimes p}$
to $dc$. If $w=P(z)$ is another generator, $dw=P'(z)\,dz$ in $L$.
Writing $P(Z)=\sum_j c_jZ^j$ gives $w^p=\sum_j c_j^p c^j$ in $R$,
so the differential of $w^p$ in the pulled-back middle term is
$P'(z)^p\,dc$. This verifies the transition rule and proves
\eqref{gen:heightone}.

The relative differentials over $K$ map generically isomorphically
to $L$, since all elements of $M_{i+1}$ are killed by
$K$-derivations of $M_i$. An invariant one-form on the twisted
abelian target therefore gives a nonzero global section of $L$.
This is where we use the abelian map to ensure $\deg L\ge0$. Taking degrees in~\eqref{gen:heightone} and using
\eqref{gen:absolute} gives
\[
  2p_a(C_i)-2
       =p\bigl(2p_a(C_{i+1})-2\bigr)-(p-1)\deg L .
\]
Iteration gives $2g_0-2\le b(2\pi(D/b,j)-2)$.
Comparing the summands in~\eqref{gen:pi} gives
$\pi(D,j)\ge b\pi(D/b,j)$. This proves the lemma.
\end{proof}

\subsection{The directions on the common curve}

\begin{proposition}\label{gen:directions}
For a general column $x$, let $\mu$ be the dimension of the
image of
\[
 \gamma_x:I^x\longrightarrow\PP(T_x^*X),\qquad
                   p\longmapsto[d_x f(p,x)] .
\]
Then $\mu\ge1$. Suppose $h$ and $a$ are as in
Proposition~\ref{gen:motion}. If $\mu\ge2$, then
\begin{equation}\label{gen:quadratic}
              g_0\le\pi(d,s-1),\qquad
              D_P\ge d\ge a(s-2)+2 .
\end{equation}
\end{proposition}

\begin{proof}
Take $x=x_1$ in~\eqref{gen:maps}. The restriction to the common
curve is nondegenerate, so $\mu\ge1$.

Suppose $\mu\ge2$. The cutting columns and one general common row $p$ vary in dimension $s(s-1)+1$, and $(p,x)$ is general on incidence. If a distinct $p'$ on the curve has the same direction, choose $x$, then $p$, then $p'$ in the direction fibre, then the remaining columns through both rows. Separation gives $\dim(I_p\cap I_{p'})\le s-2$. These data have dimension at most
\[
s+(s-1)+(s-1-\mu)+(s-2)^2=s(s-1)+2-\mu<s(s-1)+1.
\]
The direction-fibre bound applies to the entire fibre over a general value. Thus $\gamma_1$ is generically one-to-one on geometric points. The finite boundary cannot affect this assertion.

Apply Lemma~\ref{gen:radicial} to $\gamma_1$ with the abelian
map $h_1$ from Section~\ref{src:MODULI}. Together with
Proposition~\ref{gen:motion} this gives
\[
                 (a-1)d+2\le 2g_0\le 2\pi(d,s-1).
\]
Put $d_0=a(s-2)+1$. The function
$2\pi(D,s-1)-(a-1)D-2$ is convex in $D$ by~\eqref{gen:pi}.
It is negative at $D=1$ and at $D=d_0$, since
$2\pi(d_0,s-1)=(s-2)a(a-1)$. Hence $d>d_0$, as claimed.
\end{proof}

\section{Contact fibres and local intersection length}\label{src:CONTACT}

When the normal directions form a curve, many rows have the same normal at a column. Those rows produce an isolated intersection with large local length. This estimates the solution degree in the opposite orientation.

\begin{proposition}\label{gen:contact}
If the direction image in Proposition~\ref{gen:directions} has dimension one, then
\[
D_X\ge2^{\lfloor s/2\rfloor}.
\]
\end{proposition}

\begin{proof}
The image of $(p,x)\mapsto(x,\gamma_x(p))$ has dimension $s+1$, and its general geometric fibres have components $L$ of dimension $s-2$. To parametrise their reduced projective closures by Hilbert points, take a finite extension of the function field of the image over which one geometric component is defined. Descend its equations, shrink the base and take its conjugates. This gives a bounded-degree family exhausting the geometric components, with geometrically integral fibres. The dominating parameter space of triples $(x,\gamma,L)$ is irreducible of dimension $s+1$, since the generic geometric components are conjugate and the original incidence is integral.

We claim that remembering only $L$ is generically finite. First restrict to the open where the direction image at every column has dimension one and the component construction applies. Its complement costs $O(q^{2s-2})$ retained edges. The full divisor degree bounds then give $\gg q^s$ columns with $\gg q^{s-1}$ retained incident rows. At each such column there are $O(q)$ rational directions, each with boundedly many geometric components. Assign every retained row to one component. The component itself need not be rational.

Discard cells with fewer than a sufficiently small fixed multiple of $q^{s-2}$ rows. They contain at most half the rows. Counting ordered $s$-tuples of distinct rows in the remaining cells gives
\[
\gg q^{s(s-2)+1}
\]
tuples at each column. Indeed, on a remaining cell of occupancy $n$, the number is bounded below by a constant times $n(q^{s-2})^{s-1}$, and the sum of occupancies is $\gg q^{s-1}$. Each tuple is used by at most $B_0$ columns. We obtain $\gg q^{s^2-s+1}$ distinct rational tuples in $P^s$. If the family of distinct $L$ had dimension $f<s+1$, these tuples would lie in a bounded-complexity set of dimension at most
\[
f+s(s-2)<s^2-s+1,
\]
contradicting the uniform point bound. The upper bound applies also to containing varieties defined over a coefficient extension. Thus the claim holds.

We now bound the local dimension of the common base. The incidence $I$ is only locally closed, so write $\Delta$ for its reduced closure in $P\times X$. For a general triple $(x,\gamma,L)$ choose a dense open $L^\circ$ of $L$ consisting of actual rows of this contact component through $x$. Set
\[
 B(L)=\{y\in X:L^\circ\times\{y\}\subset\Delta\}
     =\bigcap_{p\in L^\circ}\Delta_p.
\]
This set is closed, and shrinking $L^\circ$ does not change it. The condition is constructible in families by projecting the complement of $\Delta$ in the corresponding product. Let $h$ be its local dimension at $x$ and choose a component $Z$ through $x$ of dimension $h$. At the generic triple this requires only a finite extension of parameters.

Suppose $h>0$. The open incidence in $L^\circ\times Z$ contains $L^\circ\times\{x\}$ and is therefore dense. For two distinct general points $y,z$ of $Z$, a dense open of $L^\circ$ lies in $I^y\cap I^z$. The two neighbourhood closures are distinct integral divisors, so their intersection has dimension at most $s-2=\dim L$. Hence $L$ is the projective closure of an irreducible component of $I^y\cap I^z$. The pair $(y,z)$ thus determines $L$, then the triple and $Z$, up to finite choice. Counting the parameters of the triple and the two free points gives
\[
s+1+2h\le2s,
\qquad h\le\left\lfloor\frac{s-1}{2}\right\rfloor.
\]
The latter bound also holds if $h=0$.

At each $(p,x)\in I$ the local equations of $\Delta$ and $I$ agree. Choose $s-h$ rows from $L^\circ$ whose equations cut the local dimension at $x$ down to $h$. At every intermediate stage, each component of dimension greater than $h$ fails to lie in the full base. The parameters containing that component form a proper closed condition on a parameter open. Irreducibility allows simultaneous avoidance of the finitely many such conditions. Every step cuts all components of maximum dimension properly, and one equation decreases dimension by at most one. This proves the asserted choice. Next use $h$ further rows from $I^x$ to isolate $x$. All incident normals span $T_x^*X$ by Lemma~\ref{lem:div-derivative}, so their full base germ is zero-dimensional. The same cutting argument applies. All rows can be chosen distinct.

These $s$ equations in the completed regular local ring at $x$ have linear rank $u\le h+1$. The first $s-h$ normals span a single line, and each later row adds at most one dimension. Eliminate $u$ regular parameters. In the remaining power-series ring $R$ of dimension $v=s-u$, the ideal $J$ is generated by $v$ elements of order at least two and is primary to the maximal ideal. For every positive integer $n$,
\[
\binom{2n+v-1}{v}\le\operatorname{length}(R/J^n)
\le\binom{n+v-1}{v}\operatorname{length}(R/J).
\]
The left inequality uses $J^n\subseteq\mathfrak m^{2n}$. For the right one, $J^i/J^{i+1}$ is generated over $R/J$ by the degree-$i$ monomials in $v$ generators. Sum their numbers for $0\le i<n$. Dividing by $n^v$ and taking limits gives
\[
\operatorname{length}(R/J)\ge2^v\ge2^{s-h-1}.
\]

To compare this local length with $D_X$, consider
\[
\mathcal J_s=\underbrace{I\times_X\cdots\times_X I}_{s\text{ factors}}.
\]
It is smooth and irreducible of dimension $s^2$, since $I\to X$ is smooth with geometrically integral fibres. Its projection to $P^s$ has generic degree $D_X$. At the isolated point constructed above, source and target are regular of the same dimension and the local fibre is zero-dimensional. Miracle flatness applies \cite[Tag 00R4]{Stacks}. Shrink to an affine flat neighbourhood of this point and base change to the completion of the regular local ring of the base at the chosen tuple. Henselian decomposition splits off a finite local factor for the isolated point \cite[Tag 04GJ]{Stacks}. It is flat, hence free, with rank equal to its special fibre length. Its generic fibre is part of the generic fibre of $\mathcal J_s$ after extending to the fraction field of the completed base. Its rank is therefore at most $D_X$. No properness or global finiteness over the exceptional tuple is required. We conclude that
\[
D_X\ge2^{s-h-1}\ge2^{\lfloor s/2\rfloor}.
\]
\end{proof}

\section{The genus bound from a large class fibre}\label{src:RANK}

A large fibre of the class map gives a larger section space than the derivatives alone. Lemma~\ref{lem:rank-weighted} supplies the requisite rank estimate, including reducible hyperplane sections and projections that identify labels. We verify its hypotheses for one fixed class before choosing the next common curve.

\begin{proposition}\label{gen:fixed-class}
Assume that the mixed part is nonzero and set
\[
c=s-\dim\overline{m_X(X)},\qquad k=\lfloor s/2\rfloor,
\qquad e=s-2k.
\]
If $c\ge2$, a fixed-class section space has dimension $R\ge kc+e+1$. Restriction to the smooth completion $E$ is injective on sections. The induced map on $C$ is nondegenerate and generically one-to-one on geometric points. Consequently
\begin{equation}\label{gen:fixed-bounds}
D_P\ge s+(k-1)c+e,
\qquad g_0\le\pi(D_P,kc+e).
\end{equation}
The same assertions hold with $P$ and $X$ exchanged.
\end{proposition}

\begin{proof}
Fix the affine open of $P$ on which sections are represented before choosing a class fibre, as in Proposition~\ref{prop:div-restriction}. Impose all required column-parameter opens next. Restrict the class map to the open of its image where fibres have dimension $c$. This discards $O(q^{s-1})$ columns and $O(q^{2s-2})$ incident edges. There are $O(q^{s-c})$ class values. Averaging high-degree columns over these values selects a fibre containing $\gg q^c$ columns, each of retained degree $\gg q^{s-1}$. Lemma~\ref{lem:div-class-fibre} gives a geometrically integral subfamily over the ground field carrying the same order of columns. Its dimension is exactly $c$, since the fibre has dimension $c$ and a smaller-dimensional subvariety has too few points.

Identify its sections in one line bundle on the fixed open of $P$. The ground-field splitting of Lemma~\ref{lem:div-class-fibre} makes their span an $F$-vector space of dimension $R$. Each column gives a projective vector and each row a linear form, possibly zero. The form is evaluation in the one-dimensional fibre, well defined up to a nonzero scalar after choosing a local trivialisation. The full zero set of a column section contains $O(q^{s-1})$ rows, including every retained neighbour.

Columns representing one projective point have bounded multiplicity. All their retained neighbourhoods lie in one set of $O(q^{s-1})$ rows, and each neighbourhood contains $\gg q^{s(s-1)}$ distinct $s$-subsets. Every such subset is used by at most $B_0$ columns. Counting gives a constant bound on the multiplicity. Keep one column per projective point and call the set $U$. Each retained column still has its own $\gg q^{s-1}$ neighbours, and $|U|\gg q^c$. The closure of the parametrised image is a geometrically integral $c$-fold $Y\subset\PP^{R-1}$ spanning this space. Its dimension cannot be smaller, by the point bound. The row forms number $O(q^s)$, each column has $O(q^{s-1})$ annihilating forms counted with row multiplicity, and every $s$ distinct columns have at most $B_0$ retained common rows. All hypotheses of Lemma~\ref{lem:rank-weighted} hold. It follows that $R\ge kc+e+1$, and that the evaluation map has $\gg q^s$ distinct nonzero projective row forms, each arising from rows with $\gg q^{c-1}$ retained neighbours in $U$.

\paragraph{The degree estimate.}\label{src:RANK-4}
Proposition~\ref{prop:div-restriction}, with the orientations exchanged, injects this span into the sections of a degree-$D_P$ line bundle on the general complete row curve. Lemma~\ref{lem:div-genus} gives $g\ge s-c$. If the bundle is nonspecial, Riemann--Roch yields
\[
D_P\ge R-1+g\ge kc+e+s-c.
\]
If it is special, Clifford's inequality gives $D_P\ge2R-2\ge2kc+2e$. The difference from the previous lower bound is $(k+1)c-2k\ge2$. This proves the first inequality in \eqref{gen:fixed-bounds}.

\paragraph{The genus estimate.}\label{src:RANK-5}
Consider the rational evaluation map to the dual projective space
\[
\phi:P\dashrightarrow\PP^{R-1},\qquad p\longmapsto[H_p],
\]
where a basis identifies the dual with $\PP^{R-1}$. The conclusion of Lemma~\ref{lem:rank-weighted} gives $\gg q^s$ distinct image points, so the image has dimension $s$ and $\phi$ is generically finite.

This fibre and this map are fixed before taking $s-1$ new general column cuts. A general point $p$ of the resulting common row curve is general in $P$. Any distinct $p'$ in the domain with $\phi(p')=\phi(p)$ is algebraic over $p$. Requiring both rows to belong to the common curve forces each cutting column into $I_p\cap I_{p'}$, of dimension at most $s-2$. The dimension of these data is at most
\[
s+(s-1)(s-2)<s(s-1)+1.
\]
Such a second point cannot occur for the general marked common curve. Boundary and indeterminacy points form finite sets on its completion and cannot map to the general image value.

Injectivity of restriction makes the restricted series nondegenerate.
The map $\phi$ is defined before taking the new cuts, so it gives
a map over $K$ on $C$ by properness. It is generically one-to-one
on geometric points by the preceding count. Its degree on $C$ is
at most $D_P$. Indeed, on $E$ the boundary twists used to place
the sections in a degree-$D_P$ bundle do not change their ratios
on the open curve, and removing a base divisor can only decrease
the degree.

The nonzero mixed class gives a nonconstant abelian map from
$P$, so the construction of $h_1$ in Section~\ref{src:MODULI}
applies even if the class image has dimension one.
Lemma~\ref{gen:radicial}, now applied to the fixed-class map
$\phi|_C$, gives
\[
                 g_0\le\pi(D_P,R-1)\le\pi(D_P,kc+e).
\]
Here~\eqref{gen:pi} is nondecreasing in the degree and
nonincreasing in the projective dimension. Every argument
applies in the opposite orientation as well.
\end{proof}
\section{The quadratic range}\label{src:SUPERLINEAR}

We now have two ways to constrain the same arithmetic genus.
When the abelian image is large, motion of the cuts forces the
genus up. When the image on the other side is small, many sections
have the same divisor class and force the genus down.

\begin{theorem}\label{thm:degree}
In the incidence model of Theorem~\ref{thm:model}, with retained
common-neighbour bound $B_0$ in both orientations, the general
solution degrees satisfy
\[
                       \max\{D_P,D_X\}\ge L_s .
\]
\end{theorem}

\begin{proof}
Theorems~\ref{thm:linear} and~\ref{thm:derivatives} give
$D_P,D_X\ge2s-2$. This suffices for $4\le s\le7$.
For $s\ge8$ put $k=\lfloor s/2\rfloor$, $e=s-2k$ and
\[
                    T=k(s-2)+2=(k-1)s+e+2 .
\]
If the mixed part vanishes, Lemma~\ref{lem:div-descent} and
Theorem~\ref{thm:linear} give both degrees at least $T$.

Otherwise both class images have positive dimension, since
the mixed homomorphism and its dual are nonzero and the
Albanese images generate. Exchange sides if necessary so that
\[
 a=\dim\overline{m_P(P)}\ge b=\dim\overline{m_X(X)}\ge1 .
\]
If the direction image at a general column has dimension one,
Proposition~\ref{gen:contact} gives $D_X\ge 2^k$. We may therefore
assume that its dimension is at least two. We will show $D_P\ge T$.

Suppose $D_P<T$. If $a=1$, then $b=1$ and
\eqref{gen:fixed-bounds} with $c=s-1$ gives
$D_P\ge s+(k-1)(s-1)+e\ge T$. Hence $a\ge2$.
By~\eqref{gen:quadratic} we have $d\ge a(s-2)+2$ and $a\le k-1$.
Since $a(s-2)/2\ge s-2\ge k$, the lower bound~\eqref{gen:lower} gives
\begin{equation}\label{gen:large}
                   g_0\ge \frac{a(a-1)(s-2)}2+a>k(a-1).
\end{equation}

On the other hand $c=s-b\ge s-a\ge2$. Put $j=kc+e$.
By~\eqref{gen:fixed-bounds}, $g_0\le\pi(D_P,j)$.
Using $j\ge k(s-k+1)+e$ and $D_P\le k(s-2)+1$ gives
$2(j-1)-(D_P-1)\ge ke+4k+2e-2>0$. Only the first summand in~\eqref{gen:pi}
can be positive. Thus
\[
      g_0\le\max\{0,D_P-j\}
          \le k(a-2)+1-e\le k(a-1),
\]
contrary to~\eqref{gen:large}. This proves the theorem.
\end{proof}

The upper endpoint $L_s-2$ in~\eqref{eq:Ls} is $k(s-2)$
at $s=12$ and for every $s\ge14$. Indeed $2^k\ge k(s-2)+2$
at $s=12,14,15$, and from $s\ge14$ the right side grows by a
factor less than two when $s$ increases by two, since
$(k-1)(s-4)>2$. At $s=4,5$ the linear bound also gives
$k(s-2)$ because $k=2$. At $s=13$
the contact estimate gives $64$ in place of $68$, making
the endpoint $62$.

\guidepart{The possible monodromy groups}
\section{Permutation actions of the common-neighbour covers}
\label{src:DEPENDENCE}

The geometric cover records every common neighbour, including those that are not rational. Its permutation group is nevertheless constrained by the retained graph. A dependence invariant under monodromy descends to a finite configuration on general columns. Collisions inside a dense neighbour set then produce too many dependent stars. We develop this argument before applying the classification of finite permutation groups.

We use the terminal incidence of Theorem~\ref{thm:model}, the proper intersections and independent orbits of Theorem~\ref{thm:cuts} and Lemma~\ref{lem:orbits}, and the independent $s$-tuple supplied by Lemma~\ref{lem:trace}. The retained unlabelled graph $H$ has positive density and the two common-neighbour bounds $B_0$. No further distributional condition on $H$ is imposed. Put $\kappa=\overline F$. Let $\Omega$ be the set of $D=D_X$ common columns of $s$ geometrically general rows, and let $G\le\Sym(\Omega)$ be its geometric monodromy group. Arithmetic monodromy normalises $G$. A tuple of $j$ solution labels is independent when its column coordinates have transcendence degree $js$ over $\kappa$. Its closure consists of the labels algebraic over those coordinates. Theorems~\ref{thm:linear} and~\ref{thm:derivatives} give $D_X,D_P\ge2s-2$.

\begin{theorem}\label{thm:groups}
In either orientation, the geometric action contains the natural alternating group $A_D$, or belongs to the following list.
\[
\begin{array}{c|c|c}
 s&G&D\\ \hline
 4&\AGL_n(2),\ n\ge3&2^n\\
 4&2^4\rtimes A_7&16\\
 4&M_{11}&11\text{ or }12\\
 4&M_{12},\ M_{22},\ M_{22}\rtimes C_2,\ M_{23},\ M_{24}
 &12,22,22,23,24\text{ respectively}\\
 5&M_{12},\ M_{23},\ M_{24}&12,23,24\text{ respectively}\\
 6&M_{24}&24
\end{array}
\]
The affine and Mathieu actions are their standard actions of the indicated degrees. In particular, $G=A_D$ or $S_D$ when $s\ge7$. In dimension four every ordered triple of distinct solutions is independent. The listed affine and Mathieu actions are self-normalising in $S_D$ except for $M_{22}$, whose normaliser is $M_{22}\rtimes C_2$.
\end{theorem}

The classification of finite simple groups is an input to the proof. We cite the precise classification and permutation-normaliser results when they are used.

\subsection{Closure bounds and finite configurations}
\label{grp:closure-section}

For $0\le j<s$, let $h_j$ denote the size of the closure of an independent $j$-tuple. Lemma~\ref{lem:orbits} makes this independent of the chosen tuple. Every label outside the closure gives an independent extension, and for $j<s-1$ these extensions form one pointwise-stabiliser orbit. We have $h_0=0$ and $h_1=1$. An independent $s$-tuple meets the closure of a $j$-tuple in at most $j$ labels. With this longer tuple the averaging argument of~\eqref{eq:closure} gives the sharper bound
\begin{equation}\label{grp:closure-bound}
 h_j\le jD/s<D.
\end{equation}
In particular, for $s\ge5$, an independent pair has at least $3D/5$ independent extensions and an independent triple has at least $2D/5$.

Fix an independent $(j-1)$-tuple $A$. If $y$ lies in the closure of $(A,x)$ but outside the closure of $A$, then $(A,y)$ is independent. Equality of transcendence degrees shows that $x$ is algebraic over $\kappa(A,y)$, so the closures of $(A,x)$ and $(A,y)$ coincide. The extension closures therefore partition the complement of the closure of $A$, and restrict to the same partition inside a larger closure. Consequently
\begin{equation}\label{grp:divisibility}
 \begin{aligned}
 h_j-h_{j-1}&\mid D-h_{j-1} && (1\le j<s),\\
 h_j-h_{j-1}&\mid h_l-h_{j-1} && (1\le j<l<s).
 \end{aligned}
\end{equation}

We shall use the following descent argument also for $j=s-1$. This endpoint matters in dimension four.

\subsection{Descent of finite configurations}\label{grp:descent}\label{src:DEPENDENCE-2}

We record why a construction on independent labels defines a construction on general columns. Suppose to each independent $j$-tuple, $j<s$, is attached an ordered point, or a finite set of points with some marked finite incidence relations, all in its closure. Suppose this assignment respects geometric and arithmetic monodromy. Then it is defined on a dense open of $X^j$ over the ground field.

Indeed a labelled choice invariant under the pointwise stabiliser has coordinates in the function field of the component with that ordered tuple. For an unordered finite configuration use an affine chart. Encode a relation $R$ on $m$ points, with affine coordinates $z_{i,\nu}$, by
\[
 \prod_{(z_1,\ldots,z_m)\in R}
 \left(T_0+\sum_{i,\nu}z_{i,\nu}T_{i,\nu}\right).
\]
Its distinct linear factors, normalised to have coefficient one at $T_0$, recover the coordinate tuples. Its coefficients belong to the same component field by invariance under the stabiliser.

For an independent tuple $A$, both the singleton coordinates and the coefficients encoding a configuration are algebraic over $\kappa(A)$. By Lemma~\ref{lem:orbits}, adjoining the input rows to $\kappa(A)$ gives a regular extension. This is precisely the function field of the component with that ordered tuple. Thus the coordinates or coefficients already belong to $\kappa(A)$. The independent component is unique and the assignment is equivariant under arithmetic monodromy, so these rational functions descend to $F$.

Restrict to a dense open where they are regular. To spread the encoded configuration, order all its linear factors on a finite cover of this open. Remove the finite image of the locus where the recorded points coincide or leave the chosen chart. Each specialisation on the remaining open then factors completely into distinct points over the algebraic closure. This gives rational coefficients, without requiring the individual points of an unordered configuration to be rational.

Consequently any of these configurations for general rational inputs is stable as a set under Frobenius, and a singleton output is rational. If one uses a fixed finite number of independent subtuples of an independent tuple, all identities among the constructions holding for the labels hold on a dense open of the corresponding column product. The same applies to intermediate arguments that are themselves independent over $\kappa$. Through a general common row the configurations remain incident to it, since the row is a generic point of the full common row variety.

For counting, an exceptional subset of the one-row incidence with $j$ independent inputs costs $O(q^{s+j(s-1)-1})$ stars, by its irreducibility. All identities above concern fixed finite data and their restrictions to constructible opens. They spread in the bounded-format setting of Theorem~\ref{thm:model}. None of these assertions transfers the arbitrary subgraph itself.

\subsection{Excluding affine actions in higher dimension}\label{grp:affine}\label{src:DEPENDENCE-3}

Suppose $s\ge5$ and the action is affine. Identify $\Omega$ with a vector space over its prime field. For an independent triple $a,b,c$ take the label
\[
                           f(a,b,c)=a-b+c.
\]
The definition is affine invariant, including under the full arithmetic normaliser. Indeed Burnside's theorem gives a characteristic elementary abelian regular socle \cite[Theorem~3.21]{Burness2014}, whose permutation normaliser is the full affine group. The pointwise stabiliser of the triple fixes this label. The label is algebraic over the triple, since otherwise its orbit under the pointwise stabiliser would have at least $2D/5>1$ elements by \eqref{grp:closure-bound}. It is distinct from the entries. Equality to $a$ or $c$ would equate two entries, and equality to $b$ would make $c$ a prescribed value from $a,b$, violating the extension-orbit bound.

Every three of these four labels are independent. Each projection onto three labels is injective on the orbit, by the affine identity. Hence its size equals that of the independent triple orbit. The independent orbit has size at least $D(D-1)(3D/5)$, which exceeds half the number $D(D-1)(D-2)$ of ordered distinct triples. Thus no other orbit can have the same size. In particular Subsection~\ref{grp:descent} applies to this ternary operation.

Consider four independent labels $a,b,c,d$. Put $z=f(a,b,c)$. The triple $b,d,z$ is independent since $d$ is independent over $a,b,c$ and $b,z$ are distinct. The identities
\[
                 f(z,c,b)=a,\qquad f(b,a,z)=c,\qquad
                 f(b,d,z)=f(a,d,c)
\]
therefore hold on the appropriate opens. The third identity removes the auxiliary input $b$.

On any of $\gg q^s$ good rows $p$ let $A$ be its retained neighbours, of size $\gg Q$, where $Q=q^{s-1}$. We may suppose that all but $o(Q^j)$ of its full-neighbour $j$-tuples are in the required opens, for $j\le4$. This follows from Subsection~\ref{grp:descent} by averaging. For all but $o(Q)$ choices of an auxiliary neighbour $b$ the exceptional counts for the other two or three inputs are $o(Q^2)$ and $o(Q^3)$. Fix such a $b$.

For all but $o(Q^2)$ ordered pairs $(a,c)$ in $A^2$ we can form $z=f(a,b,c)$, a rational full neighbour of $p$. The two inverse identities show that for given $z$ either member of such a pair determines the other. Colliding pairs with the same $z$ gives $\gg Q^3$ ordered pairs of pairs $(a,c),(d,w)$ by Cauchy--Schwarz, since there are $O(Q)$ possible $z$. The triple $(a,c,d)$ determines each collision. Discard the $o(Q^3)$ exceptions to the identity with four inputs. We have
\[
                 w=f(b,d,z)=f(a,d,c).
\]
Repeated entries among the four retained points cost only $O(Q^2)$ collisions, by the matching property. Removing them leaves the asserted number of distinct quadruples. Thus we obtain $\gg Q^3$ retained quadruples in a family of dimension at most $3s$ on each good row. Summing over the rows contradicts Lemma~\ref{lem:reject} at $h=4$.

\subsection{Excluding projective actions in higher dimension}\label{grp:projective}\label{src:DEPENDENCE-4}

For this subsection suppose $s\ge5$, $d\ge3$, and $G$ contains the natural projective special linear group. The arithmetic normaliser preserves the semilinear projective structure \cite[Section~6, Table~10]{AraujoCameron2015}. The hyperplane action is treated on the dual space. Write $\Omega=\PP^{d-1}(\F_u)$. The group parameter $u$ is fixed in the algebraic argument, unrelated to the field size $q$ in the incidence count. Every point on the projective line through two labels lies in their closure. Indeed the other $u-1$ points form an invariant set for the pair stabiliser, of size less than $3D/5$, too small to meet the independent extension orbit. Taking lines repeatedly gives the whole projective span in the algebraic closure of the starting labels. In particular $d\ge s$ since the independent $s$-tuple must be projectively independent.

By Subsection~\ref{grp:descent} the whole line, as an unordered finite set, is defined over a general rational pair. Over a general rational triple, its projective plane with all its lines is likewise defined as a finite incidence structure. Its three marked points are fixed by Frobenius. Pair lines agree with those obtained in the plane. This holds for every pair of distinct points of that plane, including derived points, by double transitivity and the generic identities on labels. All these statements hold simultaneously on suitable opens.

Intersect the good pair open with its transpose. Call a good rational pair \emph{linked} if its line has a third rational point. This relation is transitive on good rational triples. If $a,b$ and $a,c$ are linked, choose rational points strictly different from the endpoints on the two respective lines. Their joining line meets $bc$ in a unique point different from $b,c$, since the triangle is noncollinear. It is fixed by Frobenius. Thus $b,c$ are linked.

\subsubsection{Rational links through an incident column}\label{grp:links}

We show that for a general rational edge $(p,x)$ there are $\gg Q$ linked full neighbours $y$ of $p$ with $x$, where again $Q=q^{s-1}$. All assertions here concern full incidence.

Fix one solution label $x$ and one row $p$ in the generic ordered row tuple. The subgroup $N$ of $G_x$ obtained after extending the constants to an algebraic closure of $\kappa(p,x)$ is normal and transitive on the remaining labels. For transitivity, consider the ordered distinct pair of solutions $x,y$. Its incidence component over the row product is unique by double transitivity. Its projection to $(p,x,y)$ is dominant on the one-row incidence with two columns, and the remaining $s-1$ rows vary independently in the common row space of $x,y$. Indeed the latter has dimension $s-2$ and is geometrically irreducible, and the two columns are independent by Lemma~\ref{lem:orbits}. Over $(p,x)$, $y$ ranges in the geometrically integral row fibre and the remaining choices are geometrically irreducible over its geometric generic point. This proves geometric irreducibility of the pair component over $(p,x)$, hence transitivity. Specifically, let $K$ be the field generated over $\kappa$ by the row tuple, $E$ the splitting field, $K_x=K(x)$ and $C=\kappa(p,x)$. Then $N=\Gal(E/(E\cap K_x\overline C))$. The compositum is normal over $K_x$ and its purely inseparable part does not affect this group.

This implies that $N$ is transitive on the ordered pairs $y,z$ of distinct labels other than $x$ collinear with $x$. Recall that $d\ge s\ge5$, so the smaller linear group below is perfect with simple projective quotient \cite[Theorems~4.4 and~4.5]{Taylor1992}. In coordinates with $x=[1:0]$, the group $G_x$ contains the unipotent radical
\[
    U=\{[a:b]\mapsto [a+\ell(b):b]\}
\]
and the subgroup $L=\SL_{d-1}(u)$ acting on $b$. The action induced on the lines through $x$ lies between $\PSL_{d-1}(u)$ and $\mathrm{P\Gamma L}_{d-1}(u)$. The image of $N$ is normal and transitive. It contains the simple projective special linear group, since otherwise it would centralise this doubly transitive group, whose permutation centraliser is trivial. The commutators $[N,U]$ are nonzero, as an element moving a line through $x$ cannot centralise $U$ (different lines have different point stabilisers in $U$). They lie in $N\cap U$, so irreducibility under $L$ gives $U\le N$. Explicitly $L$ is transitive on the nonzero linear forms.

Modulo $U$, every member of $L$ is represented in $N$ up to a scalar on the lower coordinates, by the projective conclusion. This uses that a semilinear map inducing a linear projectivity on the whole lower projective space has trivial field component. Taking commutators removes these scalars. Since $L$ is perfect we obtain $L\le N$. Now $L$ can send any nonzero $b$ to any other, and $U$ translates the line parameter $a$. On the line $b=e_1$, the matrix with diagonal $(t,t^{-1},1,\ldots,1)$ on the lower space induces $a\mapsto t^{-1}a$ after normalisation. Together with translations this gives all affine maps with nonzero slope, hence the asserted transitivity.

The ordered collinear triples therefore give one geometric component over the row product, defined over the ground field by invariance under the normaliser. Its generic fibre over $(p,x)$ is geometrically irreducible by the transitivity just proved. Project to $(p,x,y,z)$, omitting the other rows. Its image closure still has geometrically irreducible generic fibre over $(p,x)$, of dimension $s-1$ since $y$ is general in the row and $z$ belongs to the finite line of $x,y$. Restrict to the constructible image on the good opens. Uniform Lang--Weil now gives $\gg Q$ rational pairs $(y,z)$ for every $(p,x)$ in a dense open. There are at most $u-1$ possible $z$ per $y$. This proves the link assertion.

\subsubsection{Collisions inside a retained neighbour set}\label{grp:projective-collisions}

Choose $\gg q^s$ rows $p$ with $\gg Q$ retained neighbours $A$. By averaging we may assume that all but $o(Q)$ full neighbours enjoy Section~\ref{grp:links}, all but $o(Q^2)$ ordered full pairs satisfy the required pair conditions, and all but $o(Q^3)$ ordered full triples satisfy the plane conditions. We can include in the good pair conditions used in Section~\ref{grp:links} that every point on the line is a full neighbour of $p$ and that the line through any two of its points is that same line. These are generic identities by Subsection~\ref{grp:descent}.

Count triples $a,b,c$ in the row with $a,b$ distinct in $A$ and $c$ linked to both. There are $\gg Q^3$ by Cauchy--Schwarz applied to the number of links from $c$ to $A$, using Section~\ref{grp:links} to sum these numbers. Removing the exceptional triples leaves $\gg Q^3$. By transitivity $\gg Q^2$ good ordered pairs in $A$ are linked.

For each such pair $(a,b)$ choose one rational third point $z$ on its line. All $z$ are full neighbours of the row. There are $\gg Q^3$ collisions between two pairs $(a,b),(c,d)$ at the same $z$. Given $a,b,c$, the first pair already fixes $z$. Since $z$ is the chosen third point on $cd$, it differs from $c$. The good-pair conditions for $c,d$ give $cz=cd$ also for this derived pair. Thus there are at most $u-1$ choices of $d$. The selector of $z$ can depend on the row and need not be algebraic. Discard the $o(Q^3)$ collisions for which $a,b,c$ fail the plane conditions. For the others, $d$ lies in the plane spanned by $a,b,c$, on the line $cz$. In particular $a,b,c,d$ are distinct since $cz$ meets $ab$ only at $z$. Thus these quadruples on the row are in a fixed family of dimension at most $3s$ and all four are retained. Summing over rows contradicts Lemma~\ref{lem:reject} again.

This eliminates the projective case. 

\section{Triple transitivity in dimension four}\label{src:TRIPLES}

Assume throughout this section that $s=4$. We prove that every distinct triple of labels is independent.

Use the geometric results of Theorem~\ref{thm:cuts} and Lemma~\ref{lem:orbits}. Any two distinct solutions are a generic pair of columns over $\kappa$. The \emph{line} through them is the set of solution labels algebraic over that pair. Two distinct labels on this line define the same line by equality of transcendence degrees. The lines are permuted by $G$ and by the arithmetic group since algebraic dependence over $\kappa$ is invariant. They have a common size $h\ge2$. A third point is either on the line or gives an independent triple, meaning a tuple of transcendence degree twelve. All independent triples form a single $G$-orbit. By Lemma~\ref{lem:trace} there is an independent quadruple. In particular the closure of any independent triple among the solutions is proper.

If $h=2$ the assertion follows. Suppose $h>2$. The points and lines form a finite linear space. Its lattice with levels empty set, points, lines and whole space is geometric of rank three. Indeed the matroid has as bases the noncollinear triples. For basis exchange, given two entries of one basis, a second basis cannot lie on their line. The group is transitive on ordered bases. Thus we may apply Kantor's classification \cite[Theorem~2, p.~66]{Kantor1985}.

The Boolean and Witt possibilities have two-point lines. In the exceptional 65-point unital the lines have size five. The closure of an independent triple is itself closed under all lines through its points. It contains a line and a point off it, hence at least $1+5\cdot4=21$ points, by joining the point to every point of the line. A further point outside that closure would similarly require at least $1+21\cdot4=85$ points. Lines from the further point to two different points in the closure are distinct since otherwise it would itself belong to the closure. This is a contradiction.

It remains to exclude affine and projective geometries truncated at rank three. Their ordinary planes generated by three noncollinear points lie in the algebraic closure of these points by repeated joining of pairs. For affine geometry this uses the field size $u>2$. For example, the sum of two independent directions is obtained on a line joining one point on each axis, using coefficients $t,1-t$ with $t\notin\{0,1\}$. Thus the geometric dimension is at least three, since the closure is proper.

\subsection{Descent at the last proper intersection}\label{grp:four-descent}\label{src:TRIPLES-2}

Apply Subsection~\ref{grp:descent} with $j=3=s-1$. In this case the four input rows vary freely on a geometrically integral common curve by Theorem~\ref{thm:cuts}. The resulting regularity and the uniqueness of the independent orbit therefore give the same descent for equivariant points and encoded configurations as at shorter lengths.

For identities involving four inputs we do not descend an operation of four variables from the solution field. Instead take one independent quadruple above the four-row base. Any identity among already descended operations on its independent subtuples and other generic inputs holds over the generic point of $X^4$, since this particular quadruple dominates that product. For the corresponding assertions with one incident row retained, the same tuple together with that row dominates the one-row, four-column incidence. Indeed its image has dimension at least sixteen by dominance on $X^4$, and this last incidence is irreducible of dimension $4+4\cdot3=16$. Thus all required open conditions can be imposed on a general such star. This argument does not require a single orbit at length four.

In particular any excluded set of one-row stars with $j\le4$ inputs costs $O(q^{4+3j-1})$ stars. The trimming and upper bounds in Lemma~\ref{lem:reject} apply also for $j=4$. A fixed family of quadruples of dimension at most twelve accounts for $O(q^{12})$ retained stars, since four distinct columns have bounded common neighbourhood in the retained graph. We shall force $\gg q^{13}$ such stars.

\subsection{Excluding affine lines}\label{grp:four-affine}\label{src:TRIPLES-3}

The operation $f(a,b,c)=a-b+c$ on noncollinear triples is invariant under affine semilinear transformations, and so under arithmetic and geometric monodromy by the fundamental theorem of affine geometry \cite[Lemma~2.1 and Theorem~2.3]{Taylor1992}. It lies in their plane, hence in their algebraic closure. Each of the four triples formed from $a,b,c,f(a,b,c)$ is noncollinear. The operation descends by Subsection~\ref{grp:four-descent}. Its identities
\[
        f(z,c,b)=a,\quad f(b,a,z)=c,\quad
        f(b,d,z)=f(a,d,c),\qquad z=f(a,b,c)
\]
hold for independent inputs $a,b,c,d$ by affine geometry. In fact $d$ lies outside the plane of the other three. The configuration $b,d,z$ is independent, since $b,z$ are distinct and $d$ is independent over the first three.

Set $Q=q^3$. Choose $\gg q^4$ rows with $\gg Q$ retained neighbours and only $o(Q^j)$ failures of the generic conditions for $j=3,4$ full neighbours, including that the output on a triple is a full neighbour. This follows by averaging the exceptional sets in Subsection~\ref{grp:four-descent}, for instance at a relative threshold $q^{-1/2}$. On each such row fix a full neighbour $b$ leaving only $o(Q^{j-1})$ failures in the remaining positions, putting it second in the tuple. For $\gg Q^2$ retained pairs $a,c$ we get a rational full neighbour $z=f(a,b,c)$. For fixed $z$ the pairs form a matching between the two coordinates by the inverse identities. There are $O(Q)$ values of $z$, so Cauchy--Schwarz gives $\gg Q^3$ ordered collisions
\[
             f(a,b,c)=f(d,b,w)=z.
\]
Repeated entries among $a,c,d,w$ cost only $O(Q^2)$ by the matching property. Given $a,c,d$ the entries $z,w$ are determined. Thus discarding all failures for $a,b,c,d$ still leaves $\gg Q^3$ quadruples. For these
\[
                    w=f(b,d,z)=f(a,d,c).
\]
This eliminates $b$ and puts the four retained entries in a fixed family of dimension twelve. Summing over rows contradicts Subsection~\ref{grp:four-descent}.

\subsection{Excluding projective lines of dependence}\label{grp:four-projective}\label{src:TRIPLES-4}

Let the projective space have vector dimension $n\ge4$ over the field with $u$ elements. The action preserves algebraic closure and hence lines. By the fundamental theorem of projective geometry it is induced by a subgroup of $\Gamma\mathrm{L}_n(u)$. The inverse image of $G$ there is doubly transitive on projective points. By Cameron and Kantor~\cite[Theorem~I, p.~384]{CK1979} it contains $\SL_n(u)$ unless $n=4$, $u=2$ and the action is that of $A_7$. In particular $G$ contains the natural $\PSL_n(u)$ whenever $u>2$.

Descend the whole line on two inputs and the plane with its incidence relations on three, as in Subsection~\ref{grp:four-descent}. Use the linked pairs of Subsection~\ref{grp:projective}, where a link means a third rational point on the descended line. For $u=2$ the third point is unique, hence rational whenever the endpoints are rational. This includes the degree-fifteen action. For $u>2$ apply Section~\ref{grp:links} with $d=n\ge4$. All uses of $d\ge5$ in that paragraph require only perfection of $\SL_{n-1}(u)$, simplicity of $\PSL_{n-1}(u)$ and the indicated action on lines, valid since $n-1\ge3$. The field extension step uses just a generic pair of columns and their geometrically integral common row space. It follows in both cases that a general rational edge gives $\gg Q$ links from its column within the full row.

For clarity, on each good row Cauchy--Schwarz gives $\gg Q^3$ two-link paths with both endpoints retained. For a good triple the endpoints are linked by meeting their line with the line through two third points on the other sides. Thus $\gg Q^2$ retained pairs are linked. Choose one rational third point for each such pair, restricting to good pairs for which all third points are full neighbours. Collisions of these choices give $\gg Q^3$ quadruples. For pairs $a,b$ and $c,d$ meeting at their choice $z$, the triple $a,b,c$ leaves boundedly many possibilities for $d$ on the line $cz$. As in Section~\ref{grp:projective-collisions}, discard bad triples at cost $o(Q^3)$. The four retained entries are distinct and lie in the plane of $a,b,c$. Again the dimension is at most twelve, contradicting Subsection~\ref{grp:four-descent}. This finishes the proof of triple transitivity. 

\section{Components under exchange of the two vertex spaces}
\label{src:DIAGONAL}

The same complete bipartite incidence can be viewed as a cover of either vertex product. This supplies a constraint on position permutations that is stronger than a one-sided orbit count.

Let $\mathcal B$ be the geometric components of the ordered $K_{s,s}$ incidence with distinct entries on each side that dominate both $P^s$ and $X^s$. Over the finite \'etale open of the first projection, its components correspond to $G$-orbits of ordered distinct $s$-tuples of solutions. Dominance of the other projection is exactly independence. Thus $\mathcal B$ is the set of independent $s$-tuple orbits. It is nonempty by Lemma~\ref{lem:trace}. The opposite cover, of degree $D_P$ with group $G_P$, gives a second description of the same set.

\begin{lemma}\label{grp:positions}
The action of $S_s$ permuting column positions on $\mathcal B$ factors through a homomorphism
\[
 S_s\longrightarrow N_{S_{D_P}}(G_P)/G_P.
\]
If the quotient is abelian, every even position permutation fixes every element of $\mathcal B$. If the quotient is trivial, every position permutation does so.
\end{lemma}
\begin{proof}
In the opposite description, a position permutation acts on the base coordinates and preserves the unordered set of common rows. Lift this base-field automorphism to an algebraic closure. The splitting field is stable because it is generated by the common rows. Its lift induces a permutation normalising $G_P$, and different lifts differ by $G_P$. Composition therefore gives the asserted homomorphism. Its action on the orbits agrees with the action on components. The commutator subgroup of $S_s$ is $A_s$, proving the last assertions.
\end{proof}

\section{The classification in dimensions at least five}
\label{src:SMALL}

Assume $s\ge5$. We use Burnside's affine or almost simple dichotomy \cite[Theorem~3.21]{Burness2014} and the almost simple list \cite[Theorem~3.6 and Table~1]{SteinkeStroppel2013}. For the permutation normalisers we use \cite[Section~6 and Table~10]{AraujoCameron2015} in the actions listed there. We take the unitary degree $u^3+1$ from the classification list. We bound $|G|$ separately for the two exceptional actions with socle $\PSL_2(u)$.

Counting independent quadruples as in~\eqref{eq:orbit-order}, now using \eqref{grp:closure-bound} gives the lower bound
\begin{equation}\label{grp:order-bound}
 |G|\ge B(D):=D(D-1)\lceil3D/5\rceil\lceil2D/5\rceil.
\end{equation}
Pair closures are lines of size $h_2$. Distinct lines meet in at most one point. Joining a point outside a line to all its points gives
\begin{equation}\label{grp:line-bound}
 D\ge1+h_2(h_2-1).
\end{equation}

\subsection{Eliminating the infinite families}
\label{src:PERMUTATIONS}

The affine actions and the projective point or hyperplane actions with vector dimension at least three have already been excluded. For a projective line put $D=u+1$ and $u=p^f$. The full semilinear group has order $D(D-1)(D-2)f$. For $D\ge20$ the inequality
\[
 \log_2D<6D/25
\]
follows at $D=20$ and persists since the derivative of $6D/25-\log_2D$ is positive there and afterwards. Hence $(D-2)f<6D^2/25$, contradicting \eqref{grp:order-bound}. For the smaller possible prime powers it suffices to compare the pair stabiliser order with the last two factors of $B(D)$.
\[
\begin{array}{c|rrrrrrr}
 u&7&8&9&11&13&16&17\\ \hline
 (u-1)f&6&21&16&10&12&60&16\\
 \lceil3D/5\rceil\lceil2D/5\rceil&20&24&24&40&54&77&88
\end{array}
\]
The degree bound $D\ge2s-2\ge8$ excludes the smaller parameters.

For the unitary unital, $D=u^3+1$ and $u=p^f\ge3$. We use the unitary order formula \cite[Chapter~10, order formulae, pp.~117--118]{Taylor1992}. The permutation normaliser has order at most $D(D-1)2f(u^2-1)$. Since $f\le u$,
\[
 2f(u^2-1)<2u^3<\frac6{25}(u^3+1)^2,
\]
where the second inequality follows from $u^3\ge27$. This contradicts \eqref{grp:order-bound}. For Suzuki and Ree groups, the two-point stabiliser orders in \cite[Section~3, p.~69]{Kantor1985}, together with their field-automorphism normalisers, give the corresponding bound $D(D-1)f(u-1)$, with $D=u^2+1$ or $u^3+1$, respectively. In the simple parameter ranges $u\ge8$ and $u\ge27$, respectively, $f(u-1)<u^2<6D^2/25$, so the same contradiction applies. The nonsimple small Ree parameter contributes the degree-28 exceptional action considered below.

For the two symplectic actions, write
\[
 G=\mathrm{Sp}_{2m}(2),\qquad
 D=2^{2m-1}\pm2^{m-1},\qquad m\ge3.
\]
These actions are self-normalising. Their quadratic-form model is described in \cite[Section~3, p.~69]{Kantor1985}. Fix a quadratic form $Q$ representing the first label. The remaining labels correspond to nonzero singular vectors, via addition of the linear form given by the symplectic pairing. If the second label corresponds to $v$, then exactly $2^{2m-2}$ singular vectors $w$ satisfy $\langle v,w\rangle=1$. On that affine hyperplane, addition of $v$ interchanges the two values of $Q$. The possible third labels consequently split into two invariant sets of sizes
\[
 2^{2m-2},\qquad D-2-2^{2m-2}.
\]
Both are smaller than $3D/5$, including when $m=3$. Neither can contain the independent triple orbit, a contradiction.

\subsection{Exceptional actions and closure divisibility}
\label{src:SMALL-2}

In the two exceptional actions with socle $S=\PSL_2(u)$,
the pairs $(u,D)$ are $(11,11)$ and $(8,28)$. Since $G$ is
almost simple with socle $S$, we have $S\le G\le\Aut(S)$.
It suffices to bound $|\Aut(S)|$. The Sylow
$p$-subgroups of $S$, where $u=p^f$, are indexed by the points of
the projective line. Indeed the translation group is a Sylow
$p$-subgroup fixing just $\infty$, normal in its point stabiliser.
Thus $\Aut(S)$ acts on the line, normalising the natural action of
$S$. This action of $\Aut(S)$ is faithful, since an element of its
kernel centralises the faithful inner action. The projective-line
normaliser bound above gives $|\Aut(S)|\le (u+1)u(u-1)f$, hence
the bounds $1320$ and $1512$.

The degree-fifteen action of $A_7$ and the degree-$176$ action of
Higman--Sims are self-normalising by the cited table. Their orders
are $2520$ and $44352000$, respectively
\cite[the Higman--Sims group entry]{AtlasOnlineHS}.
All four bounds are smaller than \eqref{grp:order-bound}.

We use the standard Mathieu orders and transitivity degrees recorded in \cite[slides on the properties and subgroups of $M_{24}$]{WilsonSporadicLecture}. The degree-twelve action of $M_{11}$ is triply transitive with triple stabiliser of order six. Hence $12-h_3\ge24/5$ divides six, giving $h_3=6$. But \eqref{grp:divisibility} requires $h_3-2$ to divide ten, which is impossible.

The Conway group $\mathrm{Co}_3$ has degree $276$, order $495766656000$, and pair stabiliser order $6531840$ \cite[the $\mathrm{Co}_3$ entry, p.~134]{Atlas1985}. Equations~\eqref{grp:divisibility} and \eqref{grp:line-bound} require
\[
 h_2-1\mid275,\qquad h_2(h_2-1)\le275,\qquad
 276-h_2\mid6531840.
\]
The first two conditions leave $h_2=2,6,12$. The values two and twelve violate the third condition, using the prime divisors $137$ and $11$ respectively. Thus $h_2=6$, and the independent triple stabiliser has order $6531840/270=24192$. Now
\[
 6<h_3\le 3\cdot276/5,\qquad
 h_3-6\mid270,\qquad 276-h_3\mid24192.
\]
The divisors of $270$ in the required range are
\[
 1,2,3,5,6,9,10,15,18,27,30,45,54,90,135.
\]
Substituting $h_3=6+d$ in the last divisibility leaves $h_3=24$ or $60$. Neither satisfies $h_3-1\equiv0\pmod5$, as required by \eqref{grp:divisibility} with $j=2$.

Consider next $M_{22},M_{23},M_{24}$ in their natural actions, with $j=3,4,5$ respectively. Each is $j$-transitive with pointwise $j$-tuple stabiliser of order $48$. In degree twenty-two the extension by the outer involution gives order $96$. Suppose $s\ge j+2$. Every distinct $j$-tuple is independent, so $h_{j-1}=j-1$. There are twenty labels outside a fixed $(j-1)$-tuple. The independent extension orbit has size $a=D-h_j$ satisfying
\[
 a\mid96,\qquad 0<a\le19,\qquad20-a\mid20.
\]
The divisors of twenty show that $a\in\{19,18,16,15,10\}$, and only $a=16$ divides $96$. Thus $h_j=j+3$.

Fix $j-2$ anchors. Omitting them, the closures of pairs together with those anchors define lines of size five on the remaining twenty-one labels. Every pair determines its line uniquely. Take an independent $(j+1)$-tuple containing the anchors, two points of a line and a point outside it. Its closure contains that line and the five lines joining its points to the external point. Apart from the anchors these account for $1+5\cdot4=21$ labels, contradicting $h_{j+1}<D$. Thus degree twenty-two is excluded, degree twenty-three requires $s=5$, and degree twenty-four requires $s=5$ or $6$.

\subsection{Sharp transitivity and the opposite cover}
\label{src:SMALL-3}

The natural actions of $M_{11}$ and $M_{12}$ are sharply $j$-transitive for $j=4,5$ respectively. If $s\ge j+2$, their pointwise $j$-tuple stabiliser is trivial, although its independent extension orbit has size at least $D(1-j/s)>1$. Thus it remains to exclude $s=j+1$.

All the candidates left so far, in either orientation, have permutation-normaliser quotient of order at most two. The natural Mathieu actions in question are self-normalising. Lemma~\ref{grp:positions} therefore shows that every even position permutation preserves every independent ordered $s$-tuple orbit.

Fix an independent ordered $j$-tuple. Sharp transitivity supplies exactly one group element cycling its first three entries and fixing its other entries. For every independent last entry, preservation of the ordered $s$-tuple orbit forces this same element to fix that last entry. Furthermore, \eqref{grp:divisibility} implies that
\[
 h_j-(j-1)\mid D-(j-1)=8.
\]
This is a proper divisor, because $h_j<D$, and hence is at most four. There are at least four independent last entries. The three-cycle therefore fixes at least $j-3+4>j$ labels, contradicting sharp $j$-transitivity. This completes the proof of Theorem~\ref{thm:groups} for $s\ge5$.
\section{The remaining actions in dimension four}
\label{src:GROUPS}

Return to $s=4$. Triple transitivity and $D\ge6$ leave the natural alternating and symmetric actions, the binary affine actions $\AGL_n(2)$ with $n\ge3$ and $2^4\rtimes A_7$, the Mathieu actions in Theorem~\ref{thm:groups}, and projective-line actions
\[
 \PSL_2(u)\le G\le\mathrm{P\Gamma L}_2(u),\qquad D=u+1.
\]
This list follows from the list of 3-homogeneous groups in \cite[proof of Theorem~3.2, p.~13]{AraujoCameron2015}. The extra one-dimensional affine groups in that list, of degrees eight and thirty-two, have orders smaller than the number of ordered triples and are not triply transitive.

In each listed case the quotient $N_{S_D}(G)/G$ is abelian. The binary affine and Mathieu actions are self-normalising except for $M_{22}$, whose normaliser is $M_{22}\rtimes C_2$. For projective lines, the normaliser of the simple socle is $\mathrm{P\Gamma L}_2(u)$ and its quotient by $\PSL_2(u)$ is abelian. The natural alternating action has quotient of order two, also in degree six. These are permutation-normaliser statements \cite[proof of Theorem~3.2 and Table~10]{AraujoCameron2015}. Applying Lemma~\ref{grp:positions} in both orientations shows that every even position permutation preserves every independent quadruple orbit.

\subsection{Closure of a triple and the cross ratio}
\label{src:GROUPS-2}

The closure of a triple has a fixed proper size $h<D$, because all distinct triples are independent and an independent quadruple exists. Two different such closures meet in at most two labels. Fixing a pair, the closures through it partition the remaining $D-2$ points into classes of size $h-2$. There are at least two classes, and hence
\begin{equation}\label{grp:four-choices}
 D-h\ge(D-2)/2.
\end{equation}
Every point outside the closure gives an independent fourth entry.

Suppose the action is on a projective line. Normalise the first three labels to $\infty,0,1$. Their pointwise stabiliser is a subgroup $T$ of the cyclic field automorphism group of $\F_u$. This remains true when the determinant class and field automorphism are correlated in $G$. The projectivity
\[
 \phi(z)=\frac1{1-z}
\]
has determinant one and cycles those three labels. Thus $\phi$ belongs to $\PSL_2(u)$. Preservation of independent quadruple orbits under even position permutations implies
\begin{equation}\label{grp:cross-ratio}
 \phi(\lambda)\in T\lambda
\end{equation}
for every independent fourth entry $\lambda$.

Write $u=p^a$. The transformation $\phi$ has at most two fixed points. If a nonfixed $\lambda$ has degree $m$ over $\F_p$ and satisfies \eqref{grp:cross-ratio}, then $\phi$ acts as a nontrivial shift of order three on its Frobenius orbit. Indeed $\phi$ commutes with Frobenius and $\phi^3=1$. Consequently $3\mid m$, and
\[
 \lambda^{p^{m/3}}=\phi(\lambda)
 \quad\text{or}\quad
 \lambda^{p^{m/3}}=\phi^{-1}(\lambda).
\]
Clearing denominators gives at most $p^{m/3}+1$ solutions in either case. If $3\nmid a$, there are only the two possible fixed points. This contradicts \eqref{grp:four-choices} for $u>5$. At $u=5$, the fixed-point equation $\lambda^2-\lambda+1=0$ has no root.

It remains to take $a=3b$. Every nonfixed entry has degree $m=3d$ with $d\mid b$, so the number of possible entries is at most
\[
 2+2\sum_{d\mid b}(p^d+1).
\]
For $b\ge2$, summing instead over all $1\le d\le b$ bounds this by $4p^b+2b-2$. Put $v=p^b\ge4$. Since $2b\le v$ and $5v<(v^3-1)/2$, this is smaller than the required $(u-1)/2$. For $b=1$ and $p\ge3$, the bound $2p+4<(p^3-1)/2$ has the same consequence. Thus the only remaining extra projective-line action has $u=8$. We apply this elimination to both orientations before continuing.

\subsection{Incompatible position actions in degree nine}
\label{src:GROUPS-3}

In either orientation, over $\F_8$, the fixed-point equation for $\phi$ has no solution. Equation~\eqref{grp:cross-ratio} therefore forces $|T|=3$ and
\[
 G=\mathrm{P\Gamma L}_2(8).
\]
The six possible fourth entries form two Frobenius orbits of size three. Inversion exchanges these orbits. Indeed every nonzero entry different from one has order seven, and its inverse is none of its first, second or fourth powers. Inversion exchanges the positions of $\infty,0$ and fixes $1$. Independence is invariant under reordering. Since at least one fourth entry is independent, both orbits are independent. Thus $\mathcal B$ has two elements, exchanged by an odd column-position permutation.

The opposite normaliser quotient must act nontrivially on these two components. The group $\mathrm{P\Gamma L}_2(8)$ is self-normalising because its simple socle is characteristic and has precisely this normaliser. After the preceding elimination in both orientations, the only possible opposite groups with nontrivial quotient are natural alternating groups and $M_{22}$. For a natural alternating group of degree at least six there is one orbit on ordered distinct quadruples. As an independent quadruple exists, this would give $|\mathcal B|=1$, a contradiction. For $M_{22}$ a point stabiliser is $\PSL_3(4)$ on the twenty-one points of its projective plane \cite[slide ``Subgroups of $M_{24}$, II'']{WilsonSporadicLecture}. Fix two of these points. Their line has three additional points, and sixteen points lie outside the line. These are exactly the two orbits of the pointwise pair stabiliser. To check transitivity, take the fixed points to be $[1:0:0]$ and $[0:1:0]$. Upper triangular determinant-one matrices rescale the nonzero ratio on their line, and matrices with diagonal entries one translate the first two coordinates on the affine chart with last coordinate one. Thus the pointwise triple stabiliser of $M_{22}$ has suborbits of sizes three and sixteen. The two ordered quadruple orbits therefore have different cardinalities. A normalising permutation cannot exchange them, nor can it exchange a subset of the independent orbits. This again contradicts the nontrivial opposite action on $\mathcal B$.

The projective-line case is excluded. All the remaining dimension-four groups are precisely those in Theorem~\ref{thm:groups}, completing its proof.

\guidepart{Simultaneous correction of permutations}
\section{Simultaneous correction in finite wreath products}\label{src:LIFTS}

A fixed solution of the unmarked incidence need not carry a fixed mark. The obstruction is a permutation inside its block of marks. We shall correct these internal permutations simultaneously, while leaving the permutation of the blocks unchanged. Conjugacy to a prescribed internal permutation is sufficient for this purpose.

Write $\Omega=\{1,\ldots,D\}$ and let a permutation act on tuples by
\[
 (g\cdot a)_i=a_{g^{-1}i}.
\]
Thus $(a,g)(b,h)=(a(g\cdot b),gh)$ in a wreath product. Throughout this section $H$ is a finite group normal in a finite group $E=\langle H,r\rangle$. We consider
\begin{equation}\label{eq:corr-setup}
 W\le H^\Omega\rtimes J,\qquad
 W\longrightarrow J\text{ surjective},\qquad
 N=W\cap H^\Omega,
\end{equation}
where every coordinate projection of $N$ onto $H$ is surjective. An element
$\theta\in E^\Omega\rtimes\Sym(\Omega)$ normalises $W$, and every coordinate of $\theta$ belongs to $rH$. Write $\pi$ for its block permutation. Since $\theta$ normalises $N$, the cosets $\theta N$ and $N\theta$ coincide. We may therefore correct on either side. All references to a conjugate of $r$ mean an $H$-conjugate.

\begin{theorem}[Simultaneous correction]\label{thm:correction}
Suppose that \eqref{eq:corr-setup} holds, with $D\ge6$ and with $\theta$ as above. The following sets of fixed blocks admit simultaneous correction to conjugates of $r$ by an element of $\theta N$.
\begin{enumerate}
\item If $J=A_D$, $D\ge7$, and $\pi=1$, any prescribed $D-1$ blocks admit correction. If $\pi$ is a transposition, all its $D-2$ fixed blocks admit correction.
\item If $J=A_6$ and $\pi$ is the identity or a transposition, any four fixed blocks admit correction.
\item If $J=\AGL_n(2)$, $n\ge3$, or $J=2^4\rtimes A_7$ in its degree-sixteen affine action, and $\pi=1$, any affinely independent four blocks admit correction.
\item If $J=M_{11}$ in either degree eleven or degree twelve and $\pi=1$, any four blocks admit correction.
\item If $J=M_{22}$ in degree twenty-two, any four fixed blocks of $\pi$ admit correction.
\item If $J=M_{12}$ and $\pi=1$, any five blocks admit correction, and some six blocks admit correction.
\item If $J=M_{23}$ and $\pi=1$, any six blocks admit correction.
\item If $J=M_{24}$ and $\pi=1$, any seven blocks admit correction, as does any eight-element set that is not an octad of the Witt design.
\end{enumerate}
Each assertion also holds for every subset of a set described there.
\end{theorem}

The hypotheses refer to the subgroup used for correction. Thus an ambient symmetric action may be restricted to the inverse image of $A_D$, and an ambient $M_{22}\rtimes C_2$ action may be restricted to the inverse image of $M_{22}$, whenever that subgroup has the same coordinate-surjective kernel. This distinction will be used when constructing marked tuples. The theorem is purely finite group theory and applies in either orientation of the incidence.

\subsection{The common quotient}\label{src:LIFTS-2}

The first reduction separates correlations visible in pairs of coordinates from correlations involving larger sets.

\begin{lemma}\label{lem:corr-diagonal}
Assume that $D\ge3$ and that $J$ is doubly transitive. There is a normal subgroup $R\triangleleft H$ such that, after conjugating by an element of $H^\Omega$, the image of $N$ in $(H/R)^\Omega$ is the diagonal. Moreover, $N_0=N\cap R^\Omega$ projects onto $R\times R$ at every pair of distinct coordinates. The subgroup $R$ is normal in $E$.
\end{lemma}
\begin{proof}
For distinct $i,j$, the image of $N$ in $H_i\times H_j$ is a subdirect product. Its kernels in the two factors are normal subgroups. Conjugation by a lift in $W$ of a block permutation moves these kernels by inner automorphisms of $H$. Double transitivity therefore makes all of them the same subgroup $R$. The pair image identifies two copies of $Q=H/R$ by an isomorphism $\phi_{ij}$. Every tuple in the image of $N$ satisfies $q_j=\phi_{ij}(q_i)$, and each first coordinate occurs. Hence
\[
 \phi_{jk}\phi_{ij}=\phi_{ik}
\]
for three distinct indices. Double transitivity makes the classes of all $\phi_{ij}$ in $\Aut(Q)/\mathrm{Inn}(Q)$ equal. The displayed identity makes their common class trivial. Conjugating the individual coordinates by lifts from $H$ makes every $\phi_{ij}$ the identity.

A pair $(a,b)\in R\times R$ occurs in the pair projection of $N$. Any tuple realising it has trivial image in $Q$ at one coordinate, hence at every coordinate. It belongs to $N_0$. Finally, $\theta$ normalises $N$ and permutes its pair kernels, so every coordinate of $\theta$ normalises $R$. Since that coordinate lies in $rH$, the element $r$ normalises $R$. Thus $R\triangleleft\langle H,r\rangle$.
\end{proof}

We use these diagonal coordinates until explicitly undoing the conjugation. On a fixed block, conjugation by a tuple in $H^\Omega$ preserves the required conjugacy class. Put $Z=Z(Q)$. An element of $W$ normalises the diagonal $\Delta Q$, so its coordinates modulo $R$ differ by elements of $Z$. After dividing by $\Delta Q$, its central differences define a cocycle
\begin{equation}\label{eq:corr-cocycle}
 f\colon J\longrightarrow Z^\Omega/\Delta Z,\qquad
 f(gh)=f(g)+g\cdot f(h).
\end{equation}
Here and below central groups and abelian quotients are written additively. If $g$ fixes $i,j$, the difference
\[
 d_{ij}(g)=f_i(g)-f_j(g)
\]
is well defined and is a homomorphism on the pointwise pair stabiliser $J_{i,j}$. It records exactly the obstruction to making the two corresponding coordinates of a lift trivial modulo $R$ by multiplication by $N$.

\begin{lemma}[Removing central differences]\label{lem:corr-coboundary}
Suppose that $J$ is triply transitive and every $d_{ij}$ vanishes on $J_{i,j}$. Then $f$ is a coboundary. After a further conjugation by an element of $H^\Omega$, the image of $W$ modulo $R^\Omega$ is $\Delta Q\rtimes J$.
\end{lemma}
\begin{proof}
Consider the differences $d_{ij}(g)$ for arbitrary $g$, using \eqref{eq:corr-cocycle}. Vanishing on a pair stabiliser and transport from one ordered pair give elements $b_{ij}\in Z$ such that
\[
 d_{ij}(g)=b_{ij}-b_{g^{-1}i,g^{-1}j}.
\]
For completeness, the cocycle identity makes the value assigned by a transporter independent of its choice, since two transporters differ by an element of the reference pair stabiliser. This gives the formula.

The identity $d_{ij}+d_{jk}=d_{ik}$ shows that
$b_{ij}+b_{jk}-b_{ik}$ is invariant on ordered triples of distinct points. Triple transitivity makes it a constant $c$. Replacing every $b_{ij}$ by $b_{ij}-c$ makes that constant zero. The resulting identities imply $b_{ij}=-b_{ji}$ and $b_{ij}=a_i-a_j$ for suitable $a_i\in Z$. Thus $f(g)=a-g\cdot a$ modulo $\Delta Z$. Conjugation by lifts of $-a_i$ removes the cocycle. No division in $Z$ is involved. Centrality leaves the diagonal image of $N$ unchanged, and this diagonal cancels the common coordinate of each lift.
\end{proof}

\subsection{From abelian projections to group projections}\label{src:LIFTS-3}

We next give the two tools that let local movements of blocks control a possibly nonabelian kernel. Write $R_{\mathrm{ab}}=R/[R,R]$, and let $C$ be the image of $N_0$ in $(R_{\mathrm{ab}})^\Omega$.

\begin{lemma}\label{lem:corr-nilpotent}
For every $S\subseteq\Omega$, surjectivity of $C\to(R_{\mathrm{ab}})^S$ implies surjectivity of $N_0\to R^S$.
\end{lemma}
\begin{proof}
Let $\gamma_1(R)=R$ and $\gamma_{j+1}(R)=[\gamma_j(R),R]$. Pair surjectivity gives
\begin{equation}\label{eq:corr-lower-central}
 \gamma_{D-1}(R)^\Omega\le N_0.
\end{equation}
Indeed, to isolate coordinate $i$, for each $j\ne i$ choose a tuple in $N_0$ with arbitrary specified entry at $i$ and identity at $j$. Their left-normed commutator is trivial at every coordinate other than $i$. Its $i$th entry is an arbitrary simple commutator of length $D-1$, and these commutators generate $\gamma_{D-1}(R)$.

Let $T=R/\gamma_{D-1}(R)$. This is nilpotent. The image of $N_0$ in $T^S$ surjects onto its abelianisation. A subgroup $U$ of a nilpotent group $V$ with $V=U[V,V]$ equals $V$. To verify this, if $V=U\gamma_j(V)$, then reduction modulo $\gamma_{j+1}(V)$ makes $\gamma_j(V)$ central, so $[V,V]\subseteq U\gamma_{j+1}(V)$. Starting with $j=2$ and iterating gives $V=U$. Apply this to $T^S$ and lift using \eqref{eq:corr-lower-central}.
\end{proof}

We use characters with values in $\mathbb Q/\mathbb Z$ only as a duality device for finite abelian groups. Their support is the set of nonzero coordinate characters. Pair surjectivity excludes nonzero characters of support at most two annihilating $C$. If the projection to a prescribed set $S$ is proper, a nonzero character of its quotient supplies an annihilating character supported on $S$.

\begin{lemma}[Moving a support]\label{lem:corr-support}
Suppose that $\chi$ annihilates $C$ and has support $S$. Let a lift $w\in W$ of $g\in J$ have coordinates in $R$ at $l$ fixed points of $S$. If $gS\ne S$, subtracting the transported character from $\chi$ gives a nonzero annihilating character of support at most $2(|S|-l)$.
\end{lemma}
\begin{proof}
Conjugation by $w$ preserves $N_0$ and therefore $C$. At the specified fixed points its internal action is inner by an element of $R$, hence trivial on $R_{\mathrm{ab}}$. The corresponding character coefficients cancel. The other coefficients lie in the union of the two transported supports. A point in their symmetric difference has a nonzero coefficient, which proves nonvanishing.
\end{proof}

\subsection{Alternating actions of degree at least seven}\label{src:LIFTS-4}

Suppose that $J=A_D$ and $D\ge7$. The pair stabiliser $A_{D-2}$ is perfect, so Lemma~\ref{lem:corr-coboundary} applies. The subgroup
\[
 W_0=W\cap(R^\Omega\rtimes A_D)
\]
projects onto $A_D$. Consequently $C$ is invariant under ordinary coordinate permutations by $A_D$.

Choose five distinct indices $i,j,k,l,m$. For $c\in C$, form
\[
 v=c-(i\,j\,k)c,\qquad v-(k\,l\,m)v.
\]
The second difference is supported on two coordinates and has opposite entries there. Pair surjectivity allows their value to be any element of $R_{\mathrm{ab}}$. Permuting the indices shows that $C$ contains every tuple of sum zero. In particular it projects fully onto any $D-1$ coordinates. Lemma~\ref{lem:corr-nilpotent} gives the same assertion for $N_0$.

Modulo $R^\Omega$, conjugate a pure three-cycle in $W$ by $\theta$. The resulting element has constant coordinates, since it belongs to $\Delta Q\rtimes A_D$. Outside the transported three-cycle its coordinate is the identity. All its coordinates are therefore the identity. The coordinates of $\theta$ modulo $R$ are consequently equal on every triple, and hence all equal. Multiply by $N$ to make their common value $rR$. An element of $N_0$ now removes the remaining discrepancies on any $D-1$ specified coordinates. If $\pi$ is a transposition, omit one of its moving coordinates. Undoing the conjugations gives the first assertion of Theorem~\ref{thm:correction}.

The loss of one coordinate for the identity permutation is real. For $H=E=C_2$, $r=1$, and $N$ the even-sum subgroup of $C_2^D$, an odd-sum tuple normalises $N\rtimes A_D$, but its coset does not contain the identity tuple.

\section{Four corrected blocks in degree six}\label{src:HEX}

The pair stabiliser in $A_6$ is $A_4$, which has a quotient of order three. The cocycle need not split, and four-coordinate projection can fail. The normalising condition on $\theta$ nevertheless removes the obstruction to conjugacy.

Let $S=\{1,2,3,4\}$ be four blocks fixed by $\pi$. Thus $\pi$ fixes or exchanges $5,6$. Use Lemma~\ref{lem:corr-diagonal}. If all pair characters vanish, Lemma~\ref{lem:corr-coboundary} and the five-index difference argument above apply, giving full projection onto five coordinates and the required correction. We assume henceforth that a pair character is nonzero.

\subsection{Normalising the order-three cocycle}\label{src:HEX-2}

Every pair character factors through $A_4/[A_4,A_4]\simeq C_3$. Conjugacy of ordered-pair data implies that their images are the same central subgroup $Z_0=\langle z\rangle$ of order three in $Q$. Reduce \eqref{eq:corr-cocycle} modulo $Z_0$. Its pair characters vanish, so Lemma~\ref{lem:corr-coboundary} applies with $Z/Z_0$ in place of $Z$. Lift the resulting central tuple coordinate by coordinate. No splitting of $Z\to Z/Z_0$ is required. After conjugation, each block permutation has a lift whose coordinates modulo $R$ belong to $Z_0$, by cancelling a common diagonal value with $N$.

Consider the subgroup $A_4$ fixing $5,6$. Normalise its lifts to have fifth coordinate $1$ modulo $R$. Their tuples in $Z_0^6$ are then unique and form a cocycle. On the four coordinates of $S$, the coordinate at $1$ restricted to its stabiliser $C_3$ is a character. It extends to $A_4$ through the quotient by its four-group, since the map from that $C_3$ to the quotient is an isomorphism. Subtract this character diagonally on $S$. The resulting permutation-module cocycle is a coboundary. Indeed transport from point $1$ defines its potential, independently of the transporter because the coordinate character on the point stabiliser is zero. Conjugate by this potential on $S$, leaving coordinates $5,6$ unchanged. Finally cancel the remaining diagonal character by $N$. Every element of this $A_4$ now has a lift trivial modulo $R$ on $S$ and with its last two coordinates in $Z_0$.

Conjugate such a lift of a three-cycle on $S$ by $\theta$. Its permutation is unchanged. At the fixed point of that cycle in $S$, both lifts have trivial coordinate modulo $R$. Their quotient belongs to $N$, whose image is diagonal, so the quotient is trivial modulo $R$ everywhere. The three coordinates of $\theta$ along the cycle are equal modulo $R$. Varying the cycle makes all four coordinates on $S$ equal. Multiply by $N$ to make this common value $rR$.

\subsection{The four-coordinate obstruction}\label{src:HEX-3}

First $N_0$ projects onto every triple. To see this on abelianisation, suppose that an annihilating character has support $\{i,j,k\}$. In the four-group of the pair stabiliser fixing $i,j$, choose an element moving $k$. The pair character kills it, so a lift can be made trivial modulo $R$ at $i,j$. Lemma~\ref{lem:corr-support} gives a forbidden character of support two. Lemma~\ref{lem:corr-nilpotent} lifts the resulting triple surjectivity to $N_0$.

Let $U$ be the projection of $N_0$ onto $R^S$. It contains $[R,R]^S$. In fact, to isolate a commutator at $i\in S$, choose two tuples with specified entries at $i$, the first trivial at two of the other positions and the second trivial at the remaining position. Triple surjectivity permits these choices. Their commutator is supported at $i$. It follows that $U$ is normal in $R^S$ and
\[
 A=R^S/U
\]
is abelian. Each coordinate map $\alpha_i\colon R\to A$ is onto, because the other three coordinates project fully from $U$.

The normalised lifts of $A_4$ act by ordinary permutations on abelianisation. A three-cycle acts trivially on $A$, since it fixes one coordinate whose map to $A$ is onto. Thus all four coordinate maps are a single surjection $\alpha\colon R\to A$. In particular
\begin{equation}\label{eq:corr-sum-kernel}
 U=\{(a_1,a_2,a_3,a_4)\in R^4:
          \alpha(a_1)+\alpha(a_2)+\alpha(a_3)+\alpha(a_4)=0\}.
\end{equation}
Conjugation by $N$ makes $\ker\alpha$ invariant under $H$. Its diagonal quotient coordinates show that the induced action on $A$ depends only on the common element of $Q$. Write $\omega$ for the action of $z$.

Choose a lift $w$ of $(456)$ with coordinates modulo $R$ in $Z_0$. Its three fixed coordinates $1,2,3$ have pairwise distinct values there. Indeed each pair character is nonzero on this three-cycle. Applying \eqref{eq:corr-sum-kernel} to $n$ and $w^{-1}nw$ for $n\in N_0$ gives, after interchanging the names of $1,2,3$ and replacing $z$ by its inverse if necessary,
\begin{equation}\label{eq:corr-hex-relations}
 a_4=-a_1-a_2-a_3,\qquad
 a_5=-\omega^j(a_1+\omega a_2+\omega^2 a_3),
 \qquad a_i=\alpha(n_i),
\end{equation}
for a fixed integer $j$. The coefficients come from the internal conjugations of the lift at the transported coordinates. Their ratios at $1,2,3$ are precisely the three powers of $\omega$.

Pair surjectivity lets $a_4,a_5$ vary independently. Subtract the two relations after normalising the second by $\omega^{-j}$. Their difference lies in $(1-\omega)A$, so this image is all of $A$. Finiteness makes $1-\omega$ invertible. Since $\omega^3=1$, it follows that
\begin{equation}\label{eq:corr-omega}
 1+\omega+\omega^2=0.
\end{equation}
The normalised lift of $(12)(34)$ is trivial modulo $R$ on $S$. It is also trivial at coordinate $5$. Indeed the diagonal character subtracted above vanishes on the four-group, and the initial fifth-coordinate normalisation was trivial. Apply the second relation of \eqref{eq:corr-hex-relations} to the transported tuple with $a_1=a_2=0$ and arbitrary $a_3$. The first relation gives $a_4=-a_3$. The transport fixes $a_5$ and exchanges $a_3,a_4$, so comparison yields $a_3=-a_3$. Thus
\begin{equation}\label{eq:corr-two-torsion}
 2A=0.
\end{equation}

\subsection{Removing the obstruction by conjugacy}\label{src:HEX-4}

Write $\theta_i=b_i r$ on $S$, where $b_i\in R$. Since $\theta$ normalises $N_0$ and fixes $S$ pointwise, conjugation by $r$ induces an automorphism $\rho$ of $A$. Conjugate the lift of $(456)$ by $\theta$ and evaluate its pair character at $1,2$. The block permutation sends this three-cycle to itself if $\pi=1$ and to its inverse if $\pi=(56)$. Consequently
\[
 rzr^{-1}=z^\varepsilon\text{ in }Q,\qquad
 \rho\omega\rho^{-1}=\omega^\varepsilon,
\]
where $\varepsilon=1$ or $-1$ respectively.

Put $\delta=\sum_{i\in S}\alpha(b_i)$. It suffices to show that
\begin{equation}\label{eq:corr-obstruction}
 \delta\in(1-\rho)A.
\end{equation}
Indeed choose $c_i\in R$ whose images satisfy
$\sum_i(1-\rho)\alpha(c_i)=\delta$. The tuple of corrections
$c_i r c_i^{-1}\theta_i^{-1}$ then has sum zero under $\alpha$, so belongs to $U$ by \eqref{eq:corr-sum-kernel}. Lift it to $N_0$ and multiply $\theta$ on the left.

Suppose first that $\varepsilon=1$. Choose $y\in H$ lifting $z$ and $n\in N$ lifting its diagonal, and write $n_i=e_i y$ with $e_i\in R$. The commutator $\theta n\theta^{-1}n^{-1}$ lies in $N$. Its coordinate modulo $R$ on $S$ is trivial, since $r$ centralises $z$. Its diagonal image is therefore trivial everywhere, so it lies in $N_0$. At a coordinate of $S$, direct multiplication followed by $\alpha$ gives
\[
 (1-\omega)\alpha(b_i)+(\rho-1)\alpha(e_i)
                  +\alpha(ryr^{-1}y^{-1}).
\]
Sum over the four coordinates. The last term vanishes by \eqref{eq:corr-two-torsion}, and the sum on the left is zero by \eqref{eq:corr-sum-kernel}. The invertible map $1-\omega$ commutes with $\rho$, proving \eqref{eq:corr-obstruction}.

If $\varepsilon=-1$, apply the same calculation to $\theta^2$ and $r^2$. The sum of its discrepancies is $(1+\rho)\delta$, so
\[
 (1+\rho)\delta=(1-\rho^2)e
\]
for some $e\in A$. Then $x=\delta-(1-\rho)e$ satisfies $\rho x=-x$. Using \eqref{eq:corr-omega} and the relation between $\rho$ and $\omega$ gives
\[
 (1-\rho)\omega x=\omega x+\omega^{-1}x=-x.
\]
Thus $x$, and hence $\delta$, belongs to $(1-\rho)A$. Undoing all coordinate conjugations proves the degree-six assertion of Theorem~\ref{thm:correction}.

\section{Local correction in affine and Mathieu actions}\label{src:LOCAL}

For the remaining actions we do not need a global splitting of the central cocycle. A lift that is trivial modulo $R$ at a few fixed positions suffices to eliminate a short character support. We record the finite permutation data first, so that the precise input to this argument is visible.

\subsection{The finite permutation data}\label{sec:corr-group-data}

We use the natural Mathieu actions, together with the degree-twelve action of $M_{11}$. The constructions from the Golay code and Witt design are described in \cite[the Mathieu groups and octad stabilisers]{WilsonSporadicLecture}. In particular an octad stabiliser in $M_{24}$ is $2^4\rtimes A_8$, with its normal subgroup regular on the sixteen points outside the octad. Fixing one point of the octad gives the affine subgroup $2^4\rtimes A_7$.

The following table lists all further local data needed below. A residual orbit omits the points specified as fixed. A pair stabiliser is a pointwise stabiliser.
\begin{center}
\begin{tabular}{llll}
Action & Pair stabiliser & Further points fixed & Residual orbit sizes\\
\hline
$M_{11}$ on $11$ & order $72$ & $3$ in total & $8$\\
$M_{11}$ on $12$ & $A_5$ & $3$ in total & $3,6$\\
$M_{12}$ on $12$ & order $720$ & $4$ in total & $8$\\
$M_{22}$ on $22$ & perfect, order $960$ & $3$ in total & $3,16$\\
$M_{23}$ on $23$ & $\PSL_3(4)$ & $4$ in total & $3,16$\\
$M_{24}$ on $24$ & $M_{22}$ & $5$ in total & $3,16$\\
$2^4\rtimes A_7$ on $16$ & $\PSL_3(2)$ & $3$ in total & $1,12$
\end{tabular}
\end{center}
The groups in the first and third rows fixing respectively three and four points have order eight and act regularly on the remaining eight points. In the last row the additional fixed point completes the affine plane through the three fixed points, and the action on the other twelve is regular.

Here is an explicit finite verification of the less familiar entries and a specification of the permutation models. It also avoids relying on an identification of an abstract group without specifying its action. On $\{1,\ldots,24\}$ take
\begin{align*}
 a={}&(1\,2\,\cdots\,23),\\
 b={}&(3\,17\,10\,7\,9)(4\,13\,14\,19\,5)
       (8\,18\,11\,12\,23)(15\,20\,22\,21\,16),\\
 c={}&(1\,24)(2\,23)(3\,12)(4\,16)(5\,18)(6\,10)
       (7\,20)(8\,14)(9\,21)(11\,17)(13\,22)(15\,19).
\end{align*}
These are a standard permutation model of $M_{24}$, recorded in \cite[permutation representation, revision 52536]{GrouppropsM24}. The following description specifies checks using integer permutations alone. Given generators $\mathcal S$ of a group $G$ and a point $x$, enumerate its orbit and choose transporters $t_yx=y$. Schreier's formula gives generators
\[
 t_{gy}^{-1}gt_y\qquad(g\in\mathcal S,\ y\in Gx)
\]
for $G_x$. Repeat on successive points until the stabiliser is trivial. The product of the orbit lengths is $|G|$. The same procedure on subsets gives setwise stabilisers. Orbits are obtained by repeatedly adjoining generator images. A derived subgroup is generated by the commutators of generators and their conjugates until that generating set is closed under conjugation. These are finite exhaustive procedures, with equality tested as equality of permutations.

For the displayed generators the successive stabiliser orders, beginning with the full group, are
\[
 244823040,\quad10200960,\quad443520,\quad20160,
 \quad960,\quad48.
\]
The orbit of the eight-set $O=\{1,2,3,4,5,8,11,13\}$ has $759$ members. Listing the five-subsets of these members gives every five-subset of the ground set exactly once. Thus these sets form the Witt design. The binary span of their indicator vectors has dimension twelve and weight distribution
\[
 1+759u^8+2576u^{12}+759u^{16}+u^{24}.
\]
The set $B=\{2,3,4,5,6,9,16,17,18,22,23,24\}$ is one of its weight-twelve supports. Its stabiliser has order $95040$ and acts as $M_{12}$ on $B$ and on its complement. Fixing $2\in B$ gives $M_{11}$, with its degree-eleven action on $B\setminus\{2\}$ and its degree-twelve action on $B^c$. Fixing the first one or two points of the twenty-four-point action gives $M_{23}$ and $M_{22}$. Stabilising $O$ and fixing $1\in O$, then restricting to $O^c$, gives the degree-sixteen action.

Applying the same stabiliser calculation in these actions gives exactly the residual orbit sizes in the table. The derived subgroups of the pair stabilisers in the degree-twenty-two and degree-sixteen actions have orders $960$ and $168$, equal to the orders of those stabilisers. The degree-twelve $M_{11}$ pair stabiliser has order $60$ and a subgroup of index five on whose cosets it acts faithfully and evenly. It is therefore $A_5$. The degree-sixteen point stabiliser has order $2520$, and the full affine group has a regular normal elementary abelian subgroup of order sixteen. These computations verify the local perfection and orbit assertions used here. They do not substitute for the classification of permutation groups invoked earlier in the article.

The residual orbits of sizes three and sixteen also have a direct design explanation. The pointwise stabiliser of five points of $M_{24}$ preserves the unique octad through them. Its induced action on the remaining three points of that octad is transitive, while the octad kernel is transitive on the sixteen exterior points. Fixing respectively one or two of the initial five points gives the same description in $M_{23}$ and $M_{22}$.

We will need that the regular groups of order eight in the $M_{11}$ and $M_{12}$ rows have nontrivial derived subgroup. This can be proved without a group table. The action obtained by fixing one fewer point is sharply doubly transitive on nine points. Every involution in that action fixes exactly one point. It has a fixed point because the degree is odd, and cannot have two because a two-point stabiliser is trivial. All involutions are conjugate, since sharp double transitivity conjugates one exchanged ordered pair to any other. Those in a point stabiliser $T$ are conjugate within $T$, as the conjugating element must preserve their unique fixed point. A group of order eight has a central involution, so $T$ has only one involution. If $T$ were abelian it would be cyclic of order eight. Its generator would then be an eight-cycle fixing the other points, an odd permutation, whereas both simple Mathieu groups act evenly. Thus $T$ is nonabelian. Every nonidentity element of $[T,T]$ moves all eight points in its regular orbit.

\subsection{Conjugacy in the common quotient}\label{src:LOCAL-2}

Before prescribing the remaining $R$-coordinates, we must arrange conjugacy to $r$ modulo $R$. The order of this adjustment matters when $Q$ is nonabelian.

\begin{lemma}\label{lem:corr-quotient-conjugacy}
In the diagonal coordinates of Lemma~\ref{lem:corr-diagonal}, assume that $J$ is primitive and nonregular, and that $\pi=1$. After multiplication by $N$, all coordinates of $\theta$ modulo $R$ are $Q$-conjugate to $rR$. If $N_0\to R^S$ is surjective, the coordinates on $S$ can then be corrected to $H$-conjugates of $r$.
\end{lemma}
\begin{proof}
First multiply $\theta$ by $N$ so that its first coordinate is $rR$ modulo $R$. This preserves normalisation of $W$ and the block permutation. Perform this adjustment before taking any commutators.

Let $g\in J$ have a fixed point $i$. Choose a lift $w\in W$ and cancel its $i$th coordinate modulo $R$ using $N$. The commutator $\theta w\theta^{-1}w^{-1}$ belongs to $N$ and has trivial coordinate modulo $R$ at $i$. Its diagonal image is therefore trivial at every coordinate. Writing $u_j$ for the coordinates of $w$ modulo $R$, we obtain
\[
 \overline\theta_j=u_j\overline\theta_{g^{-1}j}u_j^{-1}.
\]
The subgroup of $J$ generated by elements with a fixed point is normal. It is nontrivial because $J$ is nonregular, and hence transitive because $J$ is primitive. Successive applications of the displayed identity make every coordinate $Q$-conjugate to the already normalised first coordinate. Lift the conjugating elements to $H$. The difference between the desired conjugate and the actual coordinate lies in $R$, so surjectivity of $N_0\to R^S$ corrects all these differences at once.
\end{proof}

For $M_{22}$ we also allow a moving block permutation. Its pair stabiliser is perfect and the action is triply transitive. Lemma~\ref{lem:corr-coboundary} makes the quotient image $\Delta Q\rtimes M_{22}$. Conjugate a pure permutation $g$ having a fixed point by $\theta$. Its coordinate tuple is constant and is trivial at the transported fixed point. It is therefore trivial everywhere. The coordinates of $\theta$ are equal along the orbits of all such transported permutations. These generate a transitive subgroup, so all coordinates are equal modulo $R$. Multiply by $N$ to make this common value $rR$, and then use any available projection of $N_0$ on fixed blocks.

\subsection{Four positions in the affine actions}\label{src:LOCAL-3}

For $\AGL_n(2)$ with $n\ge4$, the pointwise stabiliser of $0,e_1$ is
\[
 2^{n-1}\rtimes\GL_{n-1}(2).
\]
It is perfect. The linear factor is perfect, and its commutators with its natural module generate that module. Thus all pair characters vanish. The stabiliser of three distinct points is transitive outside their affine plane, by extending linearly independent vectors to bases. Given three support points, fix two and move the third outside the support. Given an affinely independent four-set, fix three and move the fourth outside that set. The corresponding lifts can be made trivial modulo $R$ at the fixed support points, since their pair differences vanish. Lemma~\ref{lem:corr-support} excludes support three and then support four on an affinely independent set.

For $2^4\rtimes A_7$, the perfect pair stabiliser and the regular twelve-point orbit in the table give exactly the same movements. Again every affinely independent four-set has full projection of $C$.

For $\AGL_3(2)$ the pair stabiliser is $2^2\rtimes S_3\simeq S_4$, so perfection is unavailable. An element of order three fixing exactly a given pair belongs to its derived subgroup. It moves any third support point outside that pair and outside the original three-set. Its lift can be made trivial at the pair, excluding support three. Now take an affinely independent four-set $\{0,e_1,e_2,e_3\}$. There is a linear map fixing $e_1$ and cycling
\[
 e_2\longmapsto e_3\longmapsto e_2+e_3\longmapsto e_2.
\]
It has order three and belongs to the derived subgroup of the pair stabiliser of $0,e_1$. Normalise a lift at that pair. Subtracting the transported character of a putative support on all four points leaves a nonzero character of support at most three, contained in $\{e_2,e_3,e_2+e_3\}$. This has already been excluded. Therefore the four-coordinate projection is full also in this case.

Lemma~\ref{lem:corr-nilpotent} gives full projection of $N_0$ onto each of these four-sets. The affine groups are primitive and nonregular, so Lemma~\ref{lem:corr-quotient-conjugacy} proves their assertion in Theorem~\ref{thm:correction}.

\subsection{Short supports in Mathieu actions}\label{src:LOCAL-4}

For the degree-eleven action of $M_{11}$, enlarge the set of points to be fixed to three while avoiding the point to be moved. A nonidentity element of the derived subgroup of their order-eight stabiliser moves every point outside the fixed three. It is killed by each pair character on the fixed support, since that character is a homomorphism on a group containing the stabiliser. Thus its lift can be normalised at all those fixed support points. Lemma~\ref{lem:corr-support} excludes supports of sizes three and four.

For $M_{12}$ the same argument fixes four points and moves every point outside them. It excludes all supports from size three through size five. This argument does not assert that the pair stabiliser of $M_{12}$ is perfect.

For $M_{11}$ in degree twelve and for $M_{22}$, the pair stabilisers are perfect. Their three-point stabilisers have no extra fixed point, by the table. Fixing all but one of a support of size at most four and enlarging that fixed set to three when necessary gives an element moving the last support point outside the support. Normalise its lift at the fixed positions and apply Lemma~\ref{lem:corr-support}. This excludes supports of sizes three and four.

For $M_{23}$ and $M_{24}$, the pair stabilisers are perfect as well. Fix respectively four or five points, avoiding the point to be moved. Their residual orbits have sizes three and sixteen, so neither has an extra fixed point. The same argument excludes supports of size at most five for $M_{23}$ and at most six for $M_{24}$.

These support bounds give full projection of $C$ to every set of the specified size. Lemma~\ref{lem:corr-nilpotent} gives the corresponding projections of $N_0$. Lemma~\ref{lem:corr-quotient-conjugacy} then corrects the coordinates when $\pi=1$. For $M_{22}$ with nontrivial $\pi$, use the common-quotient argument immediately following that lemma and choose four fixed positions. This proves all Mathieu assertions except the strengthened sizes treated next.

\section{Larger selected sets in Mathieu actions}\label{src:EXCEPTIONS}

The preceding argument already gives six arbitrary positions for $M_{24}$. To obtain the larger marked tuples needed in the small-dimensional cases, we shall correct six positions in $M_{12}$ and $M_{23}$ and eight positions in $M_{24}$. The extra positions need not all be prescribed in advance.

For $M_{12}$, fix four points and choose a nonidentity element $g$ of the derived subgroup of their order-eight stabiliser. Choose a fifth point outside the four, and a sixth point different from the fifth and its image under $g$. The resulting six-set $S$ is not preserved by $g$. A nonzero annihilating character supported in $S$ must have support exactly $S$, because all supports of size at most five were excluded above. Normalise the lift of $g$ at the four fixed points. Lemma~\ref{lem:corr-support} gives a nonzero annihilating character of support at most four, a contradiction. Thus $C$ projects fully onto this six-set. This construction can start with any specified four points.

For $M_{23}$, take any six-set $S$ and fix four of its points. The remaining two cannot be a union of residual orbits of sizes three and sixteen. Some element of that four-point stabiliser therefore sends a point of $S$ outside $S$. Pair perfection gives a lift trivial modulo $R$ at the four fixed points. A nonzero character supported in $S$ would have full support six, and Lemma~\ref{lem:corr-support} reduces it to support at most four. Hence every six-set has full projection.

For $M_{24}$ first take any seven-set and fix five of its points. The other two are not a union of the residual orbits, so the same argument reduces a putative support seven to support at most four. There are no smaller supports by the previous subsection. Every seven-set therefore has full projection.

Now take an eight-set $S$ that is not an octad and fix five of its points. The unique octad through those five has three further points, which form the residual orbit of size three. The three remaining points of $S$ cannot be exactly that orbit, since $S$ is not the octad. They cannot be a union involving the sixteen-point orbit either. Some element of the five-point stabiliser sends a point of $S$ outside $S$. A nonzero character supported in $S$ must have full support eight, by the seven-point result just proved. Normalise a lift at the fixed five points. Lemma~\ref{lem:corr-support} produces a nonzero character of support at most six, again impossible.

Finally apply Lemmas~\ref{lem:corr-nilpotent} and~\ref{lem:corr-quotient-conjugacy}. Undo the coordinate conjugations, which preserve the required conjugacy classes on fixed blocks. This proves the remaining assertions of Theorem~\ref{thm:correction}. The restriction on the eight-set is part of the conclusion and is retained when choosing marked tuples. Likewise, the degree-twelve argument asserts correction on a selected six-set, not on every six-set.

\guidepart{Rational solutions with compatible labels}
\section{Carrying the action to the labelled base}
\label{src:LABELS-3}

The geometric incidence remembers a column neighbourhood, whereas an edge of the original graph also remembers a representative of that neighbourhood. We must therefore find a single column label that works for every edge of a star. Separate certificates for its edges do not suffice. Throughout this section we use the full definable labelled relation of Theorem~\ref{thm:model}, before the arbitrary deletions. The retained unlabelled graph has already served its purpose in the geometric arguments.

Write $T\to P$ for the geometrically integral finite separable row-label cover supplied by that theorem. After restricting the spaces, this map is finite \'etale. If $R_P$ is the original row-label component, the remaining map $R_P\to T$ is a finite radicial surjection. Its inverse on points over every perfect field recovers the row label uniquely. Put $I_T=T\times_P I$. Let $U\subset I_T$ be the edge open and let $Y\to U$ be the geometrically integral, generically finite certificate cover, with its compatible map to the column-label space $L_X$. Rational points of $Y$ certify genuine edges using the recovered row label and the indicated column label. The recovery maps have bounded fibres. In particular, requiring distinct original projections of the $s$ rows is a dense open condition, after descending this open along the universal homeomorphism $R_P^s\to T^s$.

We use $G_0$ for the geometric group of the common-column cover over $P^s$ and $G$ for its group over $T^s$. All geometric function fields in this section have constant field $\overline F$. By the preceding degree estimates,
\begin{equation}\label{marks:eq:degree-range}
 D\ge 2s-2\ge6.
\end{equation}
This includes $s=4$. No argument involving degrees four or five is needed.

\begin{lemma}\label{marks:lem:row-base}
The geometric generic fibre of $I_T\to X$ is integral. In an almost simple action from Theorem~\ref{thm:groups}, the group $G$ contains the simple socle of $G_0$. In either binary affine action, the whole group $G_0$ survives, so $G=G_0$.
\end{lemma}

\begin{proof}
The generic row fibre of $I\to P$ is geometrically integral, so $I_T$ is geometrically integral. Consider a component of $I_T\times_X I_T$ dominating $X$. Smoothness makes its dimension $3s-2$. Its projections to the two copies of $I_T$ are dominant, since $I_T$ is integral and each geometric generic component of a fibre has dense closure. Thus its two rows are individually general.

Pairs with the same underlying row have dimension at most $2s-1$. For a pair of different underlying rows their neighbourhood divisors are distinct. Their intersection has dimension at most $s-2$. Hence a component whose row pair is not general in $T^2$ has dimension at most
\[
 (2s-1)+(s-2)=3s-3.
\]
Every component dominating $X$ consequently dominates $T^2$. Over this product the common-column variety of the two rows is geometrically integral by Theorem~\ref{thm:cuts}. There is exactly one component dominating $X$. If the geometric generic fibre of $I_T\to X$ were reducible, its square would have different components formed by pairs on the same component and pairs on different components. These are Galois-invariant unions and would give two components dominating $X$. This is impossible. Smoothness gives geometric reducedness.

For the group assertion, take the geometric Galois closure of $T\to P$, with group $B$. The compositum of its copies on the $s$ independent row variables has group $B^s$. Denote this extension of $K=\overline F(P^s)$ by $Q$, and denote the old solution splitting field by $E$. The intersection $E\cap Q$ is Galois over $K$. Its group is a common quotient of $G_0$ and $B^s$.

First suppose that $G_0$ is almost simple with socle $J$. Every nontrivial normal subgroup of $G_0$ contains $J$. If the group over $Q$ failed to contain $J$, it would therefore be trivial, giving $E\subset Q$. The images in $G_0$ of the factors of $B^s$ would then be commuting normal subgroups generating $G_0$. Permuting the row variables preserves $E$, preserves $Q$, and permutes these factor images transitively. Every image would be nontrivial and would contain $J$. This contradicts the noncommutativity of $J$. The group over $Q$, and hence the group over the smaller label field, contains $J$.

For a binary affine group write $G_0=V\rtimes L$. Here $L=\GL_n(2)$ with $n\ge3$, or $L=A_7$ in degree sixteen. The group $L$ is nonabelian simple and acts faithfully and irreducibly on $V$. The normal subgroups of $G_0$ are $1,V,G_0$. Indeed a normal subgroup contained in $V$ is determined by irreducibility. A normal subgroup mapping onto $L$ contains $[V,L]=V$, and is the whole group. If the group over $Q$ were proper, the common quotient would therefore have $L$ as a quotient. Since $V$ is the unique proper nontrivial normal subgroup of $G_0$, it is characteristic. Row permutations therefore preserve the quotient $L$, and the commuting factor argument applied to $L$ rules this out. Thus the affine group survives in full.
\end{proof}

\section{A cover that records a common mark}
\label{src:MARKS}

We first separate the geometric construction from the eventual arithmetic count. A mark over a common column will record one column lift and all its edge certificates at once.

Replace the certificate and label maps by their separable parts. This operation is compatible with the map to $L_X$. Here the column-label field is the function field of the geometrically integral component of $L_X$ dominated by $Y$. An element of this field separable over $F(X)$ remains separable after adjoining the incidence field. After shrinking, the remaining maps are finite radicial surjections. Their geometric fibres are singletons, and their rational fibres are singletons over perfect fields. Consequently a common separable label recovers a common terminal label in $L_X$. We continue to write $Y$ for the separable certificate model.

Let $X'\to X$ be the normalisation corresponding to the relative algebraic closure of $F(X)$ in $F(Y)$. It factors through the separable column-label model. The map $Y\to X$ is separably generated, because $I_T\to X$ is smooth and $Y\to I_T$ is generically \'etale. It follows that $F(Y)/F(X')$ is regular. After shrinking, $X'\to X$ is finite \'etale, $X'$ is geometrically integral, and $Y\to X'$ has geometrically integral fibres. These assertions remain true after extension to $\overline F$. Each general fibre of $Y\to X'$ dominates the corresponding fibre of $I_T\to X$, since the two fibres have dimension $s-1$ and the edge map is generically finite.

The product of $s$ copies of $Y$ over $X'$ has a unique component dominating $X'$. It is geometrically integral. Its points record
\[
 (t_1,\ldots,t_s,x,x',y_1,\ldots,y_s),
\]
where $x'$ lies above $x$ and $y_i$ certifies the edge $(t_i,x)$ using that same $x'$. We call this datum a \emph{mark} over $x$. The common value of $x'$ supplies a single label for the entire column.

The marked variety dominates the pointed star variety of $s$ rows with a common column. This follows by taking products of the dominant maps on a general fibre over $x$. It is generically finite and separable over that variety. Its dimension is
\[
 s+s(s-1)=s^2.
\]
On a dense open $V\subset T^s$ it therefore gives a geometrically connected finite \'etale cover $Z\to V$. Its sheets are partitioned into $D$ blocks, one for each underlying common column. Denote its geometric permutation group by $\widetilde G$ and the kernel of its action on the blocks by $\widetilde N$. The block action is $G$.

Any prescribed dense open in the row product or in an individual certificate space can be imposed here. The projections from the marked variety to the individual certificate spaces are dominant. A proper closed condition therefore removes a proper closed subset of the marked variety. Since $Z\to V$ is finite, removing its image merely shrinks $V$. Taking finitely many conjugates makes all these restrictions defined over $F$.

\subsection{The residual action after fixing a block}
\label{src:MARKS-2}

The key geometric fact is that fixing every certificate over one column still leaves a large permutation group on the other columns. We prove this over the old row coordinates. This avoids any assumption about common fibres of two columns after the row-label change.

Fix a solution $x$ and put $K_x=\overline F(P^s)(x)$. The pointed star interpretation identifies this with the field of $s$ freely varying rows through $x$. We use the separable models fixed at the start of this section. For each $i$, choose a finite Galois extension $C_i$ of $\overline F(x,p_i)$ containing the normal closures of all separate edge covers needed for the row label, the column constants, and the certificate. Inside a common algebraic closure put
\[
 C_* = K_xC_1\cdots C_s.
\]
This field contains the new row base and every mark over the chosen column.

Fix an index $j$ and algebraically close the field generated by $x$ and all rows other than $p_j$. The other $s-1$ rows cut out a geometrically integral common-column curve $C$ through $x$, by Theorem~\ref{thm:cuts}. The residual solution incidence is
\[
 y\in C\setminus\{x\},\qquad p_j\in I^x\cap I^y.
\]
For general $y$, the pair $(x,y)$ is jointly general in the original column product by Theorem~\ref{thm:cuts}. The common-row variety is geometrically integral by terminality. A special $y$ cannot contribute a component dominating $I^x$, since that would force the neighbourhood divisors of $x$ and $y$ to coincide. Such twins have been excluded. Thus the residual cover is geometrically connected. Its group is transitive on the other $D-1$ solutions and normal in $(G_0)_x$. Normality follows also from the geometric subgroup description as the kernel of the action on algebraic constants.

In all cases needed below, the point stabiliser has a unique minimal normal subgroup $S_x$ that is nonabelian simple. The local groups, in the notation of Theorem~\ref{thm:groups}, are
\[
\begin{array}{c|c}
\text{block action}&S_x\\ \hline
 A_D\text{ or }S_D&A_{D-1}\\
 V\rtimes L&L\\
 M_{12},M_{23},M_{24}&M_{11},M_{22},M_{23}\text{ respectively}\\
 M_{22}\text{ or }M_{22}\!:\!2&\PSL_3(4)\\
 M_{11}\text{ on twelve points}&\PSL_2(11)\\
 M_{11}\text{ on eleven points}&A_6.
\end{array}
\]
The degree-twelve point stabiliser $\PSL_2(11)$ is also recorded in \cite[proof of Theorem~4.14 and Corollary~4.15]{Burness2014}. The degree-twenty-two stabiliser and its projective action are described in \cite[Section~5.2, p.~7]{WilsonSporadicNotes}. Here $A_{D-1}$ is simple even at the endpoint $D=6$. In the degree-twenty-two and degree-eleven cases, uniqueness also follows from the trivial centraliser of the displayed simple group in its residual action. Indeed that action is doubly transitive, so a commuting permutation fixing one point fixes every point, and a nontrivial commuting permutation would force the point stabiliser to fix an additional point. Normal subgroups disjoint from the socle would centralise it. The supplied check \texttt{checks/groups.py} records an explicit alternating-group certificate for $M_{10}^\prime=A_6$ and verifies that its centraliser in $M_{10}$ is trivial.

Let $E$ again be the old splitting field. In $\Gal(EC_*/K_x)$ consider
\[
 \Gamma_j=\Gal\bigl(EC_*/K_x(C_i\mid i\ne j)\bigr).
\]
The preceding residual calculation shows that the image of $\Gamma_j$ on the solutions contains $S_x$. For two different indices $j$ and $l$, the commutator $[\Gamma_j,\Gamma_l]$ fixes every $C_i$. Both groups preserve each $C_i$, and at least one of them fixes it pointwise. Its image on the solutions still contains $[S_x,S_x]=S_x$. Consequently
\begin{equation}\label{marks:eq:residual-socle}
 S_x\ \le\ \Gal\bigl(E/(E\cap C_*)\bigr).
\end{equation}
The argument is insensitive to the characteristic. The only point stabiliser for which this is smaller than the group needed for cancellation is $M_{10}$ in the degree-eleven action of $M_{11}$. We settle that case next.

\subsection{The quadratic character in the degree-eleven action}
\label{src:MATHIEU}

\begin{lemma}\label{marks:lem:mathieu-character}
Suppose that $s=4$ and the common-column group is $M_{11}$ in degree eleven. Let $\chi_x$ be the nontrivial quadratic character of its point stabiliser $M_{10}$, whose kernel is $A_6$. Its quadratic extension of $K_x$ is not contained in
\[
 K_x\prod_{i=1}^4\overline{\overline F(x,p_i)}.
\]
\end{lemma}

\begin{proof}
All characters take values in the constant group $C_2$, written additively. Thus the proof concerns \'etale quadratic covers also in characteristic two.

The character $\chi_x$ is invariant under permutations of the four rows. Such permutations preserve the solution splitting field, and a lift can be adjusted by a geometric permutation to fix $x$. The stabiliser has a unique nontrivial quadratic character, so that adjustment does not affect the assertion.

For three distinct solutions $x,y,z$, the conjugate characters satisfy
\begin{equation}\label{marks:eq:triple-character}
 \chi_x+\chi_y+\chi_z=0
 \quad\text{over }K(x,y,z),\qquad K=\overline F(P^4).
\end{equation}
Here is a direct group proof. Fix one solution and transports $g_i$ from it to each solution $i$. If $\chi$ is its stabiliser character, then
\[
 g\longmapsto\sum_i\chi(g_{g i}^{-1}gg_i)
\]
is a homomorphism from $M_{11}$ to $C_2$. Reindexing the sum proves multiplicativity. Simplicity makes this homomorphism zero. An element $g$ fixing $x,y,z$ has cycles of length $\ord(g)$ on the other eight letters. Otherwise a nonidentity power would fix a fourth letter, contrary to sharp four-transitivity. Along such a cycle the character sum telescopes to the character of a conjugate of $g^{\ord(g)}=1$. The only remaining terms are the three in \eqref{marks:eq:triple-character}.

Assume the claimed containment. Finitely many separate edge extensions already contain the quadratic field in their compositum with $K_x$. Replace each by its maximal separable subextension. The old compositum is purely inseparable over the resulting one, so the quadratic field, being separable over $K_x$, remains contained in the latter. Now take a common finite Galois refinement of these separable extensions on the edge space. There is one dense edge open $U_0\subset I$ on which this refinement is finite \'etale. Shrink $X$ and replace $U_0$ by its inverse image so that $U_0\to X$ is smooth, surjective, and has geometrically integral fibres. Use this same open in all four factors. In particular, do not remove their diagonals.

The character $\chi_x$ extends to a $C_2$-torsor on $(U_0)^4_X$. To see this, the product of the four Galois edge covers is finite \'etale over this smooth integral scheme. Its connected component corresponding to the chosen field embeddings has the required compositum as function field. Passing to the quotient associated with the quadratic intermediate field gives the torsor. Normality makes the extension from its generic class unique.

Over a general triple of columns, the rows vary on a geometrically integral common curve. Restrict to a smooth open of this curve on which all three edges lie in $U_0$. On its fourth power, the three summands in \eqref{marks:eq:triple-character} are pullbacks of the same torsor, by transitivity on solutions. Their sum is generically trivial, and hence trivial everywhere on this normal integral product. Indeed a generic section of a finite \'etale cover over a normal integral scheme extends uniquely. We may now set $p_4=p_3$.

Write $\chi_x^*$ for the restriction of $\chi_x$ to $(p_1,p_2,p_3,p_3)$. We have obtained
\begin{equation}\label{marks:eq:repeated-row}
 \chi_x^*+\chi_y^*+\chi_z^*=0
\end{equation}
at the generic three-by-three incidence. The component in question dominates both triples of vertices. Over a generic column triple it is the cube of the integral common-row curve. Its projection dominates the row triples, and over a generic row triple the full column incidence is again the cube of an integral common curve of the same dimension. This identifies the component in both descriptions.

View \eqref{marks:eq:repeated-row} over the generic row triple. On the cube of a smooth common-column curve the torsors extend, and their sum is trivial by normality. Set $z=y$. The identical two summands cancel, leaving $\chi_x^*=0$ after adjoining $y$. This adjoining is a regular field extension. A nontrivial finite separable extension cannot split after a regular extension, so $\chi_x^*$ is already zero on the generic three-row star.

It remains to recover the original four-row character from this restriction. Extend constants to an algebraic closure of $\overline F(x)$. A connected Galois refinement of the edge cover on the row fibre has some group $A$. Its product in four independent row variables is connected with group $A^4$. Every quadratic character of this product is a sum of four characters from the individual factors. Row symmetry makes these four characters equal to a single character $\eta$. The equality extends on the product open by normality. Repeating the third row gives
\[
 0=\chi_x^*=\eta(p_1)+\eta(p_2).
\]
The two factors are independent. Restricting the associated character of $A^2$ to either factor proves $\eta=0$.

Thus the original character is geometrically constant over the row variables. More explicitly, the generic row-star scheme is geometrically integral, and the exact sequence for its \'etale fundamental group shows that a character trivial on the geometric subgroup comes from the absolute Galois group of $\overline F(x)$. Its pullback to the repeated-row star is the same constant character, by uniqueness of extension of the torsor. That pullback is zero, and the three-row star is regular over $\overline F(x)$. The constant character is therefore zero. This contradicts the nontriviality of $\chi_x$.
\end{proof}

Define $J\le G$ as follows. For the natural alternating and symmetric actions take $J=A_D$. For the binary affine actions take $J=G_0$. For either degree-twenty-two action take $J=M_{22}$. In the other Mathieu actions take $J=G_0$.

\begin{proposition}\label{marks:prop:block-stabilizer}
The pointwise stabiliser in $\widetilde G$ of every mark over a fixed solution $x$ induces a group containing $J_x$ on the underlying solutions.
\end{proposition}

\begin{proof}
For all cases except $M_{11}$ in degree eleven, the group $S_x$ in \eqref{marks:eq:residual-socle} is $J_x$. In the exceptional case it is $A_6$. Lemma~\ref{marks:lem:mathieu-character} shows that the residual group is not contained in $A_6$, because such containment would put its quadratic fixed field in $C_*$. It is therefore the full $M_{10}=J_x$.

Automorphisms of $EC_*$ over $C_*$ extend to an algebraic closure. They fix the new row base and all marks above $x$. Restricting to the new marked splitting field gives the claimed geometric permutations. Their action on the underlying solutions is the residual action just computed.
\end{proof}

\section{Fixing marks at several columns}
\label{src:MARKINGS}

We now turn the residual action into the precise hypotheses of Theorem~\ref{thm:correction}. Keeping this passage explicit also records which geometric components can later carry rational grids.

\begin{proposition}\label{marks:prop:frobenius-data}
Let $Z\to V$ be the marked cover constructed above. The arithmetic Frobenius coset on its sheets contains an element $\theta$ fixing a mark $\alpha$ with the following properties. There is a $\theta$-stable orbit $\mathcal O$ of the inverse image of $J$ in $\widetilde G$ meeting every block. In suitable identifications of its blocks with a finite set $A$, its geometric group and block kernel have the form
\begin{equation}\label{marks:eq:wreath-data}
 W\le H^D\rtimes J,\qquad W\twoheadrightarrow J,\qquad N=W\cap H^D,
 \qquad \operatorname{pr}_i(N)=H\quad(1\le i\le D).
\end{equation}
The restriction $r$ of $\theta$ to the block of $\alpha$ normalises $H$ and fixes $\alpha$. Every coordinate of $\theta$ belongs to $Hr=rH$, and $\theta$ normalises both $W$ and $N$.

The block permutation of $\theta$ is the identity or a transposition in the alternating case. It is the identity in the binary affine and Mathieu cases other than degree twenty-two. In degree twenty-two it is the identity or an outer involution with eight fixed points.
\end{proposition}

\begin{proof}
Start with any representative $\tau$ of the arithmetic Frobenius coset and any mark $\alpha$ over $x$. Geometric transitivity supplies $g\in\widetilde G$ such that $\tau g$ fixes $\alpha$. Its block permutation fixes $x$ and normalises $G$.

In the alternating case this permutation lies in $S_D$. Proposition~\ref{marks:prop:block-stabilizer} allows multiplication by any permutation in $A_{D-1}$ on the other blocks while fixing every mark above $x$. We may therefore replace the block permutation by the identity if it is even, or by a transposition disjoint from $x$ if it is odd. The binary affine groups and the other Mathieu groups are self-normalising in their specified actions, by the normaliser data in the proof of Theorem~\ref{thm:groups}. Their block permutation lies in $J_x$ and can be cancelled completely.

For degree twenty-two the normaliser is $M_{22}\!:\!2$. Its outer coset contains an involution with eight fixed points. One realisation uses the octad model of $M_{24}$. The pointwise stabiliser of an octad is elementary abelian and acts regularly on its exterior sixteen points, as in \cite[Section~5.2, p.~7]{WilsonSporadicNotes}. Choose two exterior points. The nonidentity translation interchanging them fixes the octad, and its restriction to the other twenty-two points belongs to the outer coset of the pair's pointwise stabiliser. It has eight fixed points. Conjugating by $M_{22}$ puts $x$ among them. The quotient of the original block permutation and this chosen representative fixes $x$ and lies in $J$, so Proposition~\ref{marks:prop:block-stabilizer} again makes the required adjustment. Call the resulting arithmetic element $\theta$.

Let $\widetilde W$ be the inverse image of $J$ in $\widetilde G$. The subgroup $J$ is normal in the relevant block normaliser, so $\theta$ normalises $\widetilde W$. Its orbit $\mathcal O$ through $\alpha$ is therefore $\theta$-stable. It meets every block because $J$ is transitive. Let $W$ and $N$ be the permutation images on $\mathcal O$ of $\widetilde W$ and $\widetilde N$. The kernel of the block action of $W$ is exactly $N$. Indeed $\mathcal O$ meets every block, so trivial action on its blocks means trivial action on all underlying solutions.

The image of the block stabiliser in $\widetilde W$ on the block over $x$ equals the image of $\widetilde N$ there. Given a block-stabilising element, its permutation of the other blocks belongs to $J_x$. Proposition~\ref{marks:prop:block-stabilizer} cancels that permutation by an element fixing the entire first block pointwise. The remaining element belongs to $\widetilde N$ and has the same action within that block.

Number this block first and let $H$ be the image of its stabiliser in $W$ on $A=\mathcal O\cap Z_x$. Choose transports $g_i\in W$ from block one to block $i$, with $g_1=1$. These identify all blocks with $A$. If an element $w\in W$ sends block $i$ to block $j$, its transition is the restriction of $g_j^{-1}wg_i$, a stabiliser of block one. Thus it belongs to $H$. The equality of stabiliser and kernel images gives \eqref{marks:eq:wreath-data}, including surjectivity at every coordinate.

Write $\pi$ for the block permutation of $\theta$. In target indexing, its coordinate at $j$ is the restriction of
\[
 g_j^{-1}\theta g_{\pi^{-1}(j)}.
\]
Composing on the right with $r^{-1}$ gives the restriction of
\[
 g_j^{-1}(\theta g_{\pi^{-1}(j)}\theta^{-1}),
\]
which belongs to $W$ and stabilises block one. Every coordinate is consequently in $Hr$. Conjugation by $\theta$ on the first-block stabiliser shows that $r$ normalises $H$. By construction $r$ fixes $\alpha$. Normalisation of $W$ gives normalisation of its block kernel $N$.
\end{proof}

The passage to $\mathcal O$ does not assert that this orbit is preserved by the initially chosen Frobenius representative. Its invariance under the adjusted representative $\theta$ is exactly what is needed. Likewise, left and right corrections by $N$ give the same coset, since $\theta$ normalises $N$.

\begin{corollary}\label{marks:cor:fixed-sheets}
The arithmetic Frobenius coset of the marked cover contains an element fixing marks in at least $m$ different blocks, where
\begin{equation}\label{marks:eq:mark-targets}
\begin{array}{c|c|c}
 s&\text{geometric action before the row change}&m\\ \hline
 s\ge4&A_D\text{ or }S_D&D-2\\
 4&\text{binary affine or Mathieu}&4\\
 5&M_{12},M_{23},M_{24}&6\\
 6&M_{24}&8.
\end{array}
\end{equation}
The list is exhaustive by Theorem~\ref{thm:groups}. For $s\ge7$ only its first row occurs.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:correction} to the data of Proposition~\ref{marks:prop:frobenius-data}, with internal permutation group generated by $H$ and $r$. It gives an element of $\theta N$ whose coordinates at the indicated fixed blocks are $H$-conjugates of $r$. Each such coordinate fixes a point of its block because $r$ fixes $\alpha$. The degree-six alternating case uses the four-position conclusion of that theorem. For the Mathieu actions in dimensions five and six use its six-position and eight-position conclusions, respectively. In degree twelve the six positions are chosen as in that theorem, and in degree twenty-four the eight positions avoid an octad. No assertion about arbitrary six-sets or arbitrary eight-sets is required here.

Finally lift the correcting element of $N$ to $\widetilde N$. The resulting element on the entire marked set remains in the original arithmetic Frobenius coset and fixes the marks obtained on $\mathcal O$.
\end{proof}

\subsection{Independent lists for further incidence constructions}
\label{marks:subsec:selected-lists}

For later use, we record a geometric refinement separately from the point count. Over the finite \'etale open of $P^s$, let the \emph{ordered solution cover} have as sheets the ordered lists of $s$ distinct common columns. Its points are ordered $K_{s,s}$ grids. We also use its pullback over $V\subset T^s$. This cover forgets the marks. A list $(x_1,\ldots,x_s)$ over a geometric generic row tuple is independent if
\[
 \trdeg_{\overline F}\overline F(x_1,\ldots,x_s)=s^2,
\]
as in Definition~\ref{def:independent}. For $4\le s\le6$, select the independent lists, requiring also affine independence in the binary affine actions. These conditions select a union of geometric components of the ordered solution cover.

\begin{proposition}\label{marks:prop:selected-lists}
In the terminal labelled model of Theorem~\ref{thm:model}, in either orientation, assume $4\le s\le6$, $D\ge2s-2$, and an action from Theorem~\ref{thm:groups}. Let $Z\to V$ be the marked cover of Section~\ref{src:MARKS}. Call a list of $s$ distinct solutions selected if it is independent and, in a binary affine action, affinely independent as well. The arithmetic Frobenius coset of this cover has a representative fixing marks over a selected list. More precisely, for the block permutation $\pi$ of Proposition~\ref{marks:prop:frobenius-data} there exists a selected list fixed entry by entry by $\pi$. For each such list one can choose a representative with the same block permutation fixing one mark above each entry. The corresponding ordered solution component dominates both $P^s$ and $X^s$, and its pullback to $T^s$ is geometrically connected. The union of selected components is arithmetically invariant.

After fixing any $s-1$ underlying entries of a selected list, the remaining entry has an orbit of size at least three under the geometric pointwise stabiliser, over either $P^s$ or $T^s$. Here the stabiliser fixes the underlying solutions. The rational count on a selected component is given in Theorem~\ref{thm:marks}.
\end{proposition}

\begin{proof}
As in Section~\ref{src:DIAGONAL}, we use components of the ordered solution cover, without assuming uniqueness of the independent orbit at length $s$. First the $G_0$-orbits and $G$-orbits on ordered distinct $s$-tuples coincide. By Lemma~\ref{marks:lem:row-base}, the only possible differences are $A_D\le G\le G_0\le S_D$ and $M_{22}\le G\le G_0\le M_{22}\!:\!2$. In the first case $D-2\ge s$, so $A_D$ is already $s$-transitive. In the second case $s=4$ and the triple-stabiliser orbits have distinct lengths three and sixteen, so the extension cannot fuse them. Thus each geometric ordered solution component remains connected after the row-label change.

The alternating and symmetric actions are transitive on ordered distinct $s$-tuples, since $D\ge2s-2$ and $s\ge4$. Lemma~\ref{lem:trace} supplies an independent tuple. Hence every tuple in that orbit is independent. Choose any $s\le D-2$ entries among the blocks fixed by $\pi$. At $D=6$ with $\pi$ a transposition these are exactly its four fixed blocks. The first two cases of Theorem~\ref{thm:correction} give simultaneous correction. In each $s$-transitive Mathieu action all tuples are likewise independent, $\pi=1$, and the same theorem permits correction on any $s$ entries.

We explain the actions with more than one orbit. Given a triple of solution labels in dimension four, let $h$ be the number of solution labels algebraic over that triple, including the triple itself. Every triple is independent. Two such closure sets meet in at most two labels unless they coincide. Indeed a triple in their intersection has the same transcendence degree and hence the same algebraic closure as each original triple. Fixing a pair of labels therefore partitions the remaining $D-2$ labels into sets of size $h-2$, giving
\begin{equation}\label{marks:eq:closure-divisibility}
 h-2\mid D-2.
\end{equation}
The closure is proper because an independent quadruple exists.

For $M_{11}$ in degree twelve the pointwise triple stabiliser has residual orbits of sizes three and six. Thus the possible proper closure sizes are $3,6,9$. Equation~\eqref{marks:eq:closure-divisibility} leaves only $h=3$. Every quadruple is independent. Here $\pi=1$, and Theorem~\ref{thm:correction} applies to every quadruple.

For a binary affine action the triple stabiliser fixes the fourth point of its affine plane and is transitive outside that plane. A proper closure consequently has size $3$, $4$, or $D-1$. The last size contradicts \eqref{marks:eq:closure-divisibility}. Thus an affinely independent quadruple is independent. Here $\pi=1$, and the affine part of Theorem~\ref{thm:correction} supplies marks on any such quadruple.

For either degree-twenty-two action, the residual triple-stabiliser orbits have sizes three and sixteen. The possible proper closure sizes are $3,6,19$. Divisibility excludes $19$, so
\begin{equation}\label{marks:eq:hexad-bound}
 h\le6.
\end{equation}
The adjusted block permutation in Proposition~\ref{marks:prop:frobenius-data} fixes at least eight positions. Choose three of them, and then a fourth fixed position outside their closure. This gives an independent quadruple. The degree-twenty-two conclusion of Theorem~\ref{thm:correction} permits correction on any four fixed positions, and hence on this chosen set.

In the remaining nontransitive cases, $M_{23}$ at $s=5$ and $M_{24}$ at $s=6$, the adjusted block permutation is the identity. Choose any independent $s$-tuple supplied by Lemma~\ref{lem:trace}. The corresponding part of Theorem~\ref{thm:correction} permits correction on these prescribed five or six positions. This argument is separate from its strengthened six-position or eight-position conclusion used in \eqref{marks:eq:mark-targets}.

In each case the correction lifts from $N$ to $\widetilde N$ as in Corollary~\ref{marks:cor:fixed-sheets}. Each corrected coordinate is a conjugate of $r$, so it fixes a mark in its block. The lifts for different prescribed lists need not be the same.

The ordered solution cover is finite over the row open. Independence of its selected column list says that its component also dominates the column product. This proves the two dominance assertions. Joint genericity is preserved by the arithmetic action. The affine actions are self-normalising, so their affine-independence condition is preserved as well. The selected union is therefore arithmetically invariant.

For the residual-orbit assertion, choose any $s-1$ entries as anchors. In the natural alternating and symmetric actions the remaining orbit has size $D-s+1\ge3$. At $s=4,D=6$ even the stabiliser $A_3$ is transitive on the remaining three letters. In the binary affine cases the selected fourth entry lies outside the anchors' affine plane, giving orbit size $D-4\ge4$. For an $s$-transitive Mathieu action the size is $D-s+1$. The other cases have residual orbit sizes three and six ($M_{11}$ in degree twelve), or three and sixteen ($M_{22}$, $M_{23}$ at $s=5$, and $M_{24}$ at $s=6$). A selected entry lies outside the algebraic closure of its anchors. The orbit agreement proved above gives the same sizes over $T^s$. These are geometric orbit sizes, not counts in each finite-field specialisation.
\end{proof}

\section{Rational realisation and deletion}
\label{src:MARKS-4}

We now realise the fixed sheets over the finite fields. The argument uses one twist for all chosen sheets, so it preserves their common row tuple and the single label attached to each column.

\begin{lemma}\label{marks:lem:arithmetic-realization}
Let $Z\to V$ be a geometrically connected finite \'etale cover of a smooth geometrically integral $F$-variety of dimension $d$. Suppose that an element of its arithmetic Frobenius coset fixes specified sheets of the cover. There is a geometrically integral $F$-variety $Q$ with a dominant generically finite map to $V$ and a map to $Z$ for every one of those fixed sheets. After spreading the fixed data to the finite factors, these maps yield $\gg q^d$ rational base points with simultaneous rational lifts to the specified sheets. Prescribed dense open conditions on the resulting lifts can be imposed.
\end{lemma}

\begin{proof}
Let $M/F(V)$ be the arithmetic normal closure and let $F_c=M\cap\overline F$ be its constant field. Write $\gamma\in\Gal(M/F(V))$ for the chosen element and $e$ for its order. Its restriction to $F_c$ is the fixed generator, so $[F_c:F]$ divides $e$. Let $F_e/F$ be the cyclic extension of degree $e$. The field $M$ is regular over $F_c$, and therefore $M$ and $F_e$ are linearly disjoint over $F_c$. On their compositum define the automorphism $\widehat\gamma$ to act as $\gamma$ on $M$ and as the fixed generator on $F_e$. The two actions agree on $F_c$, so this is well defined and has order $e$.

Put $M'= (MF_e)^{\langle\widehat\gamma\rangle}$. Its constant field is $F$, and $M'F_e=MF_e$. Thus $M'$ is regular over $F$ and is a finite extension of $F(V)$. A normal model of $M'$ gives the required geometrically integral variety $Q$. This construction is finite cyclic descent of the normal cover.

A sheet of $Z$ is an $F(V)$-embedding of $F(Z)$ into $M$. The condition that $\gamma$ fixes this sheet says that it fixes the embedded field pointwise. Its image is consequently contained in $M'$. Each fixed sheet therefore gives a rational $F$-map from the same $Q$ to $Z$. Shrink to an open where all maps are morphisms and all desired open conditions hold. The resulting open is nonempty because the sheet maps are dominant.

The varieties, descent datum, and maps have fixed finite presentations. They spread to the finite factors with the specified generator corresponding to field-size Frobenius. On the ultrafilter-large set where these presentations and opens have their stated properties, Lang--Weil gives
\[
 |Q(\F_q)|=q^d+O(q^{d-1/2}).
\]
The generic finite degree bounds the fibres over a further open of $V$. Hence the number of rational images in $V$ is bounded below by a positive constant times $q^d$. Removing the complement of a dense open costs $O(q^{d-1})$ points and does not change this conclusion.
\end{proof}

\begin{theorem}\label{thm:marks}
In the terminal labelled model of Theorem~\ref{thm:model}, let $D$ be the degree of the common-column cover in either orientation. Assume $D\ge2s-2$ and the corresponding action in Theorem~\ref{thm:groups}. For $m$ as in \eqref{marks:eq:mark-targets}, there are $\gg q^{s^2}$ ordered rational tuples of $s$ row labels, with distinct original row projections, admitting $m$ distinct rational common columns. Each column has one rational terminal label in $L_X$ for which all $s$ edges belong to the full definable labelled graph.

Any fixed dense open conditions on the row tuple and on the individual edge certificates can be imposed. For $4\le s\le6$, one can instead require a grid with a selected list of $s$ columns as in Proposition~\ref{marks:prop:selected-lists}. Prescribed dense opens on the selected components may be imposed. The count is on at least one such component, which need not be a preassigned one. This selected $s$-list conclusion and the preceding $m$-column conclusion are alternatives. We make no assertion about their simultaneous realisation.
\end{theorem}

\begin{proof}
Apply Corollary~\ref{marks:cor:fixed-sheets} and Lemma~\ref{marks:lem:arithmetic-realization} to the marked cover over $V\subset T^s$, taking $d=s^2$. Sheets in different blocks give different underlying common columns on this open. A rational mark supplies a rational $x'$ and rational certificates for every row incident to that column. The map from $X'$ recovers one column label shared by all these certificates. Radicial recovery returns the original labels uniquely over the perfect finite fields. The dense open condition on original row projections was imposed before constructing the marked cover.

For selected lists use Proposition~\ref{marks:prop:selected-lists} in place of Corollary~\ref{marks:cor:fixed-sheets}. The simultaneous sheet maps from the geometrically integral $F$-variety $Q$ in Lemma~\ref{marks:lem:arithmetic-realization}, followed by forgetting marks, give a dominant map to one selected ordered solution component $C_0$ over $V$. Dominance follows since both covers are generically finite over $V$. This component is Frobenius-fixed because the chosen representative fixes its defining list, and the geometric group preserves its orbit. Hence $C_0$ descends to $F$ and the map from $Q$ is defined over $F$.

A prescribed proper closed subset of $C_0$ has proper inverse image in $Q$. If it is defined only over $\overline F$, first take the union of its finitely many Galois conjugates in $C_0$. This remains proper, since $C_0$ is geometrically integral. Remove the inverse image, of dimension less than $s^2$, before applying Lang--Weil to $Q$. This already gives the required count on $C_0$. Distinct geometric components are disjoint on the finite \'etale locus, so a component moved by Frobenius contributes no rational points there. No count on every selected component, or summation over components, is needed.
\end{proof}

\subsection{The effect of arbitrary edge deletions}
\label{src:LABELS-4}
\label{src:TRANSFER-3}

\begin{lemma}\label{marks:lem:deletion}
Suppose that the full labelled graph has $\gg q^{s^2}$ ordered row tuples, with distinct original row projections, each admitting $m$ marked common columns. Deleting $o(q^{2s-1})$ labelled edges leaves at least one such tuple with all its $m$ marked columns intact. Their original column projections are distinct.
\end{lemma}

\begin{proof}
For each row tuple choose one witnessing set of $m$ columns and its labels. This choice need not be definable. A particular deleted labelled edge can spoil a chosen witness only if its row appears in one of the $s$ positions and every other row is incident to its labelled column. Full column degrees are $O(q^{s-1})$, including the bounded multiplicities of row labels. Thus the edge spoils at most
\[
 s\,O\bigl(q^{(s-1)(s-1)}\bigr)=O(q^{(s-1)^2})
\]
row tuples. The total number spoiled is
\[
 o(q^{2s-1})\,O(q^{(s-1)^2})=o(q^{s^2}).
\]
At least one of the original positive-proportion family survives. At its first row label, distinct neighbouring labels have distinct original projections by Theorem~\ref{thm:model}. The $m$ underlying common columns therefore yield $m$ distinct original columns. The row projections were already chosen distinct.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, conclusion]
If the asserted conclusion failed, the reduction would give a terminal labelled model and arbitrary deletions of $o(q^{2s-1})$ edges whose surviving graph has at most $B_0=t-1$ common neighbours for every $s$ vertices in either part. Original deleted edges lift with bounded multiplicity, so the same deletion estimate holds on the labels.

Suppose first that $4\le s\le6$. The degree bounds in both orientations give $D\ge2s-2$. For a natural alternating or symmetric action, Theorem~\ref{thm:marks} supplies
\[
 m=D-2\ge2s-4=L_s-2\ge t.
\]
For the remaining actions it supplies $m=4$ at $s=4$, $m=6$ at $s=5$, and $m=8$ at $s=6$. These numbers again equal $L_s-2$.

For $s\ge7$, Theorem~\ref{thm:degree} gives an orientation in which $D\ge L_s$. Theorem~\ref{thm:groups} leaves only the natural alternating and symmetric actions in this range. Thus Theorem~\ref{thm:marks} again gives $m=D-2\ge t$ in that orientation. No compatibility between the two orientations' label components or Frobenius representatives is needed.

In every case Lemma~\ref{marks:lem:deletion} leaves $s$ original vertices with at least $t$ distinct common neighbours in the surviving graph. This contradicts $B_0=t-1$ and completes the bipartite argument.
\end{proof}

\section{Questions and scope}\label{sec:end}

The first undecided cases suggested by these bounds are already
in dimension four. Does a fixed field formula give $K_{4,5}$-free
or $K_{4,6}$-free graphs with $\Omega(q^7)$ edges on $O(q^4)$
vertices per part? The bound of six on the geometric degree
does not settle either question. One would need additional control
over the arithmetic action and the simultaneous choice of labels,
or a geometric obstruction to the small degrees themselves.

There is a second distinction between constructions which the proof
makes visible. A sparse set of retained edges can constrain the
geometry of a definable ambient relation. At the last step we count
certified tuples in the full relation. Arbitrary restrictions of the
vertex sets can discard all the tuples detected by a given count.
Handling these restrictions requires information on how the tuples
are distributed.

\paragraph{Finite computations.}
The finite permutation calculations in Section~\ref{src:LOCAL}
are specified there by generators, stabilisers and orbit tests.
The accompanying \href{https://github.com/king-tero/definable-zarankiewicz-exponents}{source package}
includes a standard-library Python implementation with exact outputs.
It also checks the small numerical comparisons, the degree-six
calculation and sample values of~\eqref{eq:Ls}. The proofs of the
asymptotic estimates are independent of the numerical cutoffs.

\paragraph{Acknowledgements.}
I thank Yuang Yang for discussing the possibility of controlling
rational common neighbours by Frobenius even when the geometric
intersection is large.

\paragraph{Use of AI.}
AI assisted in exploring the problem, developing and checking
arguments, preparing the finite computations, locating references
and editing the manuscript.

\phantomsection

\end{document}